\documentclass[11pt,oneside]{amsart}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\DeclareTextSymbolDefault{\textsection}{OMS}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{array,enumitem}
\usepackage[svgnames]{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks,allcolors=Navy,breaklinks=true,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\usepackage{orcidlink}
\hypersetup{pdftitle={The non-tempered Gan-Gross-Prasad conjecture for real special orthogonal groups: the Bessel case},pdfsubject={Associated Langlands packets of Arthur parameters in odd codimension},pdfauthor={Xiang Fan},pdfkeywords={Non-tempered Gan-Gross-Prasad conjecture, real special orthogonal groups, Bessel models, Langlands packets of Arthur type, branching laws}}
\setlist{topsep=.45em,itemsep=.25em,parsep=.15em}
\setlist[enumerate,1]{leftmargin=2.1em,label=\textup{(\roman*)},ref=\roman*}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{mainthm}[thm]{Theorem}

\title[The non-tempered Gan--Gross--Prasad conjecture]{The non-tempered Gan--Gross--Prasad conjecture\\for real special orthogonal groups: the Bessel case}
\author[Xiang Fan]{Xiang Fan\,\protect\normalsize\orcidlink{0000-0003-2141-6657}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}
\date{}

\begin{document}
\begin{abstract}
We establish a corrected form of the non-tempered local
Gan--Gross--Prasad conjecture (Conjecture 6.1 of Gan, Gross and
Prasad, 2020) for Bessel periods of real special orthogonal groups in
arbitrary positive odd codimension. For Langlands packets associated
with arbitrary Arthur parameters, we give a necessary and sufficient
condition for nonvanishing across the relevant pure inner forms:
ordinary relevance is sufficient but not necessary, and all exceptions
to ordinary matching arise at good-parity blocks of length three. The total
multiplicity is zero or one, with the unique distinguished pair in the
nonvanishing case identified by the original Gan--Gross--Prasad
root-number formula.
For split groups we further determine the sharp dimension bounds for
nonzero Bessel periods outside ordinary relevance with both representations non-tempered
and both infinitesimal characters real and regular: the even and odd
dimensions must be at least six and nine, respectively, and every
such pair of dimensions occurs, even with both representations
infinite-dimensional.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}\label{sec:statement}

The local Gan--Gross--Prasad conjecture describes restriction
multiplicities for representations of classical groups in terms of
their Langlands parameters (\cite[\S2]{GGP20}). For real special orthogonal groups the
generic case is a theorem \cite[\S2.2, Theorem 1.0.1 and p.~135]{Chen25}. In 2020,
Gan, Gross and Prasad extended their conjecture beyond
\emph{tempered} Langlands parameters (those with bounded dual-group
Weil image; \cite[\S2.2]{CL}, \cite[\S7]{GGP12}). They predicted
that a Bessel period \cite[\S12]{GGP12} exists on Langlands packets
of Arthur type if and only if the Arthur parameters are relevant
(\cite[Conjecture 6.1, \S\S2--3]{GGP20}). The necessity of this
criterion fails over the reals. The question is then which pairs
must be added to the original relevance relation, and whether the
original multiplicity and labeling assertions survive.

We answer these questions for real special orthogonal groups in
arbitrary positive odd codimension. Theorem~\ref{thm:main}
determines the total Bessel multiplicity over all relevant pure inner
forms (\cite[\S2, Lemma 2.1(3)]{GGP12}) by inequalities on Arthur block
multiplicities. Proposition~\ref{prop:matching} gives an equivalent
matching rule: the only possible exceptions to ordinary matching
(\cite[\S3]{GGP20}) occur at length three, with additional matching
requirements on the Weil-group representations in those blocks. Multiplicity one still holds, and the original root-number
formula (\cite[\S5, Theorem 6.2]{GGP12}) also labels the newly
admitted pairs. We treat associated Langlands packets, not the entire
Arthur packets (\cite[Definition 22.6, Theorem 22.7(a)]{ABV}) of \cite[Conjecture 7.1]{GGP20}.

The trivial representation of $\mathrm{SO}(1,3)$ has a nonzero period
against the trivial representation of $\mathrm{SO}(0,3)$. Write $W_{\mathbb R}$ for the real Weil group
$\mathbb C^\times\sqcup j\mathbb C^\times$, with
$j^2=-1$ and $jzj^{-1}=\bar z$. Let $\mathbf{1}$ be its trivial character,
$\epsilon$ the character trivial on $\mathbb C^\times$ with $\epsilon(j)=-1$,
$S_\ell:=\operatorname{Sym}^{\ell-1}\mathbb C^2$, and
$I_k:=\operatorname{Ind}_{\mathbb C^\times}^{W_{\mathbb R}}(z/|z|)^k$
($\ell,k\ge1$). Their Arthur parameters in the standard $L$-representations (\cite[\S7]{GGP12}) are
\[
                    \mathbf{1} S_3+\epsilon,\qquad I_1 .
\]
A block with $\mathrm{SL}_2$-factor $S_j$ has \emph{length} $j$. The length-three block on the even side has no partner of length two or four.
Thus the vanishing assertion of \cite[Conjecture 6.1(a)]{GGP20} fails over
$\mathbb{R}$. Replacing $I_1$ by $I_3$ makes the aggregate vanish
even though the two root-number labels are unchanged.
We verify this directly in \S\ref{sec:example}.

For the full real points of $\mathrm{SO}$ let $A,B$ be Arthur parameters
of the two groups, in either dimension order. Throughout, $\Pi_A$ is the packet of the
\emph{associated Langlands parameter} $\phi_A$ (\cite[\S2]{GGP20}). We retain conjugacy by the dual group (special orthogonal in even
dimension). In particular two
choices interchanged by an even outer automorphism do not enter a single
count. Put
\[
 d(A,B):=\sum_{(\pi,\sigma)\in(\Pi_A\times\Pi_B)_{\rm rel}}m(\pi,\sigma),
\]
where the sum includes all relevant pure inner forms
(\cite[\S2, Lemma 2.1(3)]{GGP12}) and $m$ is the dimension of continuous
Bessel functionals (conventions in \S\ref{sec:packets}).

\subsection{The classification criterion}
Write $\nu$ for the character obtained from $|\cdot|_{\mathbb{R}}$ by
reciprocity, so that $\nu(z)=|z|^2$ and $\nu(j)=1$.
An \emph{Arthur parameter} $A:W_{\mathbb R}\times\mathrm{SL}_2(\mathbb C)\to{}^LG$ is a continuous
homomorphism over $W_{\mathbb R}$, bounded in the dual factor on $W_{\mathbb R}$
and algebraic on $\mathrm{SL}_2$. Its associated parameter is
$\phi_A(w):=A(w,\operatorname{diag}(\nu(w)^{1/2},\nu(w)^{-1/2}))$.
Put $I_0:=\mathbf{1}\oplus\epsilon$. A \emph{bounded irreducible Weil type} $\rho$ is $\mathbf{1},\epsilon$ or
$I_k$ ($k\ge1$), tensored with $\nu^{it}$ for $t\in\mathbb R$.
The counts distinguish all twists. Write $\rho S_j$ for $\rho\boxtimes S_j$,
omitting $S_1$; its contribution to $\phi_A$ is $\bigoplus_{i=0}^{j-1}\rho\nu^{(j-1)/2-i}$.
Let $m_A(\rho,j)$ be the multiplicity of $\rho S_j$ in the
standard representation of $A$; define
$m_B(\rho,j)$ analogously. In dimension $n$ use the standard $L$-representation of
\cite[\S7]{GGP12}, of degree $n$ for even $n$ and $n-1$ for odd $n$,
with the reflection extension for even $n$ and signature $(n-q,q)$ when $(-1)^{n/2+q}=-1$. Put
\[
 X_j(\rho):=\sum_{i\ge0}m_A(\rho,j+2i),\qquad
 Y_j(\rho):=\sum_{i\ge0}m_B(\rho,j+2i).
\]
Thus $X_1(\rho)$ is the multiplicity of $\rho$ in the bounded
part of $\phi_A$, while $X_1(\rho)-X_3(\rho)$ is the number of
blocks $\rho S_1$ in $A$.

The dual form has sign $\delta=+1$ (symmetric) for an even group
and $\delta=-1$ (alternating) for an odd group. A block has
\emph{good parity} if it admits a nondegenerate invariant bilinear form
of sign $\delta$.
For $I_k$ the sign is $(-1)^k$, and for $S_j$ it is $(-1)^{j-1}$.
Denote the resulting good types for triples on the first side by
\[
 \mathcal{T}_A:=\begin{cases}
       \{\mathbf{1},\epsilon,I_2,I_4,\ldots\}&(\delta=+1),\\
       \{I_1,I_3,\ldots\}&(\delta=-1).
       \end{cases}
\]
For a self-dual type set
\begin{equation}\label{eq:neighbors}
 D(\mathbf{1}):=I_1,\quad D(\epsilon):=I_1,\qquad D(I_k):=I_{k-1}+I_{k+1}\quad(k\ge1).
\end{equation}
Each summand of $D(\rho)$ for $\rho\in\mathcal{T}_A$ has the sign of the opposite
dual space. Write $[D(\rho):\xi]$ for the multiplicity of $\xi$ in $D(\rho)$.
Put $e_A(\rho):=\max\{0,X_3(\rho)-Y_2(\rho)\}$, and interchange
the sides to define $e_B$.
The \emph{component group} of a Langlands parameter is the group of
connected components of the centralizer of its image in the dual group.
A \emph{quasi-split} form has a real \emph{Borel}, a geometrically maximal
connected solvable algebraic subgroup. \emph{Whittaker data} are such Borels
with nondegenerate unitary characters $\xi$ of their greatest connected normal
unipotent subgroups $N$ (\emph{unipotent radicals}), up to real conjugacy
(\cite[\S2.3]{CL}). A member $\pi$ is
\emph{generic} if $\operatorname{Hom}_N(\pi,\xi)\ne0$ (\cite[\S2.2]{Chen25}).

\begin{mainthm}[Bessel multiplicities]\label{thm:main}
Let $A,B$ be arbitrary local Arthur parameters for a relevant pair of real
special orthogonal groups in positive odd codimension. Test the following
conditions, both as written and with the two sides interchanged.
\begin{enumerate}
\item\label{it:long} For every $\rho$ and $j\ge4$, one has $X_j(\rho)\le Y_{j-1}(\rho)$.
\item\label{it:short} If $e_A(\rho)>0$, then $\rho\in\mathcal{T}_A$ and
$X_1(\rho)=X_3(\rho)=Y_2(\rho)+1$.
\item\label{it:joint} For every $\xi$,
\[
        X_2(\xi)+\sum_{\rho\in\mathcal{T}_A}[D(\rho):\xi]e_A(\rho)
                                      \le Y_1(\xi).
\]
\end{enumerate}
If all the tests hold, $d(A,B)=1$. Otherwise $d(A,B)=0$.
In the first case the unique nonzero pair has multiplicity one.
Its two component-group characters are given by \eqref{eq:root}, using
the full associated parameters and compatible generic data.
\end{mainthm}

The joint inequality counts each of the three neighbors of $I_1$ separately in both directions.

\subsection{Block matching and regularity}

Call a matching \emph{ordinary} if partners are on opposite sides, have
the same Weil type, and have lengths differing by one. Each occurrence
is used at most once. Only singletons can be left over. This is the
relevance of \cite[\S3]{GGP20}. An ordinary matching exists precisely
when, for every type, one has
\begin{equation}\label{eq:ordinary}
              X_j\le Y_{j-1},\qquad Y_j\le X_{j-1}\qquad(j\ge2).
\end{equation}
Indeed, fix a Weil type and let $a_j$ (respectively $b_j$) count
pairs in which a first-side (respectively second-side) block of length
$j$ is paired with an opposite block of length $j-1$, for $j\ge2$.
The matching equations are
\[
   a_j+b_{j+1}=m_A(\rho,j),\qquad
   b_j+a_{j+1}=m_B(\rho,j)\qquad(j\ge2).
\]
Starting above the largest length, these determine
$a_j=X_j-Y_{j+1}$ and $b_j=Y_j-X_{j+1}$. The same formulas satisfy
the matching equations by subtracting consecutive sums of the same parity. They are nonnegative exactly when the bounds in
\eqref{eq:ordinary} for $j\ge3$ hold. The bounds for $j=2$ say
precisely that $b_2\le m_A(\rho,1)$ and $a_2\le m_B(\rho,1)$.
Thus the prescribed numbers of disjoint pairs can be chosen at every
length. The unused singletons on the second side number $Y_1-X_2$.

\begin{prop}\label{prop:matching}
The test in Theorem~\ref{thm:main} is equivalent to the following rule.
\begin{enumerate}
\item On either side one may set aside at most one copy of $\rho S_3$
at each good triple type $\rho$, and only if that side contains no $\rho S_1$.
\item Match the remainder ordinarily.
\item Each triple set aside requires a partner at every neighbor in
\eqref{eq:neighbors}. Use leftover opposite singletons, each at most once.
Two triples set aside at adjacent types on opposite sides can meet each
other's demand along their common edge. Each can enter at most one such pair.
\end{enumerate}
The types at which triples are set aside are forced.
\end{prop}

\begin{proof}
For each $e_A(\rho)>0$ set aside one triple. It exists because
$X_5\le Y_4\le Y_2<X_3$. There is no singleton since $X_1=X_3$.
The new $X_3$ and $X_1$ both equal $Y_2$, so the bound for $Y_4$ is
retained. Treat positive $e_B$ in the same way. Good triple types
on the two sides are disjoint. The remaining data satisfy
\eqref{eq:ordinary}.

At $\xi$ the number of remaining unused second-side singletons equals
$Y_1(\xi)-X_2(\xi)-e_B(\xi)$. For $e_B(\xi)>0$ this is zero; at most one adjacent type can have
$e_A>0$ by the joint bound. Thus each vertex in the graph of types
with positive $e_A$ or $e_B$ has degree at most one. Pair its edges reciprocally. At the other requested types
the joint bound supplies enough actual singletons.

Conversely, if a triple is set aside on the first side, the remaining
matching gives $X_3-1\le Y_2\le X_1-1$. The two extremes are equal,
so $e_A=1$. Elsewhere $e_A=0$. Restoring triples preserves the long
inequalities. The number of opposite singletons still unused after the
ordinary matching plus the possible opposite triple is $Y_1-X_2$.
This gives precisely the joint inequality in each direction.
\end{proof}

An \emph{infinitesimal character} is a Weyl orbit in the complex Cartan dual. It is regular
if a representative has trivial stabilizer, and real if it lies in
the real span of algebraic weights (\cite[Definitions 4.1, 5.2, Theorem 5.4, Definition 5.5]{AV}).

\begin{cor}\label{cor:regular}
In the absence of good triples, ordinary relevance is necessary and sufficient.
If both infinitesimal characters are regular, no reciprocal pair is possible.
\end{cor}
\begin{proof}
The first assertion follows from Theorem~\ref{thm:main} and
Proposition~\ref{prop:matching}. A triple at $I_1$ already
repeats the absolute coordinate $1/2$ on the odd side. For an edge
$I_k,I_{k+1}$ with $k\ge2$, the triple at $I_{k+1}$ must still obtain
a singleton at $I_{k+2}$. This repeats the coordinate $k/2+1$ of the
opposite $I_k S_3$ on that side. Edges involving a real character all
meet $I_1$.
\end{proof}

The failure of ordinary relevance is not confined to small groups or
finite-dimensional representations. For split spaces $X$ (with an
isotropic $\lfloor\dim X/2\rfloor$-plane), Theorem~\ref{thm:split}
shows that nonzero Bessel periods outside ordinary relevance with both
representations non-tempered and both infinitesimal characters real and
regular exist precisely when the even dimension $v$ is at least six and
the odd dimension $w$ is at least nine. Both representations may then
be chosen infinite-dimensional.

\subsection{Relation to previous work}

For the real rank-one pair $\mathrm{SO}(n+1,1)\supset\mathrm{SO}(n,1)$,
Kobayashi and Speh give branching criteria for representations with
nonsingular integral infinitesimal character satisfying their Assumption A
\cite[Theorems 1.2 and 1.6]{KS21}. Ordinary relevance is necessary for
successive archimedean general linear groups \cite{CC}; Boisseau proves
sufficiency for the local split general linear problem by residues of
Rankin--Selberg integrals \cite[Theorem 1.4]{Boi25}. In the
nonarchimedean Bessel setting, Chen, Chong and Wang prove sufficiency
and the converse for co-tempered pairs (both Deligne
$\mathrm{SL}_2(\mathbb C)$ actions trivial), under their packet
hypotheses \cite[Conjecture 1.1(2.b), Theorem 1.2 and Remark 1.3]{CCW}.
Haan and Kwon treat the global non-tempered problem for
$\mathrm{SO}_{2n}\times\mathrm{SO}_3$ with trivial smaller
representation \cite[Theorem 1.3]{HK26}. Adams, Ionov, Mason-Brown and Vogan establish unitarity of real
Arthur packets \cite[Theorem 1.0.3]{AIMBV}; we address branching of the
associated Langlands packets.

Here \emph{translation} means tensoring with a finite-dimensional module and projecting
to a generalized infinitesimal character.
Kobayashi and Speh \cite[Theorems 2.1, 2.2 and 2.5]{KS26} prove
translation stability for successive general linear or unitary groups;
Theorems 2.1 and 2.2 require the indicated generalized eigenspaces
to be eigenspaces.
For adjacent real orthogonal groups, Kobayashi
\cite[Theorems 3.1--3.3, Remark 3.5]{Kob26}
obtains stability away from walls and a scalar identity for translation
from a nonsingular character, under the scalar-action and nonzero
denominator conditions. Our necessity argument needs control of the
matrix's generalized eigenspaces at singular infinitesimal characters,
including the integral zero coordinate.

We adapt the relative Capelli identity of \cite[\S4.2, (4.4)]{Fan}
and the translation and period methods of that companion paper.
The orthogonal argument uses flags self-dual under perpendicularity,
reflected pairings, two real Weil characters at zero and the extra odd
defining weight, which requires control of nilpotent corrections under
repeated translation. No unitary-group multiplicity assertion is an input.
Theorem~\ref{thm:split} rules out the real split-form analogue of
\cite[Conjecture 9.4]{CCW} under the stated non-temperedness and
real regularity conditions.

\subsection{Outline of the proof}

The tempered theorem and standard-module
formula \cite[Theorems 2.3.2 and 5.0.1]{Chen25} leave a single possible
line of periods on the two standard modules (\cite[Theorem 6.1, \S6]{AV}). Descent to the Langlands quotients requires that the
same line annihilate both kernels, as in \cite{CCW}. For the last
length-two blocks we compute kernel constituent signs on symmetric
matrix slices. Ordinary sufficiency precedes necessity so that one
packet can be changed while retaining a specified member of the other.
Translation may leave Arthur type.

Restriction of normalized \emph{parabolic} induction (from a subgroup containing
a Borel over $\mathbb C$; \cite[\S2.1]{Ban}) detects long blocks: an Arthur block of length at least four has two
consecutive strictly positive exponents.
They give a general linear Speh quotient \cite[(7.1)--(7.2)]{BR}.
On the four-plane open orbit we use a nonzero Fourier frequency
and the normalized second derivative of this quotient
\cite[Definition 3.0.2]{AGS}, forcing a partner of the specified
Weil type. For lengths two and three an enveloping-algebra identity compares
poles of a matrix inverse against a Bessel functional. Translation bounds the
ranks of maps between consecutive weight spaces and their two-step composites
on singular support \cite[Definition 1.1]{GKS} of an
intersection complex \cite[\S\S2.1, 2.7]{DCM}. Establishing the bound at the half-integer $1/2$ requires
control of repeated tensor operations,
including nilpotent corrections to the infinitesimal character.

For a two-dimensional type with $e_A>0$, translation to a common
endpoint converts one triple to shorter blocks. At $I_1$ it produces
\emph{both} real characters. The remaining character types with
positive $e_A$ require different geometry. One compares an isotropic plane with a hyperplane in it.
A square root of a rank-one Gram form gives two quadrics, and a simultaneous
reflection distinguishes the two characters that could contribute at the
origin. We use this calculation first to exclude excess singletons, then
to produce the extensions for one or both character types.

The proof of the classification proceeds in four stages. Sections~\ref{sec:packets}--\ref{sec:restrict}
establish the multiplicity and labeling bound, ordinary sufficiency
and necessity for long blocks. Sections~\ref{sec:res}--\ref{sec:ranks}
develop the identities and rank estimates needed at the remaining
exponents. Sections~\ref{sec:two}--\ref{sec:incidence} establish the
remaining necessary conditions and the local existence results for
exceptional matches. Section~\ref{sec:finish} combines these results
by induction to prove the converse and complete the classification.
Finally, Section~\ref{sec:split} proves the sharp dimension bounds.

\section{Pure inner forms and the root-number labels}\label{sec:packets}

\subsection{The period and the family of spaces}

Unless stated otherwise we use the \emph{Casselman--Wallach category},
the smooth moderate-growth Fr\'echet globalizations of \emph{Harish-Chandra modules}
(finitely generated $(\mathfrak g,K)$-modules with finite
multiplicities for a maximal compact $K$; \cite[\S2.3.1, \S4,
\S5.1, \S10.3, Theorem 10.6]{BK}). Subrepresentations in such chains are closed, and surjections are open.
We call a representation \emph{unitarizable} if it admits a continuous positive-definite invariant Hermitian form; we use unitary in this smooth sense (\cite[Theorem 2.7(5)]{AV} for the irreducible case).
Functionals are continuous; $\widehat\otimes$ is the completion for
the strongest locally convex topology making the tensor map jointly
continuous. Induction includes the \emph{half modulus} $|\det(\operatorname{Ad}|_{\operatorname{Lie}N})|^{1/2}$
for the unipotent radical $N$: $\times$ for $\mathrm{GL}$, $\rtimes$ for $\mathrm{SO}$.

To define the \emph{Bessel period}, take $V$ to be the larger space. Write $q$ for its
symmetric bilinear form. An admissible inclusion has
\[
         V=W\perp\mathbb{R} z_0\perp\bigoplus_{i=1}^r(\mathbb{R} z_i+\mathbb{R} z_{-i}),
\]
where the last $r$ summands are hyperbolic planes with dual isotropic bases
and $q(z_0,z_0)\ne0$. Let $N$ be the unipotent radical of the parabolic in
$\mathrm{SO}(V)$ stabilizing the flag from $\langle z_r\rangle$ through
$\langle z_r,\ldots,z_1\rangle$. For a fixed nontrivial unitary additive
character $\psi:\mathbb R\to\mathbb C^\times$ put
\[
 H:=\Delta\mathrm{SO}(W)\ltimes N,\qquad
 \xi(gn):=\psi\left(\sum_{i=0}^{r-1}q(z_{-i-1},nz_i)\right)
 \quad(g\in\Delta\mathrm{SO}(W),\ n\in N).
\]
This is the convention of \cite[\S2.1]{Chen25}. The multiplicity is
$m(\pi,\sigma):=\dim\operatorname{Hom}_H(\pi\mathbin{\widehat\otimes}\sigma,\xi)$, with real points understood.
In codimension one this is an invariant bilinear form. We use $m$ in
either order, constructing the subgroup in the larger space. We allow
$W=0$, with the empty parameter and trivial group. The period is then
a Whittaker model for a split odd group. If the smaller space has dimension
one the period is the Whittaker model of the even group specified by that
line. In dimensions one and zero it is the ordinary pairing of two
trivial representations.

A \emph{pure form} is specified by a signature $(p,q')$ with the fixed dimension
and \emph{signed discriminant} \cite[(1.3)]{GP94}
\[
    \operatorname{disc}(X):=(-1)^{\lfloor(p+q')/2\rfloor+q'}.
\]
Here the discriminant determines the quadratic character used as the determinant of the even parameter. These are classes of quadratic spaces, so we
retain different pure forms even if the resulting real Lie groups are
isomorphic. Write $\Delta(X):=p-q'$ for the signature difference.
The relevant pairs in the family have the fixed two dimensions and
signed discriminants and satisfy
\[
                       |\Delta(V)-\Delta(W)|=1 .
\]
Indeed the negative indices differ by $r+\mathbf{1}_{\{q(z_0,z_0)<0\}}$,
with $r$ and the line's sign fixed by dimensions and discriminants.
This is the prescribed complement (\cite[\S2.2]{Chen25}).
Adding a hyperbolic plane
preserves both $\Delta$ and signed discriminant. Deleting any available
hyperbolic spaces independently therefore gives a relevant pair in the
new order, even if the larger side switches. Adding them back recovers
the two signatures.

Use the unique relevant quasi-split pair
(\cite[Remark 2.2.1]{CL}) and the Gross--Prasad generic data. The odd quasi-split difference is $1$ or
$-1$ according to its signed discriminant. The even difference is zero
for split type and twice the odd difference otherwise. On the even
quasi-split space the datum is specified by the class of a nonisotropic
line with split orthogonal complement and with discriminant the signed
discriminant of the odd space \cite[Proposition 12.1(4) and \S17]{GGP12}.
Keep this line in the central nondegenerate plane when deleting hyperbolic
planes. The resulting \emph{Levi subgroup}
(mapping isomorphically onto the parabolic quotient by its unipotent radical)
inherits the compatible datum in either dimension order. On the odd group the generic datum is unique. For tori and the
trivial group the unipotent datum is empty.

\begin{lem}[Outer transport]\label{lem:outer}
Changing an identification of an even orthogonal factor by an isometry
of determinant $-1$ preserves the Bessel multiplicity. The corresponding
transport on the dual parameters preserves the names of the Weil
multiplicity spaces and their determinant characters.
\end{lem}
\begin{proof}
For a larger even group use $-1$ on the smaller odd space and the identity
on the complement. It centralizes the smaller group and preserves $\xi$.
For a smaller even group extend a reflection by the identity on the
complement. Its conjugation on the larger odd group is inner, by multiplying
the implementing isometry by the central $-1$. This also preserves $\xi$.
Two determinant-reversing isometries differ by an inner transport.
On the quasi-split even group one can implement the outer action in the
last nondegenerate plane, preserving the prescribed line and the class
of the generic character. In the flag description of the character one
may negate the line fixed by the smaller group and fix its perpendicular
in this plane. There is thus no change of Whittaker normalization.
The parameter action is orthogonal conjugation, identifying all the
determinants. For a split torus the action is inversion. No such
identification is required in dimension zero.
\end{proof}

\subsection{The standard and its label}

Write $P$ for a Langlands parameter, also denoting its defining Weil
representation by $P$. Its decomposition by real exponents is
\[
 P=P_0+\sum_{i=1}^k(R_i+R_i^\vee),\qquad
 R_i=\rho_i\nu^{s_i},\qquad s_1\ge\cdots\ge s_k>0.
\]
Here $P_0$ is tempered (the \emph{bounded core}), the $\rho_i$ are bounded
irreducibles, and $R_i^\vee$ is the contragredient of $R_i$.
The decomposition includes a specified flag identification. Each positive
summand corresponds to $\dim\rho_i$ hyperbolic planes in the real space. If $\tau_i$ corresponds to $\rho_i$ on the real
general linear group, let the \emph{standard module} be
\[
 M_P(\pi_0):=\tau_1\nu^{s_1}\times\cdots\times\tau_k\nu^{s_k}\rtimes\pi_0.
\]
Its unique irreducible quotient, the \emph{Langlands quotient}, is denoted by $J_P(\pi_0)$.
In the inducing expression $\nu$ means the absolute determinant.
Factors of equal exponent are grouped into a single tempered general linear
representation. Products of unitary general linear representations
are irreducible \cite[\S7.2]{BR}, and a tempered such product is generic.
Here $\pi_0$ is a member of the packet of $P_0$.
If $P=\phi_A$, the positive exponents of $\rho S_j$ are
$(j-1)/2,(j-3)/2,\ldots$ down to the last positive value.
The core contains one $\rho$ for every odd $j$ in this list of blocks.

Write $\mathcal{S}_P:=\pi_0(Z_{\widehat G}(\operatorname{Im}P))$, with $\pi_0$
in this notation denoting connected components. A pair of non-self-dual types contributes a connected general linear
centralizer, and a self-dual type of the opposite sign contributes a
connected symplectic centralizer. Each
self-dual bounded type of the sign of the total space contributes an
orthogonal group on its multiplicity space. On the even side the product of
the determinants for odd-dimensional types must be one. In particular
\begin{equation}\label{eq:component}
                             \mathcal{S}_{P_0}\simeq\mathcal{S}_P .
\end{equation}
On the even group, when both real characters occur they supply one joint component. When
just one occurs it supplies none. On the odd group their multiplicity spaces
are symplectic and neither character supplies a component. For two-dimensional Weil types of the sign of the dual form, the
orthogonal multiplicity groups give independent determinant generators.

\begin{prop}[Real parabolic normalization]\label{prop:induction}
With the preceding actual Levi data, the $J_P(\pi_0)$, as $\pi_0$ varies
over the pure packet, are the members of the packet of $P$. The label
of each under \eqref{eq:component} is its original label. For induction
of a tempered general linear representation of parameter $D_0$ against
a tempered member $\pi_0$, the constituent labels of the tempered
parameter $P_0+D_0+D_0^\vee$ are exactly the extensions of its old
label, once each. The old component map extends by the identity on the
added summands.
\end{prop}

\begin{proof}
We give the comparison with the geometric normalization used below.
The real Langlands classification parametrizes the packet of $P$
by the Langlands quotients for the bounded parameter $P_0$ on the
specified Levi and in the positive chamber determined by that parabolic. Each quotient occurs
with multiplicity one. For the labels and the geometric normalization,
use the comparison of Arancibia Robert and Mezo
\cite[Theorem 1.1 and Corollary 5.10]{ARM} for tempered parameters,
with $J=\{1\}$ for pure forms; their introduction also explains the
extension to non-tempered packets by Langlands quotients.
The comparison identifies labels and pure forms for the fixed Whittaker datum.
Purity uses ordinary dual-group-equivariant \emph{local systems} (locally constant
sheaves; \cite[\S3.2]{AR}), without covering-kernel characters. The passage
from the Weil parameter to the geometric point preserves the component group by
\cite[Proposition 6.17]{ABV}.

For the positive exponents, the construction by Langlands quotients
uses the same essentially tempered Levi packet, with its internal
parametrization transported by the component-group isomorphism
\eqref{eq:component}. Indeed, the nonzero-exponent summands supply only
connected general linear centralizers, so the component group is that
of the bounded orthogonal factor. This is the extension of the
comparison to arbitrary parameters described in
\cite[pp.~21--22]{ARM}. It gives the asserted positive-chamber label.

For tempered induction with a nonzero residual quadratic space,
the compatibility of labels with normalized induction in the proof of
\cite[Lemma 5.1.1]{CL}, with compatible Whittaker normalizations,
gives the constituents with labels restricting to the inducing label,
each once. The component map in this description is the indicated
inclusion of multiplicity spaces; it is injective since their
determinants, including the joint determinant condition on real
characters, are unchanged on adding identity summands.

We reduce the zero residual space to this case. Thus the ambient space
is split of dimension $2a$, and its specified maximal isotropic flag
gives the full linear Levi. The case $a=1$ is the identity induction on
the split torus. For $a>1$, add a hyperbolic plane and choose a unitary
character $\xi$ of $\mathbb R^\times$ with nonzero imaginary exponent
so that neither $\xi$ nor $\xi^\vee$ occurs in $D_0+D_0^\vee$ or
in the parameters of the finitely many constituents of the original
tempered induction. The enlarged parameter adds $\xi+\xi^\vee$;
its component group is unchanged. The added split torus has parameter
$\xi+\xi^\vee$ in the specified orientation and trivial component group.
For induction from the full linear Levi in the enlarged space, grouping
the linear factors in the two orders gives the same representation:
the two tempered products $\xi\times\tau$ and $\tau\times\xi$ on
$\mathrm{GL}_{a+1}(\mathbb R)$ are irreducible with the same parameter
(\cite[\S7.2]{BR}), and induction in stages uses the same enlarged
maximal isotropic space. Here $\tau$ is the representation of $D_0$.
One grouping first induces $\tau$ to the original split group and then
adds $\xi$; the other first regards $\xi$ as the split-torus member,
then induces $\tau$ from that nonzero residual space. The latter has
all the prescribed extension labels, each once.

Induction of each original constituent with $\xi$ is irreducible and preserves its label by
\cite[Lemma 5.1.1]{CL}, applied with the original space as nonzero
residual. Equality of the two enlarged inductions implies that the
parameter of each original constituent is $D_0+D_0^\vee$, by
cancelling the added pair. This cancellation also retains orientation:
any conjugacy preserves the two new Weil lines with their respective
characters, hence has determinant one on the added plane and restricts
to special-orthogonal conjugacy on the original space.
The bijection and multiplicity statement of the same lemma then
transfer all the enlarged labels back to the original induction.
The pure forms are retained under the addition or removal of the
specified hyperbolic plane. This proves the zero-residual assertion.

The \emph{Kottwitz sign} of $\mathrm{SO}(p,q)$ is
$(-1)^{(pq-p_*q_*)/2}$ for its quasi-split signature $(p_*,q_*)$
\cite[(17.24)(g)]{ABV}; it is unchanged by adding hyperbolic planes.
The \emph{signed standard classes} (standard classes multiplied by this sign) therefore agree with these ordinary label comparisons.
\end{proof}

For a zero even core one keeps the actual maximal isotropic flag.
If two orientations give different parameters, use the one specified
by $P$. A split two-dimensional torus is a useful limiting case:
its full linear Levi amounts to an identification with $\mathrm{GL}_1$ and
parabolic induction there is the identity. For a nonsplit real
two-dimensional torus the two pure presentations can have the same
underlying torus. The specified pure form is part of the member.
The packets of the zero group and of a fixed one-dimensional space
are singletons. These conventions include every empty factor that will
occur after deleting inducing blocks.

\subsection{The root numbers and the upper bound}

Represent a component of $\mathcal{S}_P$ by an involution $s$ acting
trivially on the positive pairs, and let $U=P^{s=-1}$ be its negative
eigenspace. This is a self-dual Weil module
of even dimension, by the determinant condition or the symplectic form.
Against the opposite parameter $Q$ define
\begin{equation}\label{eq:root}
 \chi_Q(s):=\det(U)(-1)^{\dim Q/2}\det(Q)(-1)^{\dim U/2}
                         \,\varepsilon(\tfrac12,U\otimes Q,\psi).
\end{equation}
Here $\det(U)(-1)$ denotes evaluation of the determinant character
at $-1$ via local reciprocity, and similarly for $Q$;
$\varepsilon(\tfrac12,-,\psi)$ denotes the local epsilon factor at the central
point. The pair of labels in
Theorem~\ref{thm:main} is $(\chi_{\phi_B},\chi_{\phi_A})$.
See \cite[(2.3.4)]{CL}. Since $\det(U\otimes Q)=1$ by even dimension
and self-duality, scaling $\psi$ leaves the sign unchanged.

\begin{lem}\label{lem:neutral}
Replacing $Q$ by $Q+R+R^\vee$ in \eqref{eq:root} makes no change.
In particular the full prescription reduces to the two bounded cores.
\end{lem}
\begin{proof}
With $D'=U\otimes R$, epsilon duality for the same additive character
gives
\[
 \varepsilon(\tfrac12,D',\psi)\varepsilon(\tfrac12,(D')^\vee,\psi)=\det(D')(-1)=\det(U)(-1)^{\dim R}.
\]
The factor from $\det R$ disappears since $\dim U$ is even.
This cancels precisely the change of the first determinant in
\eqref{eq:root}. The other determinant is unchanged.
\end{proof}

\begin{prop}[The possible pair]\label{prop:upper}
For prescribed $P,Q$ there is at most one nonzero pair of irreducible
quotients over all relevant pure forms, with multiplicity at most one.
The only candidate is obtained from the distinguished tempered core
pair and has labels \eqref{eq:root}. On its two standard modules the
space of periods is exactly a line.
\end{prop}
\begin{proof}
Pullback and the standard-module multiplicity formula give
\begin{equation}\label{eq:upper}
 m(J_P(\pi_0),J_Q(\sigma_0))
       \le m(M_P(\pi_0),M_Q(\sigma_0))=m(\pi_0,\sigma_0).
\end{equation}
The equality is \cite[Theorem 5.0.1]{Chen25}:
the inducing general linear representations are tempered after grouping
equal positive exponents, and the residual representations are irreducible
tempered. The formula holds whether or not the two standards are
irreducible. Deleting the prescribed hyperbolic planes gives precisely
the relevant family for the residual dimensions, since it preserves
the signed discriminants and signature differences; adding them back
is its inverse. Proposition~\ref{prop:induction} identifies the forms
and their labels under this correspondence.
The tempered case of \cite[Theorem 1.0.1]{Chen25}
(due to Luo), with \cite[Theorem 2.3.2]{CL} for the root-number label,
gives precisely one pair on the right, with multiplicity one. For a trivial smaller
group this is the Whittaker normalization, including the choice of line
in the even case. Lemma~\ref{lem:neutral} proves the label assertion.
\end{proof}

We will also pull back to the complete standard of a constituent of an
induction. The right hand side of \eqref{eq:upper} then uses \emph{that
constituent's} tempered core. A nonzero period on an arbitrary \emph{finite-length}
module (one with a finite composition series) gives a nonzero period on some constituent by taking the first
nonzero restriction along a composition series and passing to its quotient.
This implication does not require additivity of multiplicities.

\subsection{A sign on a sum of neighbors}

For a good two-block $\rho S_2$, every summand in $D(\rho)$ has the sign
of the first dual group. When they occur in the first core let $s_\rho$
act negatively on one copy of each and positively on its complement.
It is an actual component, since $\det D(\rho)=1$. At $\rho=I_1$
one uses a negative direction in each of the two zero-character spaces
as well as the direction in the $I_2$ space.

\begin{lem}[Neighbor sign]\label{lem:neighbor}
Let $b_\rho$ be the number of copies of $\rho$ in the opposite bounded
core. Then
\begin{equation}\label{eq:neighborsign}
                              \chi_Q(s_\rho)=(-1)^{b_\rho}.
\end{equation}
\end{lem}
\begin{proof}
Take $\psi(x)=e^{2\pi i x}$ and abbreviate the epsilon factor
at $1/2$ by $\varepsilon$. The real and complex Tate factors and induction
from $\mathbb{C}^\times$ give $\varepsilon(\mathbf{1})=1$, $\varepsilon(\epsilon)=i$ and
$\varepsilon(I_a)=i^{a+1}$, including $a=0$ by multiplicativity.
Consequently for integers $a\ge0$, $t>0$,
\begin{equation}\label{eq:epsilonI}
 I_a\otimes I_t=I_{a+t}+I_{|a-t|},\qquad
             \varepsilon(I_a\otimes I_t)=(-1)^{1+\max(a,t)} .
\end{equation}
These follow from induction from $\mathbb{C}^\times$ and the two angular
weights. Reversing the convention for the additive character conjugates
the individual constants and leaves the displayed product unchanged.

Discard dual pairs, including equal pairs of the wrong sign, using
Lemma~\ref{lem:neutral}. This leaves $b_\rho$ unchanged modulo two.
For $\rho=I_k$ both determinant corrections are one. The contribution
of $I_t$ in the other core is
$(-1)^{\max(k-1,t)+\max(k+1,t)}$, negative exactly for $t=k$.
Each character contributes $(-1)^{k+1}$, also at $k=1$ since tensoring
$\mathbf{1}+\epsilon$ by either character preserves it. The total dimension of the opposite core is even, so its number of
characters is even. For $\rho=\mathbf{1}$ or $\epsilon$, the other core has $b_{\mathbf{1}},b_{\epsilon}$
characters of these types and $c$ even-index two-dimensional types.
The epsilon product is $(-1)^{b_{\mathbf{1}}+b_{\epsilon}+c}$ and the second
determinant contributes $(-1)^{b_{\epsilon}+c}$. This gives
$(-1)^{b_{\mathbf{1}}}=(-1)^{b_{\epsilon}}$ as required, since
$b_{\mathbf{1}}+b_{\epsilon}$ is even.
\end{proof}

We sometimes evaluate \eqref{eq:root} formally on a prospective
two-dimensional type or on $\mathbf{1}+\epsilon$ before that summand is present.
Only on generators that actually occur do these numbers prescribe
a packet label. In particular \eqref{eq:neighborsign} gives the same
parity for the two character counts. It gives no equality of those counts.

\subsection{The example in dimension four}\label{sec:example}

Let $V$ have signature $(1,3)$ and $W$ have signature $(0,3)$. The
complement is a positive line. Take
\[
                 A=\mathbf{1} S_3+\epsilon,\qquad B=I_{2r-1}\quad(r\ge1).
\]
The even signed discriminant is negative and $\det A=\epsilon$.
The compact $\mathrm{SO}(2)$ remaining in the even isotropic-line Levi has
trivial representation of parameter $\mathbf{1}+\epsilon$. Indeed the two
infinitesimal weights are zero and the determinant is $\epsilon$.
The positive character $\nu$ is the half modulus of this parabolic.
Integration of densities on its flag space therefore gives the trivial
quotient, belonging to $\Pi_A$. On the compact $\mathrm{SO}(3)$ the irreducible
representation of highest weight $r-1$ has infinitesimal coordinate
$r-1/2$. The only bounded symplectic parameter with this coordinate
is $I_{2r-1}$.

Restriction to the compact $\mathrm{SO}(2)$ contains weight zero once for
every $r$. The upper bound by tempered restriction
(Proposition~\ref{prop:upper}) thus picks out the above trivial quotient
and the indicated compact representation as the only candidates.
Both component signs are $-1$ for all $r$ by \eqref{eq:root}, since
$\varepsilon(I_{2r-1})^2=1$ at the central point in our convention. Restriction
of the trivial quotient to $\mathrm{SO}(0,3)$ gives
\[
                       d(A,B)=\begin{cases}1&r=1,\\0&r>1.\end{cases}
\]
This argument uses only the standard-module upper bound and ordinary
compact representation theory. The distinction between $I_1$ and
the other angular weights is already necessary here.

\section{Induction and comparison of periods}\label{sec:lifts}

\subsection{Adding hyperbolic planes}

Write $\pi[\mathbf t]$ for induction by one spherical character
$\nu^{it_i}$ for each added hyperbolic plane, with $\mathbf t$ real.
For finite-length inputs and Lebesgue-almost every choice of parameters,
\begin{equation}\label{eq:pad}
 m(\pi[\mathbf t],\sigma[\mathbf u])>0
                   \quad\Longleftrightarrow\quad m(\pi,\sigma)>0.
\end{equation}
There is no restriction on the new order of the dimensions. For
irreducible inputs the multiplicities are equal, by the irreducibility
assertion below and multiplicity one.

For the elementary operation $(N,M)\mapsto(N,N+1)$, $N>M$,
induce on the member of smaller dimension. The forward construction in
\cite[Proposition 5.4.1]{Chen25} preserves nonvanishing (see also its
Lemma 5.0.6, stated for finite-length inputs). For the converse,
its closed-orbit jet quotients (5.3.4) and the quotient of the
open-orbit model by the embedded Bessel model (5.3.10)--(5.3.12)
have no invariant functional in general position. This follows
first for irreducibles from Proposition 5.3.2(2) and (5.3.11).
By the projection formula for Schwartz induction
\cite[\S5.1, Propositions 5.1.1--2]{Chen25}, each graded piece has the variable input factors as tensor
factors of the inducing datum. Exactness of both functors therefore extends the vanishing
to finite-length inputs, by their composition series and the union
of their exceptional sets. Use Corollary 5.1.5 of that paper for
the complete filtrations. Restriction in the two exact sequences
now injects the enlarged space of functionals into the old one.
Changing the sign convention for the Bessel character amounts to
rescaling successive isotropic basis vectors by alternating signs.
A nonzero complex polynomial cannot vanish identically on the
totally real imaginary slice, so these exceptional sets are null there too.

Alternating the sides from either pair reaches the same sufficiently
large consecutive dimensions. Choose the same auxiliary characters on each side along both paths. The final modules agree by
induction in stages and commutation of unitary general linear products,
with Lemma~\ref{lem:outer} for flags. Fubini gives \eqref{eq:pad};
measurability uses fixed separable Fr\'echet models on the maximal
compact subgroup (\cite[\S2.2]{Ban}), with countably many increasing defining seminorms.
Every nonzero functional satisfies $|f(v)|\le np(v)$ for all $v$, for some
defining seminorm $p$ and integer $n\ge1$, and has absolute evaluation at
least a positive rational on a member of a fixed countable dense set. The
set of linear forms with this bound for fixed $n,p$ is compact for pointwise convergence, as a
closed subset of a product of compact disks. Equivariance and the evaluation
bound are closed there, hence projection along this set is closed. Taking the countable union
gives measurability. The same choice works for any finite list of
comparisons with common positions.

For an irreducible input choose the new coordinates with nonzero imaginary
parts distinct up to sign and disjoint from both signs of the old imaginary
parts. All crossing coroots (\cite[Definitions 5.2, 16.4]{AV}) have
nonreal pairing. The stabilizer fixes the
new signed coordinates and lies in the old Weyl group, including the even
sign constraint in type $D$. A single old zero of a split torus cannot be
reflected by itself. Thus \cite[Hypotheses 5.1 B, D and Theorem 5.4]{Ren}
gives irreducibility with the old parameters fixed. The same reasoning
in type $A$ moves a new character through any prescribed irreducible
general linear input. We always choose enough hyperbolic planes for
\emph{all} deletions in the finite argument at hand, with spare planes
if a flag orientation is at issue. Isotropic flags inside a common
nondegenerate summand then give the required real parabolics.

\subsection{Pairs of blocks}

For a bounded type $\rho$, let $\tau_\rho$ be its unitary character or
\emph{discrete series} (square-integrable modulo the center).
For $b\ge1$ an integer, write $U(\tau,b)$ for the
Langlands quotient of
\[
 \tau\nu^{(b-1)/2}\times\tau\nu^{(b-3)/2}\times\cdots\times
 \tau\nu^{-(b-1)/2}.
\]
This is a unitary Speh representation; if $\tau$ is a character of
$\mathrm{GL}_1$, it is $\tau\circ\det$. We use \cite[(7.1)--(7.2), \S7.2, U(0), U(4)]{BR}.
In particular the product of unitary such quotients is irreducible and is
the \emph{head} (maximal semisimple quotient) for the combined list.
Dually, the \emph{socle} is the maximal semisimple subrepresentation.
Call a block \emph{bad} if it lacks good
parity. Nonself-dual blocks occur with their duals and self-dual bad
blocks occur with even multiplicity, since their multiplicity form is
alternating.

\begin{lem}\label{lem:pair}
Let $J$ belong to an associated packet. Every member of such a packet
is unitarizable. The induction $U(\tau_\rho,b)\rtimes J$ contains as
direct summands the associated representations obtained by inserting
$\rho S_b+\rho^\vee S_b$ with each extension of the old label. Conversely
one can remove such a pair by restricting the label. For a bad pair
the induction is irreducible.
\end{lem}
\begin{proof}
By \cite[Definition 22.6, Theorem 22.7(a)]{ABV} the members lie in the microlocal
Arthur packet. By \cite[\S1 and Theorem 3.4]{AR} its outer-automorphism
orbits are exactly those of the unitary Arthur packet of the pure
form, and outer transport preserves unitarity. Unitary finite-length inductions split: orthogonal complements on
finite-dimensional compact types are invariant under the Lie algebra
by skew-adjointness, hence globalize.

Normalized induction of a common Levi datum has the same class for
either parabolic: refine tempered data by their final limit-of-discrete-series
parameters (\cite[(6.4)]{AV}) and use equality of their characters at
imaginary twists (\cite[Theorems 6.1 and 9.2]{AV}). For compactly
supported smooth tests finite on both compact sides, the trace is entire
in the split twists by finite compact-type projection in the same model.
Continuation, density and character independence give equality at all
twists; expansion in standards handles general inputs. Thus negative
shifts sort on dual planes with inverse transpose. This realizes the smooth
\emph{contragredient} (globalization of the $K$-finite dual of the Harish-Chandra module, $K$ maximal compact):
a real matrix is similar to its transpose, and characters determine irreducibles
(\cite[Theorem 5.12]{AV}). Keep the actual flag, including its isotropic component.

By \cite[(15.1d)--(15.1f)]{AV}, the standard expansion of a simple
class has leading coefficient one; other terms have smaller norm
of the real part of the continuous Langlands parameter. The trace form for
general linear groups and half the trace form for orthogonal groups
agree on hyperbolic pairs, so squared norms add (including $ds^2$ from
a split-center shift $s$ in degree $d$) and sorting preserves them.
Only leading terms can therefore give the indicated heads.
At zero exponent Proposition~\ref{prop:induction} gives all tempered
extensions once. Restrict the label to identify its residual pure member
and reinduce to recover the given label and form. If the lifts differ
by orientation, use Lemma~\ref{lem:outer}.

For irreducibility take out all bad pairs together. The residual simple
is unitary and its coordinates are integral on even groups and strictly
half-integral on odd groups. These are precisely the residual hypotheses
of \cite[pp.~75--76, Proposition 5.5 and the preceding assumptions]{MR}.
In that notation a two-dimensional input $I_k\nu^{it} S_b$ uses
$t_i=k,\ s_i=2it$, a character uses $s_j=it$. At zero twist the parity
tests are on $k+b-1$ and $b-1$ respectively, with the sign of the dual
group. This includes a split residual torus: choose a common Cartan stable
under commuting real and compact conjugations. Use the transfer formula
for unnormalized cohomological induction of \cite[\S1.3, Lemma 2.2.2 and
Theorem 2.2.3(ii)]{Matumo}. On the residual group the mixed spaces
from the two gradings are copies of its defining module or its dual.
In the split torus case their weights occur in reciprocal pairs
with the same conjugation type. Hence the full determinant factors
in the transfer character cancel there, and the parabolic
half-moduli are positive and equal to one. This uses the specified
transfer character, not an arbitrary square root on the torus.
For empty residual the
coordinate condition is void.
Induction from the whole torus is the identity. The given member is thus the entire bad-product induction;
inserting a bad pair enlarges this product by induction in stages.
\end{proof}

\subsection{Two lifts and descent to the quotients}\label{sec:descent}

If $\alpha$ is generic irreducible on $\mathrm{GL}_d(\mathbb{R})$ and $\pi_0,\sigma$
are irreducible, then
\begin{equation}\label{eq:generic}
           m(\alpha\rtimes\pi_0,\sigma)\ \ge\ m(\pi_0,\sigma).
\end{equation}
By multiplicity one on the right it suffices to lift nonvanishing.
Use \eqref{eq:pad} to make the induced side larger by one,
so the opposite side exceeds the residual by $2d-1$. The added
characters pass through $\alpha$ by the preceding separation argument.
Apply \cite[Proposition 5.4.1]{Chen25} to the irreducible enlarged
residuals and return by \eqref{eq:pad}, which allows reducible outputs.

Shortening a block of maximal length $j$ to $j-2$ removes the leading factor
$\tau\nu^s$, $s=(j-1)/2$. Omit length zero. Shorten both members
of a bad pair together, using their tempered generic product for $\tau$.
If $\pi^-$ is the resulting quotient, we have
\begin{equation}\label{eq:twoflags}
 M\twoheadrightarrow\tau\nu^s\rtimes\pi^-\twoheadrightarrow\pi,
 \qquad \pi\hookrightarrow\tau^\vee\nu^{-s}\rtimes\pi^- .
\end{equation}
For the first assertion use exactness and uniqueness of the simple head
of the complete standard $M$. For the second use the contragredient
standard on the opposite full flag \cite[Theorems 6.1 and 9.2]{AV}.
Pass there through the shorter contragredient quotient and dualize.
In coordinates on the opposite initial plane the inverse transpose
gives the displayed factor. Both arguments also work after an invertible
interchange, performed on the dual standard as well.

\begin{lem}[Closed orbit]\label{lem:closed}
For $s\ge1/2$, the embedding in \eqref{eq:twoflags} and a period on
$\pi^-,\sigma^-$ give a period on
$\pi,\tau\nu^{s-1/2}\rtimes\sigma^-$.
\end{lem}
\begin{proof}
Arrange dimensions $N,N-1$ with the first larger, by \eqref{eq:pad}.
Evaluate the embedding at an isotropic $d$-plane $D$ in the smaller
space. The image is nonzero by transitivity and dense by irreducibility
of the exterior tensor product on the Levi. Pair the two general linear
factors and apply the residual period. The total power of the absolute
determinant on the stabilizer is
\[
     (N-d-1)/2-s+(N-d-2)/2+s-1/2=N-d-2.
\]
This is the density of the compact variety of such planes in the smaller
space. Integrate there. A smooth section of the second induction
supported sufficiently near a nonzero fiber pairing gives a nonzero
integral. Continuity follows in the smooth compact-subgroup model.
\end{proof}

We also need to restore a bad pair of two-blocks together with the
matching two opposite singletons. Given a period on $\pi_0,\sigma_0$,
the required irreducibles are $U(\tau,2)\rtimes\pi_0$ and
$\tau^\vee\rtimes\sigma_0$ by Lemma~\ref{lem:pair}. Use
\eqref{eq:generic} on $J'=\tau\nu^{1/2}\rtimes\pi_0,\sigma_0$.
The embedding $U(\tau,2)\hookrightarrow\tau\nu^{-1/2}\times
\tau\nu^{1/2}$ gives the preceding integral at $s=1/2$ with first
fiber $\tau\boxtimes J'$, pairing $\tau$ against $\tau^\vee$.

Here density needs an argument since $J'$ may be reducible. In the
$2d$-plane picture restrict to planes $L\supset D$. Smooth sections
on this closed submanifold extend by local retractions and a partition
of unity, also for Fr\'echet fibers. At every $L$ the general linear
embedding evaluated at $D$ has dense image by irreducibility of the
two-factor fiber. In adapted local frames the map is constant. Finite
sums of scalar smooth sections times fixed vectors are dense in the
smooth topology, so the induced evaluation is dense on the smaller
flag variety. The radical acts by a shear killed by the general linear
evaluation, and the exponent is $(N-2d-1)/2+d/2-1/2$ as required.

Finally suppose $M\twoheadrightarrow P\twoheadrightarrow\pi$ and
$M'\twoheadrightarrow Q\twoheadrightarrow\sigma$ come from the two
complete standards. A nonzero period on each of $(P,\sigma)$ and
$(\pi,Q)$ suffices. Their pullbacks span the same line by
\eqref{eq:upper}, hence kill both kernels. The descended form is
continuous by openness of the quotient maps.

\section{Flag geometry and kernels for blocks of length two}\label{sec:adj}

\subsection{Geometric conventions}\label{sec:flags}

Use complex flag varieties and constructible complexes over $\mathbb C$ (\cite[\S1.5]{DCM}).
Set $K[n]^i=K^{i+n}$ with differential $(-1)^n d$. A local system $L$
on a smooth $d$-dimensional orbit is perverse as $L[d]$ \cite[Definition 2.3.1, \S2.7]{DCM}. The object denoted by
$L[-d]$ in the convention preceding \cite[(7.10d)]{ABV} has this same
degree $-d$. Write $\operatorname{IC}$ for the perverse middle extension and $\operatorname{IC}^0$
for its translate with open local system in degree zero.

For the orthogonal problem we use the flag description when all coordinates
are integral on the even group or all strictly half-integral on the odd.
This holds for data consisting entirely of good blocks. Put $c:=\delta$
and let $B_0$ be the dual bilinear form, $B_0^t=cB_0$. With $\lambda$
the infinitesimal weight and $j$ the generator of $W_{\mathbb{R}}$ outside
$\mathbb{C}^\times$, set
\[
 y:=e^{\pi i\lambda}\phi(j),\qquad H:=B_0y,\qquad
 y^2=c,\quad y^tB_0y=B_0,\quad H^t=H .
\]
The orthogonal coset for a nonsplit group is included. By
\cite[Propositions 5.6, 6.17, 6.16 and 7.14(d)--(e)]{ABV}, one passes
first to $(y,F(\lambda))$, and then, on the conjugacy component of $y$,
to flags for $R:=\widehat G$ with action of $K_y:=Z_R(y)$. Indeed
$e^{2\pi i\lambda}$ is central. The induced bundle description preserves
ordinary stabilizer characters and geometric multiplicities. Equivalently
one fixes the flag and lets its actual parabolic act on the conjugates
of $y$. For the general linear group decompose into eigenspaces of the
exponential first, and rescale $y$ on each to an involution.

For a parameter $v$ including its ordinary label, let $M_v,J_v$ denote
its standard and simple, and $e(v)$ its real-form Kottwitz sign. Thus $e(v)J_v$ is its \emph{signed simple class}.
The perfect pairing of \cite[Theorem 1.24]{ABV} gives
\begin{equation}\label{eq:stalk}
 \langle e(v) M_v,\mu_w\rangle=\delta_{vw},\qquad
 \langle e(v) J_v,\operatorname{IC}^0_w\rangle=\delta_{vw},
\end{equation}
where $\mu_w$ is the unshifted local system extended by zero.
Thus the coefficient of $e(w)J_w$ in $e(v)M_v$ is the multiplicity
of the label of $v$ in the alternating stalk cohomology (\cite[\S1.5, (6)]{DCM}) of $\operatorname{IC}^0_w$ there. The
ordinary equivariant sector parametrizes actual pure forms
\cite[\S3.2, (22)--(24)]{AR}. In the fixed-$y$ presentation we use
the same exponential and infinitesimal character and labeled simples
of that sector, not stable sums. Signs below concern restrictions of
these labels. The same convention removes the common
smooth shift in the fixed-$y$ presentation.

The \emph{grades} are the eigenvalues of $\lambda$ on the defining space;
Call the step $F_t$ of grades at least $t$ a \emph{prefix}.
In a weight basis the entries of a bounded type are fixed for $H$,
meaning that they form nondegenerate blocks on their own grades. A
positive $I_k\nu^s$ and its dual give $H$-pairings of grades
\begin{equation}\label{eq:exchanges}
 (k/2+s,k/2-s),\quad(s-k/2,-s-k/2).
\end{equation}
Each such pairing has an upper and a lower entry in grade order.
A character $\chi\nu^s$ gives the pairing $(s,-s)$ with $y$ acting
by $e^{\pi i s}\chi(j)$ on the upper entry. These descriptions follow by
pairing opposite grades for $B_0$ and exchanging angular weights at
fixed real exponent for $\phi(j)$. At zero retain both eigenspaces.

\begin{lem}\label{lem:flags}
A connected family of self-dual flags with all ranks of $H$ on pairs of
prefixes constant lies in one $K_y^\circ$-orbit.
\end{lem}
\begin{proof}
For arbitrary flags the ranks determine the $\mathrm{O}(H)$-orbit. In the
smallest nonzero prefix split off a nonisotropic line if possible.
Otherwise choose nonzero $e$ there and $f$ in the first prefix with $H(e,f)=1$.
Replacing $f$ by $f-H(f,f)e/2$ makes it isotropic. Projection
onto their plane is $x\mapsto H(x,f)e+H(x,e)f$, which preserves
every prefix by minimality. Iterate on the orthogonal complement.
Double differences of the ranks determine the resulting pairing counts.
On such an orbit reversed $B_0$-perpendicularity induces
$g\mapsto ygy^{-1}$ on $\mathrm{O}(H)$, with fixed identity component
$K_y^\circ$ since $B_0=Hy^{-1}$. Its fixed flag locus is smooth;
averaging the differential of the orbit map makes every
$K_y^\circ$-orbit open there. Each complement is open as well,
so a connected family lies in one orbit.
\end{proof}

\subsection{Some general linear interchanges}\label{sec:glorder}

Two factors $\tau_\rho\nu^s,\tau_{\rho'}\nu^{s'}$ may be interchanged
isomorphically at real gap $1/2$, and at gap one when $\rho\ne\rho'$.
Use \cite[Proposition 6.6(6)]{AV}: the split difference must be real.
For characters, the half gap is nonintegral and at unit gap distinct
signs exclude the required parity $+1$. For complex roots with angular
difference $a$ (weights $\pm k/2$ or $0$), integrality of the sum forces
$|a|\ge1/2$ at half gap and $|a|\ge1$ at distinct-type unit gap, contrary
to the strict bound $|a|$ below the gap. Internal roots are imaginary.
Irreducibility and equality of classes (Lemma~\ref{lem:pair}) give the isomorphism.

\subsection{A symmetric matrix calculation}

On the rank-$r$ orbit under \emph{congruence} $H\mapsto g^tHg$, for $g\in\operatorname{GL}_b(\mathbb{C})$ and symmetric $b$ by $b$ matrices $H$, put
$k=b-r$. Write $\alpha=+,-$ for the trivial character and the
determinant character of the orthogonal factor of the stabilizer.
Let $F_\alpha(b,k)$ be the Euler characteristic of the stalk at zero
of its $\operatorname{IC}^0$, with either sign giving one for $r=0$. Then
\begin{equation}\label{eq:binom}
\begin{split}
 F_+(b,k)&=\binom{\lfloor b/2\rfloor+
      \mathbf{1}_{\{b\text{ odd},\,r\text{ even}\}}}{\lfloor r/2\rfloor},\\
 F_-(b,k)&=\mathbf{1}_{\{r\text{ even}\}}
                  \binom{\lfloor b/2\rfloor}{\lfloor r/2\rfloor}.
\end{split}
\end{equation}
Set both to zero outside $0\le k\le b$.
For the trivial local system, apply \cite[Corollary 5.3]{LR} with
$n=b$, $i=0$ and $j=r$, removing the shift by the dimension of the
rank-$r$ stratum. For the determinant local system with $r$ odd, the
central element $-I$ acts by $-1$ on the local system and hence on
its middle extension. Its action on the stalk at zero is trivial
because the stabilizer at zero is connected, so this stalk vanishes.
For $r>0$ even, the symmetric-matrix theorem of \cite[Theorem 4.1, p.~1959]{Raicu} identifies
the determinant extension with the module denoted there by $C_k^2$
if $k$ is odd and $C_k^1$ if $k$ is even. Its Remark 1.5 gives the \emph{conormals} (covectors annihilating the orbit tangents) in the characteristic cycle
(\cite[(1.3)]{LR}): the rank-$r$
conormal has multiplicity one (the local system has rank one);
the only other component is the rank-$(r-1)$ conormal when $k$
is even. Then $b$ is even, so its Euler obstruction at zero vanishes
(\cite[(1.2), Corollary 5.3]{LR}). The local index formula
\cite[(1.5)]{LR}, with the perverse shift removed, gives
$F_-(b,k)=\binom{\lfloor b/2\rfloor}{r/2}$ for even $r$.

Pascal's identity gives, for $k\ge1$,
\begin{equation}\label{eq:pascal}
 F_\alpha(b+1,k)=F_\alpha(b,k-1)
                +\mathbf{1}_{\{\alpha=(-1)^{k+1}\}}F_\alpha(b,k+1).
\end{equation}
Indeed the ranks are $b+1-k,b+1-k,b-1-k$ respectively. The upper
argument increases for $+$ exactly at odd $k$, and for $-$ at even $k$
when the rank is even. At zero the formulas are
$F_+(b+1,0)=F_+(b,0)$ and $F_-(b+1,0)=F_-(b,1)$.

\begin{prop}[Kernel at an adjacent pair]\label{prop:kernel}
Assume bounded data of good parity and only good positive factors of
exponent $1/2$. Choose a type $\rho$ of such a factor. For even groups
and $\rho=I_{2t-1}$, $t\ge2$, we also allow arbitrary positive real
characters $\chi\nu$, $\chi=\mathbf{1},\epsilon$. Write
\[
 C=\rho\nu^{1/2}+\rho\nu^{-1/2},\qquad D_0=D(\rho),\qquad v=nC+x
\]
where $x$ has no $C$ and has label $\eta$. The head of
$\tau_\rho\nu^{1/2}\rtimes J_v$ is $J_{(n+1)C+x}$ once.
Every other constituent retains the old label on $x$ and has
\begin{equation}\label{eq:kernel}
\begin{array}{c|c|c}
 &\text{parameter}&\theta(s_\rho)\\ \hline
 n>0 &(n-1)C+2D_0+x&(-1)^n\\
 n=0 &D_0+x&+1 .
\end{array}
\end{equation}
Use only the orientation obtained from the specified flag.
\end{prop}

\begin{proof}
\par\smallskip\noindent\textbf{Normal directions.}\enspace
First suppose all these pairings are adjacent. In the fixed-flag picture let
$T_t$ span the upper entries of grade $t$. Then $yT_t=T_{1-t}$. The upper and
lower entries separately span $B_0$-isotropic subspaces. Use dual bases for $H$
on their sum. In the space of invertible symmetric matrices the normal
entries to the general linear parabolic orbit are precisely $ij$ with
\begin{equation}\label{eq:normal}
         d_i>d_{p(j)},\qquad d_j>d_{p(i)},
\end{equation}
where $d_i$ is the grade and $p$ the pairing permutation. Indeed the
entry of $X^tH+HX$ at $ij$ uses only $X_{p(j),i}$ and $X_{p(i),j}$,
each of which contributes to no other unordered entry. If $i$ is
not an upper entry, the second inequality forces $d_j\ge d_i+1$, since the
grades lie in a single integer translate. Then $d_{p(j)}\ge d_j-1$
contradicts the first. Thus both indices are upper entries and the two
inequalities force their grades to coincide.

The involution $H'\mapsto cB_0(H')^{-1}B_0$ has derivative
$D\mapsto-y^tDy$ and intertwines the involution
$g\mapsto B_0^{-1}g^{-t}B_0$ on the flag parabolic. Its fixed locus
near $H$ gives a $B_0$-isometry $y'=B_0^{-1}H'$ with $(y')^2=c$.
For the intertwiner $g=1+c^{-1}y'y$ the product $g^\dagger g$
commutes with $y$ ($\dagger$ is the $B_0$-adjoint). Thus
$g(g^\dagger g)^{-1/2}$ intertwines by an isometry near the identity.
Taking fixed tangent spaces by averaging preserves surjectivity.
Since $DH^{-1}D=0$ on the upper-entry blocks, the exact inverse identity
$(H+D)^{-1}=H^{-1}-H^{-1}DH^{-1}$ shows that the affine slice $H+D$
with $D=-y^tDy$ lies in the fixed locus. The action map from the product
of the flag parabolic with this slice is therefore smooth at $(1,0)$.
Each pair of grades gives one independent symmetric matrix.
At $t=1/2$ the eigenvalues $i,-i$ give two separate symmetric matrices
with no mixed entries.

\par\smallskip\noindent\textbf{Ranks and labels.}\enspace
On the sum $T$ of the upper entries put $A=y|_T$. In the $H$-dual bases
of upper and lower entries, $B_0$ has off-diagonal blocks $A^t,A^{-1}$.
A grade-preserving $P$ on $T$ commuting with $A$ extends by $P^{-t}$
on the lower entries, preserving $H$, $B_0$ and the flag. These transformations
realize all congruences at one grade of each paired pair, and on each
eigenspace at $1/2$. Split off the radical of $D$ grade by grade,
choosing complements related by $A$ (and eigenspace by eigenspace at
$1/2$). On an invertible rank part the shear
\[
 \begin{pmatrix}1&-D^{-1}\\0&1\end{pmatrix}^t
 \begin{pmatrix}D&1\\1&0\end{pmatrix}
 \begin{pmatrix}1&-D^{-1}\\0&1\end{pmatrix}
             =\operatorname{diag}(D,-D^{-1})
\]
preserves the flag and $B_0$ by $D^{-1}A^t=-A^{-1}D^{-1}$, and has
determinant one. The new $y$ for the diagonal form sends
$(u,v)$ to $(-AD^{-1}v,A^{-t}Du)$; it pairs opposite grades and
replaces each rank unit of $C$ by $D_0$ by \eqref{eq:exchanges}. At $t=1$ it exchanges the two zero spaces
and gives one $\mathbf{1}$ and one $\epsilon$. A rank reflection acts
with the same determinant on the paired entries and hence as $s_\rho$,
including the simultaneous reflection on the two zero spaces.
At $1/2$ the two matrices both create $I_1$, with signs restricted
from the \emph{same} final label.

The congruence groups are transitive at each rank tuple. Their
stabilizers have connected off-diagonal kernels with reductive quotients,
the orthogonal group of each rank part and the general linear
group of its nullity. The latter and the old paired-block groups are
connected. Thus restriction to the slice gives the product of the
indicated determinant systems. Smooth pullback and external product
for middle extension \cite[\S4.2]{BBD} give the product of
\eqref{eq:binom} in \eqref{eq:stalk}, with the required old restriction.
The smooth image contains a neighborhood of the initial point, hence
meets every orbit whose closure contains it. Each rank tuple gives one
orbit by the congruences and determinant-one shears above. Conversely,
on the prefix $F_t$ the radical of the restricted form has dimension
equal to the number of remaining upper entries at grade $t$: all pairs
with upper grade strictly higher are already paired within the prefix. At
$1/2$, for $y'=B_0^{-1}(H+D)$, this radical is
$F_{1/2}\cap y'F_{1/2}$, so the two eigenspace dimensions of $y'$
separate the two kinds of remaining upper entries.
Thus the rank tuple is determined by the orbit. All changes of bases
used in the congruences and shears have determinant one; if odd-dimensional
summands appear, the outer ambiguity disappears.

\par\smallskip\noindent\textbf{Extra character factors.}\enspace
In the additional even case the initial flag satisfies
\[
              \operatorname{rank} H(F_s,F_{s-1})=\dim F_s\qquad(s\ge2).
\]
These are open conditions. They force a partner of a grade $s\ge2$
to have grade at least $s-1$. Together with reflection they leave only
adjacent pairings outside the middle three grades, where one also
allows $(1,-1)$. For the chosen upper entry of grade $t\ge2$,
\eqref{eq:normal} requires $d_j>t-1,\ d_{p(j)}<t$, forcing an upper entry of the same
grade. For its lower entry the inequalities $d_j>t,\ d_{p(j)}<t-1$ are
impossible. The same applies on the mirror. Thus one has a smooth chart
given by the parabolic action on
\[
                     (H_{nC}+D_{\rm ext})\oplus H_x',
\]
where $D_{\rm ext}$ is the chosen symmetric matrix with its mirror and
$H_x'$ varies in the entire residual flag problem. This follows by the
same tangent argument since all remaining normal entries are residual.
The count of $C$ is the nullity on $F_t$, zero on the residual open set.
At rank $r$ the result is $kC+rD_0+z$, $k=n-r$, for a residual orbit
$z$. One recovers the residual orbit by subtraction. The added pairings
have connected centralizer and both fixed endpoints now have even Weil
dimension. Isometries aligning their multiplicity splittings thus have
total determinant one. Any remaining determinant adjustment is already
available in the residual if it has an odd orthogonal type. Otherwise
the orientation is inherited unchanged. For empty residual keep the
specified embedding. The signed coefficient for a fixed final label is
therefore
\[
             F_\alpha(n,k)\,c(x,z;\eta,\theta|_z),
             \qquad \alpha=\theta(s_\rho),
\]
where $c$ is the entire residual stalk coefficient. It can have arbitrary
multiplicity. For $r=0$ either choice of undefined sign gives one.

\par\smallskip\noindent\textbf{Multiplication in the standard basis.}\enspace
Induction adds one $C$ to each signed standard, by \S\ref{sec:glorder}
and Proposition~\ref{prop:induction}; the positive block contributes
no new component character. Define a linear map on signed simple
classes by the head and the extra terms in \eqref{eq:kernel}, using
each compatible label once. We compare this map with induction on
signed standard classes. For a fixed target $kC+rD_0+z$ with
$k+r=n+1$ the contributions apart from the common residual factor are
\[
\begin{array}{c|l|c}
 \text{old count}&\text{condition}&\text{factor}\\ \hline
 k-1 & k\ge1 & F_\alpha(n,k-1)\\
 k+1 & r\ge2,\ \alpha=(-1)^{k+1} & F_\alpha(n,k+1)\\
 0 & k=0,\ \alpha=+1 & F_\alpha(n,0).
\end{array}
\]
For a fixed final label, each row determines its restriction on
the intermediate actual component group: on surviving multiplicity
spaces a reflection has the same determinant after block inclusion,
and vanished spaces give no generator. In the entirely adjacent
case the other matrix factors are unchanged. The same residual
coefficient is used in all rows.
By \eqref{eq:pascal} and its zero boundary the sum gives $F_\alpha(n+1,k)$.
Thus the two maps agree on the signed standards. At a fixed
infinitesimal character the allowed orbits form an upward-closed
set for the closure order: every orbit denser than an allowed orbit
satisfies the same open conditions and is described by the slice.
Consequently the signed standards on this finite set and its signed
simples are related by a unitriangular change of basis. Equality on
the standards proves equality on the simples without assuming the
desired composition factors.
All labels used are ordinary, with actual simple objects on pure forms.
A positive signed coefficient must have identical real-form signs on
undoing \eqref{eq:stalk}, by nonnegativity of actual multiplicities.
Finally the induction is a nonzero quotient of the full standard, so
its head is the unique standard head.
\end{proof}

\subsection{Ordinary relevance suffices}\label{sec:ordinary}

\begin{prop}\label{prop:ordinary}
If \eqref{eq:ordinary} holds, the associated packets have a period.
\end{prop}
\begin{proof}
Induct on the sum of dimensions of the positive inducing factors and
then on total standard dimension. A shortening $j\mapsto j-2$ decreases
just $X_j$ by one, keeping the bounded core. Use both members for a bad
pair. Along a matching chain goodness is simultaneous on the two sides.
Dual counts agree and wrong-sign self-dual counts are even, so pairs
can be matched together. For tempered inputs use tempered GGP.

Order the maximum lengths $j\ge j'$, allowing zero. If $j=j'\ge2$,
shorten separately on each side. No longer opposite block needs
the lost supply. Apply \eqref{eq:generic} to both inductive periods
and descend by \S\ref{sec:descent}. If $j>j'$ and $j\ge3$, then $j'=j-1$.
Shorten the longer alone or shorten both matched partners. The altered
demand and supply in the second operation decrease together.
The first period lifts by \eqref{eq:generic}, the second by
Lemma~\ref{lem:closed} at $s=(j-1)/2$. Use the same two complete
standards since the actual core labels are unchanged. All auxiliary
dimension changes take place after invoking induction.

For $j=2>j'$ remove bad pairs together with matching singletons
and restore them by the last construction of \S\ref{sec:descent}.
Remaining bad bounded pairs are unused. Delete them and restore them
by \eqref{eq:generic} and Lemma~\ref{lem:pair}. Now write $a>0$ for a
two-block count and $b\ge a$ for the opposite supply. If $b>a$ remove
one block and two opposite singletons. The inequality persists.
Use Lemma~\ref{lem:closed} at $1/2$. The opposite induction is a sum
of tempered members by Proposition~\ref{prop:induction}, so a period
on it suffices. If $b=a$, remove only the two-block and lift by
\eqref{eq:generic}. A nonzero restriction to the kernel would give
a constituent with a period. By \eqref{eq:kernel} it has sign
$(-1)^{a-1}$ on $s_\rho$, whereas \eqref{eq:upper} and
\eqref{eq:neighborsign} require $(-1)^b$. Thus the form descends.
\end{proof}

\section{Restriction of inducing blocks: necessity for long blocks}\label{sec:restrict}

Let $V=W\perp\mathbb{R} e$ with $\dim V=N$ and set $H=\mathrm{SO}(W)$. In this section
$H$ denotes a real group. On $H$ take a standard
\[
 S=\eta_1\nu^{v_1}\times\cdots\times\eta_l\nu^{v_l}\rtimes T
          \twoheadrightarrow\sigma
\]
with tempered $T$, $0<v_i\le v$, $\eta_i$ unitary characters or discrete
series modulo center of degrees $b_i=1,2$ respectively. Put $v=0$
for an empty list. Write $S_{\widehat i}$ for deletion of one occurrence.
All pairings are continuous and all residual representations $R$ in
inductions have finite length in the Casselman--Wallach category.
Throughout, enlarge the split rank as needed by \eqref{eq:pad}.

\begin{prop}\label{prop:extract}
Let $\tau=\tau_\rho$ have degree $d=1$ or $2$.
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item For $s\ge0$, suppose $s+1/2>v$, or $s+1/2=v$ and the list has no
$\tau\nu^v$. Then
\begin{equation}\label{eq:remove}
 m(\tau\nu^s\rtimes R,\sigma)>0\ \Longrightarrow\ m(R,\sigma)>0.
\end{equation}
\item If $u\ge v$ and $u>0$, then
\begin{equation}\label{eq:speh}
 m(U(\tau,2)\nu^u\rtimes R,S)>0
 \ \Longrightarrow\ \exists i\quad
 v_i=u,\quad \eta_i\simeq\tau,\quad m(R,S_{\widehat i})>0 .
\end{equation}
\item At $u=0$ with $\sigma$ irreducible tempered,
\begin{equation}\label{eq:zero}
 m(U(\tau,2)\rtimes R,\sigma)>0
 \ \Longrightarrow\ \exists\,\sigma^-\text{ tempered}\quad
 P_{\sigma^-}=P_\sigma-\rho-\rho^\vee,\quad m(R,\sigma^-)>0.
\end{equation}
\end{enumerate}
In the last assertion the subtracted pair must occur, with two copies
for a self-dual type. The displayed parameters use the induced actual flags.
\end{prop}

\subsection{An extremal exponent}

\begin{lem}[Extremal exponent]\label{lem:extremal}
For an isotropic $d$-plane $D$ of $W$ use $W_D=D^\perp/D$ and the
stabilizer $P=L_\alpha N_P$, with $\alpha(t)$ acting by $(t,1,t^{-1})$
on $D\oplus W_D\oplus D^*$, using a dual isotropic space $D^*$ to
realize $W_D$ as the orthogonal complement of $D\oplus D^*$, $t>0$. Let $F$ be a smooth moderate-growth
Fr\'echet module for $L_\alpha=\mathrm{GL}(D)\times\mathrm{SO}(W_D)$, possibly
nonadmissible (compact-type multiplicities need not be finite). A \emph{weight-$z$ covector} satisfies $f(F(\alpha(t))w)=t^z f(w)$;
a \emph{generalized weight-$z$ covector} satisfies $f\circ(dF(\alpha'(1))-z)^m=0$ for some
positive integer $m$. Suppose a nonzero continuous bilinear form satisfies
\begin{equation}\label{eq:bil}
 B(F(m)w,S(mn)x)=\delta_P^{1/2}(m)B(w,x),\qquad m\in L_\alpha,\quad n\in N_P .
\end{equation}
Then $F$ has a nonzero continuous generalized-weight covector for
$\alpha$ of real part at most $dv$. If $F=\tau\nu^u\boxtimes E$,
where $\tau$ is a unitary character or discrete series modulo center
of degree $d=1,2$ and $u\ge v$, $u>0$, a nonzero form as above
forces $u=v$, and gives an index $i$ with $v_i=u$, $\eta_i\simeq\tau$
and a nonzero invariant form on $(E,S_{\widehat i})$ for
$\mathrm{SO}(W_D)$.
\end{lem}

\begin{proof}
We give the details, including the equality case. The tempered
Jacquet estimates below apply to the admissible factors of $S$;
for $F$ only the continuous covector in \eqref{eq:bil} is used.
For a parabolic positive on its radical the normalized zeroth restriction
on Harish-Chandra vectors is
$\delta_P^{-1/2}\otimes (E/\mathfrak{n}_P E)$, the normalized Lie algebra \emph{coinvariants}, with
$\delta_P=|\det(\operatorname{Ad}|_{\mathfrak{n}_P})|$. Its central exponents for tempered
$E$ have nonnegative real part in the expanding direction, strictly
positive on proper parabolic directions for discrete series modulo
center. See \cite[Definitions 3.1, 3.5, Lemma 3.4 and Remark 3.6]{YD} and
\cite[Proposition 4.3, Lemmas 4.4, 4.6, 4.8]{Ban}. In the latter's opposite radical convention, Lemma 4.8 restricts
minimal exponents to the split center of the parabolic. Choose its
positive chamber opposite to the expanding direction $H_\alpha=\alpha'(1)$,
so its half-sum restricted there is $-\rho_P$, where $2\rho_P$
is the trace on the radical. Thus its estimate (33) for an unnormalized
weight $\zeta$ is $-\Re(\zeta-\rho_P)(H_\alpha)\le0$. The half
modulus includes real root-space multiplicities; unitary split-central
characters contribute zero real part.
In particular, the normalized expanding Borel weight for $I_k\nu^{it}$
has real part $k/2$, by strictness and the two infinitesimal weights.

Let $Q=L_\beta N_Q$ be the inducing parabolic of $S$. Integrating
\eqref{eq:bil} over $H/P$ yields a nonzero form on the normalized
induction of $F$ and $S$, by testing locally at a nonzero fiber value.
On each diagonal orbit choose commuting defining \emph{cocharacters} $\alpha,\beta$ (algebraic homomorphisms from the multiplicative group), using the real Bruhat decomposition (\cite[\S\S2.1, 2.5]{Ban}). For $J=P\cap Q$
the density character on the common Levi is
\begin{equation}\label{eq:density}
 \delta_J=(\delta_P\delta_Q\delta_{Q\cap L_\alpha}
                                      \delta_{P\cap L_\beta})^{1/2}.
\end{equation}
Indeed opposite joint weight spaces have reciprocal absolute determinants.
A weight positive for both contributes once, one positive and one zero
also once, and opposite signs cancel. This works on disconnected
stabilizers as well. By the trace pairing the conormal space is
$\mathfrak{n}_P\cap\mathfrak{n}_Q$ and has strictly positive $\alpha$-weights.

Choose a maximal orbit in the support and an invariant open set there
on which the support lies on that orbit. A nonzero highest transverse
symbol gives a covector on the two normalized fibers times a symmetric
power of the conormal, with values in the orbit density. To see this
for the stated topology, on a relatively compact chart continuity
bounds the order by finitely many derivatives and fiber seminorms.
A shrinking normal cutoff and Taylor's formula give factorization through
the corresponding jets. Transitivity makes the bound uniform on the
orbit. Use the least such order. The top Taylor coefficient of the
test section is covariant, hence the indicated conormal sign.
In moving frames pull back to the group by integration along stabilizer
fibers, locally surjective by a product chart and a bump of integral one.
An invariant distribution there is Haar measure times a continuous
fiber covector, by density of decomposable tests. Right translation
gives the density law. Equivalently fix the first flag and use
$P$-covariance on $H/Q$, where the orbit density is $\delta_J/\delta_P$.
This version requires no admissibility for $F$.

Filter the conormal symbol by sums of joint weights at least $h$.
At the largest $h$ on which the form is nonzero, both internal
unipotent groups act trivially on its graded symbol, since they
raise the sum. Invariance therefore gives a form on the respective fiber coinvariants. The symbol covariance on the common
Levi is $\delta_J/(\delta_P\delta_Q)^{1/2}$, precisely the product of
the two internal half moduli by \eqref{eq:density}. Passing to normalized
coinvariants cancels these factors, the first trivial on $\alpha$.
On the second fiber the dense Harish-Chandra vectors have finitely
many generalized central weights in their algebraic coinvariants.
Choose a generalized weight $z$ on the second coinvariant space
and a pure conormal weight $h$ on which the symbol is nonzero.
After the normalization just described, differentiating the covariance
in the $H_\alpha$ direction gives
\[
 f_x\big((dF(H_\alpha)+z+h)w\big)
       =-f_{(dS_{\rm norm}(H_\alpha)-z)x}(w),
\]
where $f_x$ is the continuous first covector obtained by fixing
the second vector and the symbol, and $dS_{\rm norm}$ denotes the
differentiated action on the normalized second coinvariants.
Iteration kills the right side by the generalized weight condition.
Thus a nonzero first covector has generalized weight $-z-h$.
This uses only the continuous pairing and the finite weight
decomposition on the admissible side, not an algebraic-to-smooth
coinvariant comparison for $F$.

Let $r_i,q_i$ count the weights $+1,-1$ of $\alpha$ on block $i$ and
$p$ the positive count on the residual space. Then $d=p+\sum(r_i+q_i)$.
The second exponent, before adding the nonnegative symbol weight, has
real part at least
\[
       \sum_i(r_i-q_i)v_i
       =-dv+pv+\sum_i\{r_i(v+v_i)+q_i(v-v_i)\}.
\]
This proves the bound, in any isotropic dimension $d$.

In particular a diagonal invariant form on
$(\rho\nu^s\rtimes E,\sigma)$ for $H$ vanishes if $\rho$ has unitary
central character and $\Re s>v$: apply the homogeneous-space density
argument to the induction on $H/P$ to get \eqref{eq:bil}, then the
central weight has real part $d\Re s>dv$. This proves the leading-index
vanishing used in the orthogonal case of \cite[Theorem 5.1.11]{Chen25}
directly, including moderate-growth residual $E$.

For $F=\tau\nu^u\boxtimes E$ with $u\ge v$, $u>0$, equality forces
$u=v$, zero normal order, $p=r_i=0$, and $v_i=u$ on every used block.
A discrete-series block of degree two is either taken whole
or cut by a proper parabolic in its general linear factor.
In the latter case the expanding central direction of the proper
Levi is noncentral in the original general linear factor, so the
normalized Jacquet estimate is strict.
For degree one this leaves a single character block.
For degree two there is one other possibility: two whole character
blocks. They have equal real exponent $u$. Their induced flag on
the source two-plane is a line, and along its proper Borel direction
$\operatorname{diag}(t,t^{-1})$ the sum of their normalized real
weights is $u-u=0$ in either order. The determinant shift of the
source is also trivial in this direction. Its discrete series,
however, has strictly positive normalized real exponent there.
The modulus factors have already been canceled on the common
Levi, and the transverse order is zero. Thus this alternative is
impossible and one whole block is used.
The Levi coordinates $g,g^{-t}$ give $\eta_i\simeq\tau$, including
the imaginary twist and the real sign. On the residual group the
remaining density law is \eqref{eq:bil} with the roles interchanged
for the parabolic of the other entries. Compact integration gives a
nonzero $\mathrm{SO}(W_D)$-invariant form on $E,S_{\widehat i}$.

At $u=v=0$ realize a tempered $\sigma$ as a summand of induction
from discrete series modulo center on a cuspidal Levi
\cite[Theorem 6.1 and Proposition 6.6(4)]{AV}. Record a final
split $\mathrm{SO}(1,1)$ as $\mathrm{GL}_1$ with empty residual. Use this induction for
$S$ with all shifts zero. Strictness on the residual discrete series
forces $p=0$. Each used block is taken whole with one orientation and
the same Borel argument excludes two distinct character lines.
The two orientations allow $\eta_i=\tau$ or $\tau^\vee$. In either
orientation the two opposite inducing summands of the hyperbolic
linear block enter the full parameter as the pair
$\rho+\rho^\vee$, not as two copies of the same member of a
nonself-dual orbit. Deletion therefore removes precisely this pair.
The residual induction splits into tempered members.

We will use the scalar version of the estimate. An $N_P$-invariant
continuous covector on $S$ of normalized generalized weight $z$ has
$\Re z\ge-dv$. Take a nonzero eigen-covector by applying powers of
the shifted generator. Write $L_\alpha=\alpha(\mathbb{R}_{>0})\times L^1$
using absolute determinant one on $D$. Integrate the covector on
$S(l^{-1})x$ against Schwartz functions of $l\in L^1$. This gives
\eqref{eq:bil} for the left regular action with weight $-z$.
Moderate growth gives continuity, localization gives nonvanishing.
In $\mathrm{GL}_4$ the same calculation with $\alpha(t)=\operatorname{diag}(tI_3,1)$
bounds the normalized $(3,1)$-weights of the quotient $U(\tau,2)$
for $d=2$ below by $-1/2$: the two inducing blocks meet the three
dimensions in counts $(2,1)$ or $(1,2)$ at shifts $1/2,-1/2$.
The half modulus is $t^{3/2}$, so the unnormalized bound is $1$.
\end{proof}

\subsection{The open orbit and the column character}

\begin{proof}[Proof of Proposition~\ref{prop:extract}]
Write the inducing module as $U_a\nu^s$ with $a=1,2$ for a single
factor and $a=2,4$, $s=u$ for $U(\tau,2)$. At zero pull the tempered
member back from the cuspidal induction just described. In
\eqref{eq:remove} keep the given quotient except for upper estimates.

\par\smallskip\noindent\textbf{The two orbits.}\enspace
On the closed locus of isotropic $a$-planes $L\subset W$ the normal
space is $\operatorname{Hom}(L,V/W)$ by the isotropy equations. A symbol of degree
$h$ gives \eqref{eq:bil} with first general linear factor
$U_a\nu^{s+1/2}\otimes\operatorname{Sym}^h\mathbb{C}^a$. Indeed the determinant exponent
of the radical in dimension $N$ is $N-a-1$, one more than on $W$.
The weight $a(s+1/2)+h$ exceeds $av$ except possibly in the equality
case of \eqref{eq:remove} at $h=0$, excluded by the missing type.
The period thus restricts nontrivially to the open locus.

Set $l=a-1$. Take $L=D+\mathbb{R}(e+y)$ with $\dim D=l$ and
$y\in W_D$ of norm opposite to $e$. Write $Z=y^\perp\subset W_D$,
identified with $L^\perp/L$. \emph{Witt extension} (extending an isometry between subspaces to the ambient
nondegenerate space) gives transitivity, with spare rank for the determinant. The stabilizer in $H$ is
$(\mathrm{GL}(D)\times\mathrm{SO}(Z))N_D$ where $N_D$ is the radical at $D$.
On $L$ it acts through $\mathrm{GL}(D)\ltimes D$, the \emph{mirabolic subgroup}
fixing the quotient $L/D$ pointwise. A radical block $X:W_D\to D$ maps to the column $Xy$, and the skew
center and the action on the residual $Z$ are trivial there.
The two half moduli have exponent $(N-a-1)/2$. The fiber law therefore
gives a nonzero trilinear covector $\ell$ on the three inputs
$U_a\nu^s,R,\sigma$ transforming by $\delta_D^{1/2}$, with $S$
in place of $\sigma$ in \eqref{eq:speh}. For $a=1$ this is already
\eqref{eq:remove}.

\par\smallskip\noindent\textbf{A space for residual induction.}\enspace
We use the following relation between residual induction and invariant pairings. Let $L'$ be the residual
orthogonal group and $J'$ the group $\mathrm{SO}(Z)$ or $\mathrm{SO}(Z)N_d$ occurring
below. In both groups left and right Haar measures agree. Incorporate the required character into
the $J'$-module $R$. Complete $C_c^\infty(L')$ in the seminorms
$\int\|g\|^a|Df(g)|\,dg$ for all nonnegative integers $a$ and monomials
of left and right derivatives $D$, using the maximum of $1$ and the
matrix norms of $g,g^{-1}$. Call the result $\mathcal{A}$. Left and right
translation are smooth of moderate growth by submultiplicativity,
the polynomial adjoint bounds and differentiation on the dense tests.
Use the \emph{Hausdorff quotient}
\[
 E=(\mathcal{A}\mathbin{\widehat\otimes} R)/
 \overline{\operatorname{span}}\{f(\cdot j)\otimes R(j)r-f\otimes r\}.
\]
A $J'$-pairing $\lambda$ with a moderate-growth module $T'$ becomes
an $L'$-pairing by
\[
             \int_{L'} f(g)\lambda(r,T'(g^{-1})t)\,dg .
\]
Growth gives continuity and a bump at the identity tests nonvanishing.
Conversely on compact tests put $T'(g)t$ into the last argument in moving
frames. The resulting left invariant distribution is Haar integration
times a continuous covector, and the relations give $J'$-invariance.
The change of frames on compactly supported vector tests is justified
in the projective completion by local Fourier series after a cutoff.
The coefficients decrease to arbitrary order in each seminorm, whereas
the cut-off scalar modes have polynomial growth. Density proves the
assertion with any commuting variables. For the determinant character
on $\mathrm{GL}_2$ the column is trivial. Apply this passage with $L'=\mathrm{SO}(W_D)$
to obtain \eqref{eq:bil} and apply Lemma~\ref{lem:extremal}, then
recover the residual form.

\par\smallskip\noindent\textbf{Zero frequency.}\enspace
For the remaining two cases take a Schwartz function $f$ on $D^*$.
Let $U(f)$ act by integrating its inverse Fourier transform on the
additive column $D$, with multiplier $f(\lambda)$ at $\psi\circ\lambda$.
The distribution
\[
                 (f,w,r,z)\longmapsto \ell(U(f)w,r,z)
\]
is nonzero by an approximate identity. Polynomial growth of the column
action bounds it by a finite Schwartz seminorm times continuous input
seminorms, uniformly in the inputs. Support at zero would thus give a common finite order.
Column derivatives multiply the test by linear forms, so $\ell$ would
kill all sufficiently high products of derivatives, again by an
approximate identity. At the highest nonzero derivative order $h$, commutativity of the
column and vanishing of order $h+1$ give a pairing on its coinvariants
with $\operatorname{Sym}^h D$. Diagonal invariance gives $N_D$-invariance
on the last input, since the extra first-input derivatives vanish. Use the preceding
residual test and pull back to $S$. The bound in \eqref{eq:bil} is
$lv$. For the four-plane case the unnormalized weight is at least
$3u+1+h>3v$. For the discrete series it is $s+(1+k)/2+h>v$.
The continuous covector supplied by the estimate remains nonzero
on some fixed residual input and then on dense Harish-Chandra vectors
of the first factor; it contradicts these coinvariant weight bounds.
Thus the distribution is nonzero off zero.

\par\smallskip\noindent\textbf{The nonzero spectral orbit.}\enspace
In moving frames on $D^*\setminus0$, the distribution is
$\int f(\mu)\ell_\mu(\mathbf v)\,d\mu$, with $\mathbf v$ denoting the
three vector inputs. The same transitive-distribution argument gives
smooth dependence on each fixed input. From
$U(g)U(f)U(g)^{-1}=U(f\circ g^t)$ and change of variables,
\[
 \ell_{g^{-t}\lambda}(g\mathbf v)
       =\delta_D(g)^{1/2}|\det g|\,\ell_\lambda(\mathbf v).
\]
The identity $U(f)U(h)=U(fh)$ gives the character $\lambda$ on the
first column and its inverse on the last variable through $Xy$.
This is an open orbit, so no transverse derivatives occur.
Take $\lambda$ the last coordinate and $D_0=\ker\lambda$.
The stabilizer has matrices $\left(\begin{smallmatrix}b&x\\0&1\end{smallmatrix}\right)$.

Before the real twist, the unnormalized twisted column quotients are
\begin{equation}\label{eq:ags}
        (\tau_2)_{D,\lambda}=\mathbb{C},\qquad
        U(\tau_2,2)_{D,\lambda}=|\det b|^{1/2}\tau_2(b),
\end{equation}
where $\tau_2$ denotes the discrete-series input and $x$ acts trivially.
In the notation of Gourevitch and Sahi
\cite[Lemma 4.1.1, (14) and Lemma 4.4.1(4)]{GS}, the representations
with zero imaginary twist are $\delta(2,k)$ and $\delta(4,k)$
respectively: the former has infinitesimal coordinates $\pm k/2$
and the latter is its two-block Speh Langlands quotient.
The two representations have depth two, and their normalized second
derivatives are the smooth globalizations of $\delta(0,k)=\mathbb C$
and $\delta(2,k)$, respectively, by \cite[\S4.1.3, Theorems 4.1.9, 4.3.1]{AGS}.
By \cite[Definition 3.0.2, Theorem 3.0.8 and Corollary 3.0.9(2)]{AGS} the twisted column
quotients are Hausdorff; the remaining ordinary column acts trivially. Undoing the sole
twist $|\det|^{-1/2}$ gives \eqref{eq:ags} with its quotient topology.
All assertions commute with the unitary determinant twist
(and the sign twist fixes both representations by
\cite[Lemma 4.1.1]{GS}); then restore the real twist $\nu^s$.

After \eqref{eq:ags} the density on $b$ is
$\delta_D^{1/2}(b)|\det b|^{1-1/2}=\delta_{D_0}^{1/2}(b)$.
Write $D=D_0+\mathbb{R} d_*$ with $\lambda(d_*)=1$. The remaining column and
$N_D$ generate $N_{D_0}\rtimes N_{d_*}$ relative to the ordered decomposition
$D_0,d_*,W_D,d_*^*,D_0^*$. Indeed $x$ gives the column from $d_*$,
the $D_0$-rows of $X$ give the columns from $W_D$, and the skew center
supplies $D_0\wedge d_*$ and $\wedge^2D_0$. Only the $d_*$-row against
$y$ carries the character. This is the desired Bessel character up to
rescaling by the line torus. For $a=2$ this proves \eqref{eq:remove}.
For $a=4$ use the residual test with $J'=\mathrm{SO}(Z)N_{d_*}$ in
$\mathrm{SO}(W_{D_0})$. Apply \eqref{eq:bil} with first factor $\tau_2\nu^u$
and recover the period with the specified block deleted. At zero
choose a tempered summand carrying the residual form. This proves
\eqref{eq:speh} and \eqref{eq:zero}.
\end{proof}

In any odd codimension we apply these implications after \eqref{eq:pad}
and the separated interchanges, then remove the auxiliary characters
using the same comparison. For \eqref{eq:zero} choose these characters
disjoint from $\rho,\rho^\vee$. In the residual tempered decomposition
each added pair has connected centralizer and its induction stays
irreducible. Thus deleting it recovers a member of the required
unaugmented packet.

\subsection{All lengths at least four}\label{sec:long}

Suppose a period exists. Shorten any current longest block using
\eqref{eq:twoflags} and \eqref{eq:remove}, since $s+1/2>v$ then.
One may remove the members of a bad pair successively, with ordinary
Langlands data during the intermediate step. For fixed $j\ge4$
truncate both maxima to $j$ and the second further to $j-1$.
This changes neither $X_j$ nor $Y_{j-1}$.

Put $s=(j-1)/2$, $u=s-1/2$ and $a=X_j(\rho)>0$. On the first side
there are $a$ factors of type $\tau_\rho$ at $s$ and at least $a$ at
$s-1>0$. Bring the two rows of $a$ forward by \S\ref{sec:glorder}.
Across gap one only different types need crossing. Their combined
quotient is $(U(\tau_\rho,2)\nu^u)^{\times a}$ by the unitary product
and head property after removing $\nu^u$. The full head factors through
this induction. Pull back the opposite period to its standard and apply
\eqref{eq:speh} $a$ times via \eqref{eq:pad}: the maximum exponent stays
$\le u$, and each step deletes a distinct $\tau_\rho\nu^u$, initially
$Y_{j-1}(\rho)$ in number. This proves~\textup{(\ref{it:long})} in both directions.

\section{The relative resolvent identity}\label{sec:res}

\subsection{The diagonal entry}

Choose a complex orthonormal basis ending on the fixed line.
For $m=N-1$, with matrix units $E_{ij}$ of the defining module $D_N$, put
\[
 F_{ij}:=E_{ij}-E_{ji},\quad
 b:=(F_{ij})=\begin{pmatrix}B&u\\-u^t&0\end{pmatrix},\qquad
 c_N:=(N-2)/2,\quad X:=b-c_N,\quad z:=w+c_N .
\]
The quadratic spaces have dimensions $N,m=N-1$; the defining
tensor module $D_N$ has dimension $N$, the standard representation
of the dual group has degree $N-(N\bmod 2)$, and there are
$\lfloor N/2\rfloor$ infinitesimal coordinates.
The extra defining weight in odd dimension is zero; it accounts for
the factor $w-1/2$ below. The split Casimir for half the trace form acts
as $-b$ on a tensor with $D_N$. Since the defining Casimir is $N-1$, we have
$X=(1+1\otimes C-C_{\rm diag})/2$, where $C$ denotes the Casimir.
Use the Harish-Chandra isomorphism in shifted coordinates $\lambda_i$ (\cite[Definition 5.3, Theorem 5.4]{AV}) to define
\[
 S_N(w):=\prod_{i=1}^{\lfloor N/2\rfloor}(w^2-\lambda_i^2),
 \qquad P_N(w):=(w-1/2)^{N\bmod 2}S_N(w).
\]
For $N=0$ put $P_0=S_0=1$ and take all matrix pole orders to be zero.
The inverses below are formal series at infinity. Compare the relative
Capelli calculation in \cite[\S4.2, (4.4)]{Fan}.

\begin{prop}\label{prop:diagonal}
For $R(w):=(w-X)^{-1}$ in the matrix enveloping algebra,
\begin{equation}\label{eq:diag}
       P_N(X)=0,\qquad P_N(w)R(w)_{NN}=(-1)^m P_m(1/2-w).
\end{equation}
\end{prop}
\begin{proof}
On an algebraic irreducible of shifted parameter $\lambda$, tensoring
with $D_N$ replaces the \emph{Weyl numerator} $A_\lambda=\sum_{v\in W}\det(v)e^{v\lambda}$
by $\sum_\eta A_{\lambda+\eta}$ (Weyl group $W$, defining weights $\eta$).
Singular terms vanish; each constituent comes from a shift.
The Casimir difference $2(\lambda,\eta)+\|\eta\|^2$ gives the
$X$-eigenvalues $\pm\lambda_i$ and, for the odd zero weight, $1/2$. Complete
reducibility proves the first identity on these modules. Their matrix
coefficients span the coordinate ring by products of matrix entries.
They separate the enveloping algebra since a nonzero invariant differential
operator is detected on a finite jet at the identity, and all such jets
lift on the smooth affine group. This proves the universal identity.
The two-dimensional torus has weights $\pm1$ and the one-dimensional
case gives $X=1/2$ directly.

Filter by product length (Poincar\'e--Birkhoff--Witt), assigning $w$
degree one, and write $b_{\rm cl}$ for the matrix of highest symbols of
the entries of $b$. The highest symbol of $P_N(w)$ is
$\det(w-b_{\rm cl})$ by the graded Harish-Chandra projection to the Cartan
and density of its conjugates. Since its coefficients are central,
division of $P_N(w)-P_N(X)$ by $w-X$ gives a polynomial matrix $P_NR$
of total degree at most $N-1$. Its leading symbol is the classical
adjugate of $w-b_{\rm cl}$.

Set $P=P_N(w)$, $Q=(-1)^mP_m(1/2-w)$ and $d=R_{NN}$. For
$v=(z-B)^{-1}u$ one has
$[F_{ab},v_i]=\delta_{bi}v_a-\delta_{ai}v_b$ for $a,b\le m$,
first for $u$ and then by preservation under left multiplication
by $B$. Hence $(Bv)_i=\sum_j v_jF_{ij}+(m-1)v_i$ and
\[
 v^t=-u^t(m-1-z-B)^{-1},\qquad
 d^{-1}=z-\sum_{i,j}u_i u_j[(m-1-z-B)^{-1}]_{ji}.
\]
The second identity is the Schur complement of $z-B$.
Since $m-1-z=c_m+1/2-w$, the first characteristic identity for size
$m$ makes $d^{-1}Q$ a polynomial of total degree at most $N$ (multiply
on the right, since $Q$ need not be central in the larger algebra).

Put $A=Pd$, $C'=d^{-1}Q$. Then $AC'=PQ$. In the graded polynomial
domain the adjugate calculation gives the leading symbol
$Q^0=\det(w-B_{\rm cl})$ of $A$, hence the leading symbol of $C'$
is $P^0=\det(w-b_{\rm cl})$. These monic polynomials are coprime over
the field of fractions of the symmetric algebra: on specializing to
a skew tridiagonal matrix with successive nonzero entries $s_i$,
the leading determinants satisfy
$d_j=wd_{j-1}+s_{j-1}^2d_{j-2}$, $d_0=1,d_1=w$, so consecutive
ones are coprime. Their resultant is therefore not identically zero.

Write $D'=A-Q$, $E'=C'-P$. By centrality of $P$,
$D'P+QE'+D'E'=0$. Both differences have strictly lower total degree
than the polynomials they subtract. If both are nonzero the leading
terms of $D'P$ and $QE'$ must cancel, as $D'E'$ has smaller degree
than either. Coprimality then forces $Q^0$ to divide the leading symbol
of $D'$, impossible since its $w$-degree is less than $m$.
If one difference vanishes the other vanishes by the domain property.
This gives $Pd=Q$.
\end{proof}

\subsection{Pole orders of the last row}

For an irreducible $M$ define $h_M(t)$ as the number of its infinitesimal
coordinates in $\{t,-t\}$, counting a zero once. For complex $t$ this
is a signed pair of values. Let $p_M(t)$ be the multiplicity of the root
$t$ of $P_N$, $r_M(t)$ the pole order of the full matrix $R$ there, and
$\Delta_M(t):=p_M(t)-r_M(t)$ the nonnegative difference. Thus $r_M(t)$ is the \emph{nilpotence
index} of $X-t$ on the generalized $t$-space, zero for the absent space.
Contragredience preserves the orders by transposing both the defining
module and the other factor. Outer transport conjugates the matrix.

Let $\pi,\sigma$ be irreducible in consecutive dimensions, $\pi$ larger.
A nonzero period gives $T:\pi\to\sigma'$, the space of continuous linear forms on $\sigma$.
Write $\omega=\sigma^\vee$ for its smooth contragredient. By
\eqref{eq:diag},
\begin{equation}\label{eq:scalar}
 TR_{NN}(w)=t(w)T,\qquad
 t(w):=(-1)^m P_m(1/2-w;\omega)/P_N(w;\pi).
\end{equation}
Denote by $\ell(w)$ the pole order of the whole last row after $T$,
zero for a regular row, and put $s(w):=p_\pi(w)-p_\omega(1/2-w)$.

\begin{lem}\label{lem:row}
At every complex point $w$ one has
\begin{align}
 r_\pi(w)&\ge\ell(w)\ge\max(0,s(w)),\notag\\
 \ell(w)+\ell(-w)&\ge p_\pi(-w)-\Delta_\omega(w+1/2).\label{eq:rowtwo}
\end{align}
If $\ell(w)>0$, the map $T p_N$, with $p_N$ the last-coordinate
projection, restricts to a nonzero period on
$(X-w)^{\ell(w)-1}\ker(X-w)^\infty$ paired with $\sigma$.
\end{lem}
\begin{proof}
The first bound is immediate. Put $S=TR_{11}, H=TR_{21}, C_*=Tu$,
using the two-by-two block decomposition, and let $B_\omega$ act
on the target. The same vector commutator as above, and the left
resolvent equation, give
\begin{align*}
 H^t&=t(w)(m-1-z-B_\omega)^{-1}C_*,\\
 (z-B_\omega)S&=TI+C_*R_{21},\\
 (z-1-B_\omega)S&=(1-t(w))TI+(H_j u_i)_{ij}.
\end{align*}
For the first use $R_{21}(z-B)+d u^t=0$ and
$\sum_j[F_{ij},R_{Nj}]=(m-1)R_{Ni}$ to move the entries of $B$
through $T$. The last follows from the middle one using
$[u_i,R_{Nj}]=R_{ij}-\delta_{ij}d$.

Fix $w_0$, set $a=w_0+c_N$ and let $L$ project to the generalized
$a$-eigenspace of $B_\omega$ (the \emph{primary projection}); put $D=B_\omega-a$. Put $l=\ell(w_0)$,
$v=\ell(-w_0)-s(-w_0)$. On the image of $L$, the factor $z-1-B_\omega$ is invertible near
$z=a$; the last equation therefore bounds $LS$ by order $l$.
Replacing $w$ by $-w$ in the first equation replaces $m-1-z$ by
$z$. Division by $t(-w)$ bounds $L(z-B_\omega)^{-1}C_*$ by order
$v\ge0$, so its Laurent coefficients give $D^vLC_*=0$.
The middle equation now gives
\[
           D^vL(z-B_\omega)^{-1}TI=D^vLS .
\]
The coefficient of $(z-a)^{-l-1}$ shows $D^{v+l}LTI=0$.
The annihilator of $T\pi$ in $\sigma$ is a proper closed invariant
subspace and hence zero. Transposing these finite enveloping algebra
operators against smooth vectors consequently gives $D^{v+l}L=0$,
also on the smooth contragredient. Thus $r_\omega(w_0+1/2)\le v+l$,
which rearranges to \eqref{eq:rowtwo}. Finally, for source primary
projection $L_{w_0}$ and $l>0$ the leading coefficient is
$Tp_N U\ne0$ with $U=(X-w_0)^{l-1}L_{w_0}$. It is $Tp_N$ that we
restrict to $\operatorname{im} U$. Its equivariance under the smaller group gives
the asserted period.
\end{proof}

\subsection{Induction and tensoring}\label{sec:induction-tensoring}

On tensoring an induced module by $D_N$ the flag of the defining
representation gives a filtration whose pieces tensor the inducing
data by the general linear defining representation, the residual
defining representation and the general linear dual, respectively.
On the middle piece the operator $X$ is the induced residual operator.
Indeed the normalized parabolic map on centers is restriction of
Harish-Chandra polynomials to the Levi Cartan, as follows by the
triangular decomposition modulo the radical and the half-modulus shift.
For the Casimir this adds the squares of the new coordinates minus
the change in squared half sums of positive roots. The identical
addition cancels in the difference of Casimirs. This is an identity
of central actions, so the nilpotent parts agree too. On the outer
pieces the possible eigenvalues are respectively $-\lambda_i$ for
increasing and $\lambda_i$ for decreasing a general linear coordinate,
by the Casimir difference and the defining weight shifts.

In particular at any prescribed old points, separated added spherical
characters give no outer pieces and preserve $r,p,\Delta$ by exact
faithful induction. The same applies to any finite list of translated
objects. Using \eqref{eq:pad} we obtain, in either order and any odd
codimension,
\begin{equation}\label{eq:deficit}
      m(M,L)>0\quad\Longrightarrow\quad
              \Delta_M(t)\le p_L(1/2-t).
\end{equation}
The consequences of \eqref{eq:rowtwo} likewise apply by making the
tested member larger by one. When passing back, a period on an induced
primary image gives \emph{existence} of a period on the original image
by \eqref{eq:pad}. The fixed-coordinate projection is only used in
the consecutive model.

\section{Tensor projections and nilpotence bounds}\label{sec:tensor}

\subsection{A polynomial bound on repeated tensors}

Put $Y:=1/2-X=(C_{\rm diag}-1\otimes C)/2$. Throughout, projection
means projection to a generalized eigenspace. For
$t\notin\{0,1,1/2\}$ set $a=1/2-t$, and let $E_t,F_t$ denote
tensoring with $D_N$ followed by projection to $Y=a,-a$, respectively.
The first moves one signed coordinate $t$ to $t-1$ or $-t$ to $1-t$,
and the second reverses that move. At $t=1/2$ denote the single
projection to $Y=0$ by $E_*$. It preserves the infinitesimal character
on odd groups.

Here and below these assertions on joint central support follow from a
polynomial version of the Weyl character argument in Proposition~\ref{prop:diagonal}.
Any relation between the source center and the diagonal center vanishing
on all pairs $([\lambda],[\lambda+\eta])$ for defining weights $\eta$
acts by zero universally, by the same separation argument. The union
of the images is closed since the map to the first factor is finite.
In particular, with $S=S_N$ at the source and $S'$ at the target,
\[
 (w^2-(Y-1/2)^2)S'(w)=(w^2-(Y+1/2)^2)S(w).
\]
This replaces one squared coordinate and is also true for the zero
weight. The coefficients and $Y$ commute. For $t\ne0,1$, put
$u=Y-(1/2-t)$ and $B_t(z):=S(t+z)S(t-1+z)$. Multiplying at the two
points and canceling the monic factor $(z+u)(2t-1+z-u)$ gives
\begin{equation}\label{eq:double}
 (2t+z-u)(z-1+u)B'_t(z)
    =(1+z+u)(2t-2+z-u)B_t(z).
\end{equation}
A monic polynomial acts injectively by multiplication. On the generalized
$u=0$ summand the four remaining factors are units at $z=0$.

Fix the coordinates not involved in the move and the total $r=h(t)+h(t-1)$,
counting the same coordinates twice at $t=1/2$. Within the finite union of generalized infinitesimal-character
blocks impose $B_t(z)\equiv0\pmod{z^r}$. This full subcategory
contains all their simples and is closed under kernels, cokernels
and sums, hence abelian with the same simple basis.
The units in \eqref{eq:double} and $B_{1-t}(z)=B_t(-z)$ preserve
the imposed relation in both directions. Write $B_t=z^r U$.
The scalar of $U(0)$ is nonzero on each simple, so it is invertible
on the source, and on the projected tensor. All source central
coefficients commute with $u$, so $U(-u)-U(0)$ is nilpotent and
$U(-u)$ is invertible. The factor $S(t-u)=S(X)$ in $B_t(-u)$ vanishes by
$P_N(X)=0$ when $t\ne1/2$, since $X-1/2$ is then invertible.
Thus $u^r=0$.
For $N$ odd and $t=1/2$, put $h=h(1/2)$, $p=h+1$, $d=2h+1$. Then
\begin{equation}\label{eq:prefix}
 Y^d=0\ \text{on every projected step},\qquad
 Y^p=0\ \text{on the first step from a simple}.
\end{equation}
Indeed $uB_t(-u)=0$, and the second bound follows from the scalar
$P_N$. These two bounds need not coincide. Recall that $E_t$ and $F_t$ use
generalized $Y$-values $1/2-t$ and $t-1/2$, respectively, with
opposite coordinate moves, while $E_*$ uses the value zero at one half.
Here $p,d$ are the exponents in \eqref{eq:prefix}, $h=h_M(1/2)$ is a coordinate
multiplicity, and the flag prefix $F_t$ is distinct from the raising functor.

\subsection{Away from the central steps}

\begin{prop}\label{prop:strings}
For $t\notin\{0,1,1/2\}$ and a simple $M$, put $d_0:=\Delta_M(t)$.
Then
\begin{align}
 r_M(t)&=\max\{i:E_t^iM\ne0\},\qquad
 r_M(1-t)=\max\{i:F_t^iM\ne0\},\notag\\
 \Delta_M(t)&=\Delta_M(1-t)=d_0.\label{eq:reflection}
\end{align}
If $E_t M\ne0$, its socle is simple, is the image of
$(Y-a)^{r_M(t)-1}$, and has the same $d_0$. Its reverse socle is $M$.
The analogous assertions hold for $F_t$.
\end{prop}
\begin{proof}
Write $E=E_t,F=F_t$, $h=h_M(t)$ and $k=h_M(t-1)$.
Self-duality of $D_N$ and reversal of the Casimir difference give
exact functors on the finite list of blocks, adjoint to one another
in both directions, with all required orientations. In type $D$ a signed move away
from zero retains sign parity. With a zero coordinate one can correct
a sign there. For a torus use its signed coordinate directly.

On the rational \emph{Grothendieck group} (additive classes in exact sequences),
\[
                        [E][F]-[F][E]=(k-h)\mathrm{id} .
\]
Use a coherent family through the given simple, as defined in
\cite[Definition 16.3, Theorem 16.6]{AV}. Its tensor identity
expresses both projected products as sums of virtual classes at ordered
weight shifts, counting the weight multiplicities.
The shifts at distinct positions cancel in opposite orders, since
$t,-t,t-1,1-t$ are distinct. At the same position the first $F$ and
then $E$ contributes $k$ copies of the original class, whereas the
first $E$ and then $F$ contributes $h$ copies; the shifts themselves
are inverse algebraic Cartan characters. This applies also to
nonreal $t$. Under $E$ the weight $k-h$ increases by two and under
$F$ decreases by two; since $h+k=r$ is fixed the action is locally
finite. The abelian subcategory above has finite-length objects
with scalar endomorphism rings of simples. These facts and the
biadjunction verify the weak categorification axioms
\cite[\S5.1.1]{CR}; the category need not be closed under extensions
in the larger category.

On $M\otimes D_1\otimes\cdots\otimes D_s$ with defining copies $D_i$,
the step operators $Y_i$ commute. Let $\Omega_{ji}$ be the split Casimir on factors $j,i$
(index zero is $M$). Then
\[
 Y_i=(N-1)/2+\sum_{0\le j<i}\Omega_{ji},\quad
 \Omega_{i,i+1}=P_i-Q_i,
\]
where $P_i$ switches adjacent defining factors and $Q_i$ contracts
the form and inserts the inverse tensor. Invariance and
$Q_i(P_i-Q_i)=(1-N)Q_i$ give
\begin{equation}\label{eq:brauer}
 Q_i(Y_i+Y_{i+1})=(Y_i+Y_{i+1})Q_i=0,\qquad
 P_iY_iP_i=Y_{i+1}-P_i+Q_i .
\end{equation}
The switch preserves the sum and commutes with unaffected operators.
On the generalized $2a$-space of the sum, $Q_i=0$ since $a\ne0$.
There $P_iY_i=Y_{i+1}P_i-1$ and $P_iY_{i+1}=Y_iP_i+1$,
so $P_i$ commutes with $Y_iY_{i+1}$. The simultaneous generalized
$(a,a)$-space is the intersection of the primary spaces of the sum
at $2a$ and the product at $a^2$; thus it is preserved.
The braid and involution relations and $P_iY_iP_i=Y_{i+1}-P_i$
are the degenerate case $q=1$ of \cite[\S5.2.1]{CR}, with
$Y_i$ the inner variable $1_E X$.
The nilpotence of $Y_i-a$ follows from \eqref{eq:double} and the
preceding polynomial bound. In the dual of \cite[\S5.2.2]{CR},
$-Y$ has mate $Y$ on $F$ (the two Casimirs interchange).

Let $e,f$ be the respective maximum powers on $M$. By the elementary $\mathfrak{sl}_2$ weight formula
\cite[Lemma 4.1]{CR}, $f-e=k-h$ (both extrema are attained on a
largest simple summand meeting the given weight vector).
Exactness detects nonvanishing on classes. For $e>0$,
\cite[Lemmas 5.12, 5.13 and Proposition 5.20]{CR} give
isomorphic simple head and socle of $EM$, the maximal power a sum
of $e!$ copies of a simple, and
\[
                  \operatorname{End}(EM)=\mathbb{C}[Y-a]/((Y-a)^e).
\]
The generator is $Y-a$ (\cite[\S3.3.2]{CR}, one variable). Composing the head
projection with the
socle inclusion gives a nonzero map annihilated by $Y-a$, necessarily
a multiple of $(Y-a)^{e-1}$, so their images coincide.
By Lemma 5.12 the two-sided socle sequence retains length $e+f+1$;
its weight increases by two, so $e$ decreases by one and $f$ increases
by one. The nonzero head quotient gives, by biadjunction, an embedding
of $M$ in the simple reverse socle. Applying the result also to $F$ gives
$r_M(t)=e$, $r_M(1-t)=f$, including the vanishing cases. This proves
\eqref{eq:reflection}.
\end{proof}

\begin{cor}\label{cor:sat}
For $t>1$ let $h_M(t)>d_0=h_L(t-1/2)$ where $d_0=\Delta_M(t)$.
Then for $M'=\operatorname{soc} E_tM$,
\[
                    m(M,L)>0\quad\Longleftrightarrow\quad m(M',L)>0.
\]
A reverse move has the corresponding assertion when $h_M(t-1)>d_0$.
\end{cor}
\begin{proof}
In consecutive dimensions the scalar order in \eqref{eq:scalar} is
$h_M(t)-d_0$, the entire matrix order. Lemma~\ref{lem:row} therefore
gives a period on the socle. At the reverse point $1-t$ the order for
$M'$ is $h_M(t-1)+1-d_0$, again full. Use Proposition~\ref{prop:strings}.
In general apply \eqref{eq:pad} and \S\ref{sec:induction-tensoring}. Separated induction
takes each of the finitely many simple socles to a simple subobject of
the corresponding projected tensor, hence to its unique socle.
\end{proof}

\subsection{Repeated projections at one half}\label{sec:repeated}

Here $N$ is odd and $M_0$ is simple on the larger member of a
consecutive pair. Let $M_i=E_*^i M_0$. With $v$ the fixed unit vector
and $p_v$ its coordinate, put $A(S)=S p_v|_{M_i}$ for a period $S$
on $M_{i-1},\sigma$. The other member $\sigma$ is simple.

\begin{lem}\label{lem:iteration}
With $p,d$ as in \eqref{eq:prefix}, if $b=p_\sigma(0)\ge2d$, then
$A^{p+1}(T)=0$ for every period $T$ on $M_0,\sigma$.
\end{lem}
\begin{proof}
Let $j_v$ insert $v$ and $e_i$ be the zero-primary projection of $Y_i$.
Apply \eqref{eq:diag} before specializing the source center, to
$S=A^{i-1}(T)$. For $Q(w)=(-1)^{N-1}P_{N-1}(1/2-w;\sigma^\vee)$,
\[
 S p_v(z-Y_i)^{-1} j_v
       =-Q(1/2-z)\,S\,P_N(1/2-z;Z|_{M_{i-1}})^{-1}.
\]
The source central coefficients act on the right. The last inverse
equals $-z^{-d}S_N(1/2+z)U(z)^{-1}$ by \eqref{eq:double} at the half
point. The right hand side vanishes to order at least $b-d\ge d$.
Comparing the principal and first $d$ regular coefficients gives
\begin{equation}\label{eq:outside}
 \begin{aligned}
 S p_vY_i^j e_i j_v&=0 &&(j\ge0),\\
 S p_vY_i^{-1-j}(1-e_i) j_v&=0 &&(0\le j<d).
 \end{aligned}
\end{equation}
The negative powers in the second line act only on the complement.
The derivation applies to every period on the preceding projected
tensor, in particular after precomposition with any polynomial in
the preceding Casimir differences.

Take $k=p+1$, $e=\prod_{i=1}^k e_i$,
$\Phi=T\otimes(v^*)^{\otimes k}$ and $F=\Phi|_{M_k}$.
For every polynomial $f$ in the commuting variables,
\begin{equation}\label{eq:cup}
               Ff(Y)eQ_i e=0,\qquad FeP_i e=F
\end{equation}
on $M_k$. For the first assertion, move the variables and projections outside
positions $i,i+1$ through $Q_i$ to the input, since they commute
with it. On its image replace $Y_{i+1}$ by $-Y_i$ using
\eqref{eq:brauer}; the two projections there reduce to $e_i$.
The operator $Q_i$ inserts the inverse tensor at these positions;
contracting its $(i+1)$st output with $v^*$ leaves $j_v$ at step $i$.
The earlier contractions form a period on the preceding prefix and
the later output coordinates contract independently. The first
identity of \eqref{eq:outside} gives zero.

For the switch set $L=(1-e)P_i e$. It preserves the exterior projections
and the generalized zero space of the sum. On the range of $L$ the
joint eigenvalues are $(\zeta,-\zeta)$ with $\zeta\ne0$. Hence $Y_i$ is invertible
there and $1-e$ reduces to $1-e_i$.
By \eqref{eq:brauer},
\[
 Y_i L-LY_{i+1}=(1-e)Q_i e,\qquad
 L=\sum_{j=0}^{d-1}Y_i^{-1-j}(1-e_i)Q_i eY_{i+1}^j .
\]
The second identity iterates the first, using $Y_{i+1}^d e=0$
from \eqref{eq:prefix}. Contracting the inverse tensor as
before now uses the second identity of \eqref{eq:outside}, so
$\Phi L=0$. As $\Phi P_i=\Phi$, this proves \eqref{eq:cup}.

Let $s_i$ exchange variables and put
$\partial_i f=(f-s_i f)/(Y_i-Y_{i+1})$. Moving a switch to the left by
\eqref{eq:brauer}, all terms containing a contraction vanish by
\eqref{eq:cup}, giving
\[
              Ff(Y)eP_i e=F(s_i f-\partial_i f)(Y).
\]
For products this follows by the divided difference product rule,
since a polynomial on either side of a contraction is allowed.
The ideal of $f$ with $Ff(Y)=0$ thus contains
$(1+Y_i-Y_{i+1})\partial_i f$ for each of its members. The first factor
has a polynomial inverse on these commuting nilpotents.
Consequently the ideal is closed under $\partial_i$. Starting with
$Y_1^p$ from \eqref{eq:prefix}, apply $\partial_1,\ldots,\partial_p$
in order. After $j$ steps the result is the coefficient of $z^{p-j}$
in $\prod_{l=1}^{j+1}(1-Y_l z)^{-1}$, since applying $\partial_j$ to the
product through $j$ multiplies it by $z/(1-Y_{j+1}z)$.
The final result is one, so $F=0$.
\end{proof}

\section{Rank inequalities on self-dual flags}\label{sec:ranks}

\subsection{The adjoint on constructible classes}

Use the integral or strictly half-integral setting of \S\ref{sec:flags}.
For $t>1$ consider either move of Proposition~\ref{prop:strings}.
At $t=1$ on the integral lattice also use $E_1$ for the move $1\to0$
and $F_1$ for its reverse, with both outgoing branches if necessary.
Fix an actual target character for one such operation $L$. The source
and target lists $\lambda,\lambda'$ can be placed in a common closed
chamber by moving an extreme member of the equal cluster. The possible
moves to this target are one orbit under the source Weyl stabilizer
$W_\lambda$: it permutes the coordinates in each nonzero cluster,
with signs transported from the chosen representative. For a move
out of a zero cluster, the signed permutations act transitively on
the possible new signed coordinates, except for a single zero in
type $D$. In that exception the two signs give different target
orbits, and we treat each separately. The sign of the last entry
in a dominant type-$D$ list records that choice.

Let $P,P'$ be the two flag parabolics in $R=\widehat G$ containing the
same Borel $B$. Put $U=P\cap P'$ and denote the maps from $R/U$ to the
source and target by $f,g$ respectively. In the pairing \eqref{eq:stalk}
one has
\begin{equation}\label{eq:adjoint}
                        [L]^*=f_!g^* .
\end{equation}
For normalization, take a regular point deep in this chamber differing
from both lists by integral vectors, the dual torus cocharacter lattice
(\cite[Definition 8.6(e)]{ABV}). Let $A,A'$ be evaluations from this
point, and $p,q$ the full-flag projections. By \cite[Proposition 8.8, Theorem 16.4 and Proposition 16.6]{ABV}
the translation-to-the-wall adjoints are the unshifted pullbacks
$A^*=p^*$ and $(A')^*=q^*$: regular translation kills precisely
the simples not indexed by the corresponding pulled-back parameters.
With $c=|W_\lambda\cap W_{\lambda'}|$ and regular coherent continuation
$T_w$ (evaluation of the coherent family at the Weyl-translated
regular point, \cite[Definition 16.3 and Theorem 16.6]{AV}) one has
\[
                 c[L]A=\sum_{w\in W_\lambda} A'T_w.
\]
Indeed, on a regular coherent family the term on the right evaluates
at $w^{-1}\lambda'$, by uniqueness there. Its difference from $\lambda$
is an eligible weight of the defining representation or its dual,
with multiplicity one. The stabilizer of this evaluation point in
$W_\lambda$ is $W_\lambda\cap W_{\lambda'}$, so the sum counts each
eligible weight exactly $c$ times. In the signed standard basis, the coherent reflection is the
specialization of $-T_s$ by \cite[Lemma 14.5(a)]{Vog82}
and the basis convention of \cite[Proposition 16.13]{ABV}.
The dual Hecke action in \cite[(17.15)(d), Proposition 17.16]{ABV}
sends $T_s$ on the representation side to $-T_s-1+u$
on the sheaf side. At $u=1$ the adjoint of the coherent
reflection is therefore $T_s$, not $-T_s$. The geometric
$T_s$ on the unshifted constructible classes is the
compactly supported correspondence over the relative-position
$s$ stratum. For a reduced word, two complete flags of the resulting relative
position determine a unique sequence of intermediate flags
with the prescribed simple relative positions, by the Bruhat
decomposition. Thus the product of the adjoint correspondences,
in reverse order, is the correspondence for the inverse position. The positions in $W_\lambda$
constitute the full-flag fiber product over the source partial flag,
so their sum is $p^*p_!$ (the subgroup is stable under inversion). Hence
$c p^*[L]^*=p^*p_!q^*$.
The group $U$ is the standard parabolic for the intersection of the
two sets of simple roots. The full-flag map $r:R/B\to R/U$ has
$p=f r$, $q=g r$. Its fiber $U/B$ has Euler characteristic $c$ by
the Bruhat decomposition, with trivial cohomology monodromy since
$U$ is connected. Consequently $p_!q^*=c f_!g^*$ and
$p_!p^*=|W_\lambda|\mathrm{id}$; the latter makes $p^*$ injective
on the free class groups. Cancel $c p^*$. This proves
\eqref{eq:adjoint} also in reverse. The proof for a general linear
group with all coordinates congruent modulo $\mathbb{Z}$ is identical for
a single increase by its defining tensor or decrease by its dual,
using the permutation group.

\par\smallskip\noindent\textbf{Translation at one half.}\enspace
For odd $N$ and $h=h_M(1/2)>0$ keep all higher prefixes through
$F_{3/2}$. In $F_{3/2}^\perp/F_{3/2}$ the remaining choice is the
\emph{Lagrangian} $L=F_{1/2}/F_{3/2}$ ($L=L^\perp$). Write $J$ for the unshifted
compactly supported correspondence for two such Lagrangians meeting
in dimension $h-1$. Then
\begin{equation}\label{eq:halfop}
              [E_*]^*=1+J=\mathcal T-(h-1)\mathrm{id} ,
\end{equation}
where $\mathcal T$ uses triples $(L,S,L')$ with a common hyperplane
$S$. To prove the first equality, the defining zero weight supplies
one identity. The other moves reverse a single half coordinate.
If $s$ is one reversal, the double coset $D=W_\lambda s W_\lambda$
counts each moved list $|W_\lambda|$ times. Its full-flag relative
positions are exactly the inverse image of the stated Lagrangian
relation by symplectic basis extension. Thus its convolution sum is
$p^*Jp_!$ by stratification and base change. On the regular family,
$|W_\lambda|[E_*]A=|W_\lambda|A+\sum_{w\in D}AT_w$.
Taking adjoints and using $p_!p^*=|W_\lambda|\mathrm{id}$ gives
$|W_\lambda|p^*[E_*]^*=|W_\lambda|p^*(1+J)$, proving the first formula. The second follows since $S$ is
unique off the diagonal and the diagonal fiber is $\mathbb{P}^{h-1}$.
For $h=0$ only the identity occurs. The sign and fiber contributions
on unshifted constructible classes are:
\[
\begin{array}{c|c}
\text{operation}&\text{contribution in the adjoint}\\ \hline
\text{negative Hecke generator}&\text{coherent reflection, dual sign cancels}\\
R/B\to R/U&\text{Euler characteristic }|W_\lambda\cap W_{\lambda'}|\\
\text{usual translation }L& f_!g^*\\
E_*\text{ at one half}&1+J=\mathcal T-(h-1)\mathrm{id}
\end{array}
\]
The diagonal fiber Euler characteristic is $h$.

\subsection{Keeping the cotangent endomorphism}

Write $\operatorname{SS}$ for \emph{singular support}, the closure of covectors
detected by nonzero local Morse groups (\cite[Definition 2.2]{Jin}); identify
complex cotangent vectors with real covectors by real part. If $M'$ is a simple constituent
of one of the above operations on $M$, then for every
$(F,Z)\in\operatorname{SS}(\operatorname{IC}_M)$ there is an incident $F'$ with
\begin{equation}\label{eq:keep}
                      (F',Z)\in\operatorname{SS}(\operatorname{IC}_{M'}).
\end{equation}
For the unchanged constituent of $E_*$ use the same flag. Otherwise
\eqref{eq:stalk} gives a nonzero signed coefficient of $\operatorname{IC}_M$ in
the adjoint on $\operatorname{IC}_{M'}$. The maps in \eqref{eq:adjoint} are smooth
projective with connected flag-variety fibers. In \eqref{eq:halfop}
use the proper triple correspondence: over either end Lagrangian,
choose a hyperplane in a projective space and then a Lagrangian in
its two-dimensional symplectic quotient. Both projections are
therefore smooth projective with connected fibers. For distinct
constituents the identity term in \eqref{eq:halfop} has zero
coefficient, so the coefficient in the proper correspondence is nonzero.

A nonzero signed coefficient in the constructible class makes the simple
perverse sheaf a subquotient of some perverse cohomology sheaf, also
after forgetting equivariance, which is exact on the perverse heart.
Choose a common finite complex
\emph{Whitney stratification}: smooth locally closed strata, frontiers unions of strata,
and limiting secants across incident strata at a lower-stratum point contained
in the corresponding limiting upper tangent planes. At a generic smooth covector of each
conormal component, the microlocal stalk (vanishing cycles for a
holomorphic test function with transverse differential) detects
that component of singular support and is perverse $t$-exact
\cite[Definition 2.2 and Proposition 2.3]{Jin}. A nonzero group on that constituent
survives in the corresponding cohomology of the microlocal stalk of the complex. Taking closures gives the singular-support inclusion without semisimplicity.

Write $C$ for the incidence variety and $f,g$ for its projections.
Since $f$ is proper and $g$ a submersion, $g$ is noncharacteristic
for every singular support (\cite[Definition 1.4]{GKS}): $(dg)^*$ is injective.
Apply \cite[Theorem 1.5(ii)]{GKS} to $g^*$ and then
\cite[Theorem 1.5(i)]{GKS} to $Rf_*$.
Thus for each $(F,Z)$ in the source singular support there exist
$c_0\in C$, $f(c_0)=F$, and a covector $\zeta'$ in the target
singular support over $F'=g(c_0)$ such that
$(df_{c_0})^*Z=(dg_{c_0})^*\zeta'$.
Evaluating this equality on every fundamental vector field of $R$
gives equality of the two moment maps. In the trace pairing each
cotangent fiber is the Lie algebra of the unipotent radical of the flag
stabilizer, with moment map the inclusion into the Lie algebra. Thus $\zeta'=Z$.
This also shows that the source orbit lies in the image of the
incidence over the closure of the target orbit. When several moves
are composed the assertion may be iterated along simple constituents.

\begin{prop}[Rank bounds]\label{prop:rank}
Suppose $M,\sigma$ are irreducible with a period, $M$ in the indicated
single lattice. At any $(F,Z)\in\operatorname{SS}(\operatorname{IC}_M)$ put
\[
 a_t:=\dim((ZF_{t-1}+F_{t+1})/F_{t+1}),\qquad
 b_x:=\dim((Z^2F_{x-1}+F_{x+2})/F_{x+2}).
\]
For indices in that lattice,
\begin{align}
 a_t&\le h_\sigma(t-1/2) &&(t\ge1),\label{eq:arrow}\\
 b_x&\le\Delta_\sigma(x+1/2) &&(x\ge1\text{ or }x=0),\label{eq:doublearrow}\\
 b_{1/2}&\le\Delta_\sigma(1)
     &&(N\text{ odd},\ h_\sigma(0)\ge2p_M(1/2)-1).\label{eq:halfarrow}
\end{align}
Independently of a period, $a_t\le\Delta_M(t)$ for $t>1$.
\end{prop}
\begin{proof}
The flag condition is $ZF_s\subset F_{s+1}$. For $t>1$, along a
longest succession of $E_t$ moves the prefix $F_t$ shrinks, with
$F_{t-1},F_{t+1}$ unchanged. Thus $a_t$ fits into the final grade of
dimension $h_M(t)-r_M(t)=\Delta_M(t)$ by \eqref{eq:keep} and
\eqref{eq:reflection}, then \eqref{eq:deficit}. At $t=1$ we have
$a_1\le h_M(1)$, so $a_1>h_\sigma(1/2)$ forces positive scalar order at one. There is
therefore a constituent of $E_1M$ with a period by Lemma~\ref{lem:row}.
The prefix $F_0$ enlarges and $F_2$ is fixed, so $a_1$ cannot decrease
whereas $h_M(1)$ decreases. Iteration is impossible.

For $x\ge1$, since $ZF_{x-1}\subset F_x$, use
$b_x\le a_{x+1}\le\Delta_M(x+1)=\Delta_M(-x)$.
If \eqref{eq:doublearrow} fails, \eqref{eq:rowtwo} and
$\ell(-x)\le r_M(-x)$ force $\ell(x)>0$. On a constituent with period
the same $Z$ gives at least the same $b_x$, since $F_{x-1},F_{x+2}$
are fixed except for enlargement at $x=1$. But $h_M(x)$ decreases
and the composite factors through this grade. At zero it factors through
$F_0/F_1$, so $b_0\le2h_M(0)=p_M(0)$. Failure of the bound in
\eqref{eq:doublearrow} forces $\ell(0)>0$ by \eqref{eq:rowtwo},
giving a reverse move from zero to one with period.
Both $F_{-1},F_2$ are fixed, but $h_M(0)$ decreases. This proves
\eqref{eq:doublearrow}.

At $x=1/2$ both $F_{-1/2}$ and $F_{5/2}$ are fixed under every $E_*$ move.
Hence $b_{1/2}\le\Delta_{M'}(3/2)=\Delta_{M'}(-1/2)$ persists on every
successive simple $M'$. Failure of \eqref{eq:halfarrow} would force
$\ell_{M'}(1/2)>0$ for every simple with a period along these steps.
It follows that $A$ in Lemma~\ref{lem:iteration} cannot kill any
nonzero period on a prefix. Indeed take its first nonzero restriction
in a composition series and pass to the simple quotient. Projection
is exact and $p_v$ natural, so vanishing above implies vanishing there.
This contradicts that lemma since the hypothesis gives
$p_\sigma(0)=2h_\sigma(0)\ge2(2p_M(1/2)-1)=2d$.

For arbitrary odd codimension these row arguments are made after
one common enlargement. The number of steps required is bounded by
the original grade dimension or by $p_M(1/2)+1$. Choose the characters
for the resulting finite tree of constituents. The geometric argument
takes place on the original flags. By \S\ref{sec:induction-tensoring} projected tensors
and their filtrations are induced after enlargement, and the simples
stay simple. Equation \eqref{eq:pad} recovers nonvanishing for each original pair.
\end{proof}

At an associated parameter take the raising operator $Z$ of the
Arthur $\mathrm{SL}_2$. With $(Z,H_0,Z^-)$ its triple, one has
$\lambda=\lambda_{\rm bd}+H_0/2$ and
$y=y_{\rm bd}\psi_{\mathrm{SL}_2}(\operatorname{diag}(i,-i))$, where the subscript
$\rm bd$ refers to the bounded Weil action. Thus $[\lambda,Z]=Z$
and $\operatorname{Ad}(y)Z=-Z$. The conormal description in
\cite[Proposition 21.3]{ABV} therefore puts this vector in the
conormal of the open orbit of the support, hence in the singular
support for every nonzero open local system. On each irreducible
$\mathrm{SL}_2$ summand every nonzero raising map and two-step
composite contributes rank one. The summands remain direct even
where their grades coincide.

\section{Necessity for blocks of length two}\label{sec:two}

\begin{prop}\label{prop:two}
A period implies, for every actual bounded type $\rho$,
\begin{equation}\label{eq:two}
                      X_2(\rho)\le Y_1(\rho),\qquad
                      Y_2(\rho)\le X_1(\rho).
\end{equation}
\end{prop}
\begin{proof}
Suppose the first bound fails. As in \S\ref{sec:long} truncate to
lengths two and one respectively. Shorten all untested two-blocks
on the first side. Remove pairs of the tested blocks by
Lemma~\ref{lem:pair} and \eqref{eq:zero}, which require the matching
opposite pair and preserve $X_2(\rho)>Y_1(\rho)$. This excludes all bad types
and leaves a single good $\rho S_2$ with $\rho$ absent opposite.
Remove all possible pairs of bounded singletons on the first side by
Lemma~\ref{lem:pair} and \eqref{eq:remove} at zero. On the second
side use the equality case of \eqref{eq:remove}, since its core
lacks the single positive type. Both remaining cores now consist
of distinct good singletons.

For $\rho=I_k$ the Arthur raising operator gives $a_{(k+1)/2}\ge1$
but $h_\sigma(k/2)=0$, contradicting \eqref{eq:arrow}. For a real
character the first group is odd. On the even side the other real
character had even multiplicity, by dimension, so both have disappeared.
Hence $p_\sigma(0)=0$. On the odd side there are zero or one fixed
$I_1$, with sign $+$ if present by \eqref{eq:neighborsign}. We show
\begin{equation}\label{eq:small}
\begin{array}{c|c|c|c}
 \# I_1 &h_M(1/2)&p_M(1/2)&E_*M\\ \hline
 0&1&2&0\\
 1&2&3&\text{simple}.
\end{array}
\end{equation}
In both rows $r_M(1/2)\le1$: the primary output is zero or simple,
and on a simple output the nilpotent endomorphism is zero.
This contradicts \eqref{eq:deficit}, since $p_\sigma(0)=0$ and $p_M(1/2)\ge2$.

\par\smallskip\noindent\textbf{Reduction to a Lagrangian Grassmannian.}\enspace
The higher prefixes through $P=F_{3/2}$ are all nondegenerate for
$H=B_0y$. This is one open orbit on that partial flag space.
Indeed $P+yP$ is a nondegenerate sum of two complementary isotropic
spaces for $B_0$. Orthogonally split the successive nondegenerate
pieces of $P$ for $H$ and extend their isometries by $y$ and then
over the remainder. The remaining symplectic summand is $E_0+E_0^*$
with paired eigenspaces of dimensions $h=h_M(1/2)$. Its centralizer
is $\mathrm{GL}(E_0)$, independent of the upper orthogonal factors.
Since \eqref{eq:halfop} fixes the upper prefixes, a class over a
proper closed subset of the base cannot contribute at this open
orbit. The upper labels are unchanged by product equivariance.
Thus we need only compute on the Lagrangians of $E_0+E_0^*$.
For $h=1$ the operation $1+J$ is the full correspondence through
the point. The pushforward of an equivariant class to the point
has trivial action of the connected group $\mathrm{GL}(E_0)$, so
its pullback is a multiple of the trivial constant class on the
projective line. Its simple IC coefficient at a pure point is zero,
proving the first row of \eqref{eq:small}.

\par\smallskip\noindent\textbf{Two-dimensional Lagrangians.}\enspace
Use $x,y,z$ for pure first, pure second and mixed lines respectively.
The orbits are $x^2,y^2,xy,xz,yz,z^2$. Indeed remove the two mutually
annihilating pure intersections and take the graph of a nondegenerate
symmetric map on the rest. This gives two labels for positive mixed
rank. Interchange $x,y$ if needed. Our orbit and the open one are
\[
 C=xz=\langle e_1,e_2+f_2\rangle,\qquad
 G=z^2=\langle e_1+f_1,e_2+f_2\rangle
\]
in dual bases, with label $+$ on $C$. For a constructible class $u$
denote stalk Euler traces by $u(L;1)$ and $u(L;r)$ at the identity
and a reflection of the mixed part, and half their sum or difference
by $u(L;\pm)$. For mixed rank zero omit this argument.
Writing $\mathcal T_1=1+J$, we have
\[
\begin{aligned}
 (\mathcal T_1 u)(C;1)&=u(x^2)+u(xy)+u(yz;1),\\
 (\mathcal T_1 u)(C;r)&=u(x^2)+u(xy)+u(yz;r),\\
 (\mathcal T_1 u)(G;1)&=2u(xy)+u(G;1),\\
 (\mathcal T_1 u)(G;r)&=u(xz;1)+u(yz;1)+u(xz;r)+u(yz;r)-u(G;r).
\end{aligned}
\]

For an element of finite order the equivariant Euler trace is the
Euler integral of its stalk trace on the fixed locus: push forward
to the finite cyclic quotient, where nonfixed orbits give permuted
summands of trace zero, then integrate the traces on the eigensheaves
by additivity. This applies with compact supports.

For the identity traces use elements of order three in the connected
stabilizers. At every fixed plane the component group is trivial
or of order two, so the element has trivial image and its stalk
trace is the identity trace. At $C$, scale $e_1$ and $f_1$ by
reciprocal primitive cube roots and fix the other pair. The fixed
Lagrangians meeting $C$ are $e_1$ plus an arbitrary second line, or
$f_1$ plus the prescribed mixed line. In the first family the
nonpure lines form $\mathbb C^\times$ and give zero Euler integral.
At $G$ a rotation of order three has complementary Lagrangian
eigenspaces of type $xy$, each meeting $G$. Other invariant
Lagrangians are a line in one eigenspace plus its annihilator in
the other; to meet $G$ one of the lines must be its prescribed
eigenline, which forces the other. This gives only $G$.

For the reflection take $\operatorname{diag}(1,-1)$ and its dual.
A fixed plane is a sum of lines in the two symplectic coordinate
planes, at least one the prescribed line. Each of the two families
has two pure lines and a mixed $\mathbb C^\times$; the latter has
constant stalk trace and zero Euler integral. Sum the two families
and subtract their common prescribed plane once. At $C$ this
cancels its own contribution and leaves $x^2,xy,yz$; at $G$ it
gives the fourth trace formula.

The coefficient of $\operatorname{IC}^0_{C,+}$ in $\mathcal T_1 u$ is
\[
 (\mathcal T_1u)(C;+)-(\mathcal T_1u)(G;+)
                      =u(x^2)-u(C;+)-u(G;-).
\]
Only $G$ is strictly denser above $C$, since $y^2,xy,yz$ have
positive intersection with the second pure space, a closed condition,
and $C$ has none. Its plus extension is constant and its minus
extension has zero stalk at $C$ by \eqref{eq:binom} in size one.
At $x^2$ the graph chart is the space of symmetric matrices of size
two, with $C$ of rank one and $G$ of rank two. Formula \eqref{eq:binom}
gives stalks $1,0$ for the two labels of $C$ and $1,1$ for those of
$G$. The same positive-intersection condition excludes the closures
of $y^2,xy,yz$ also at $x^2$. Thus the last expression is one on
$\operatorname{IC}^0_{x^2}$ and zero on every other normalized simple.
By \eqref{eq:stalk} and positivity this proves the second row.
Reversing the sides proves the other inequality.
\end{proof}

\section{Necessary conditions for blocks of length three}\label{sec:three}

\subsection{Isolation and tests with the same label}\label{sec:tests}

At a chosen type write $m:=X_3(\rho)$, $f:=X_1(\rho)$, $n:=Y_2(\rho)$,
and suppose $m>n$. Retain the dual type too when distinct. Truncate
to lengths at most three and two as in \S\ref{sec:long}. Shorten
unwanted triples first. A first-side two-block can be removed after
moving its positive factor past the exponent-one factors by
\S\ref{sec:glorder}. Use \eqref{eq:remove} since $1>1/2$. Shorten
all opposite two-blocks except at the retained triple types by the
equality case of \eqref{eq:remove}, since their matching exponent-one
factors are absent. None of $m,f,n$ changes. We may also retain several
triple types and a specified subset of first two-blocks, in dual pairs
where required. When all retained positives are good, first-side bad
bounded pairs can be removed by Lemma~\ref{lem:pair} and
\eqref{eq:remove} at zero. The first member is then on the single lattice
needed in \S\ref{sec:ranks}. The opposite bounded pairs may remain.

Write $\sigma$ for the resulting \emph{particular} second member
with core $B_0$. We estimate its $\Delta$ by replacing the first side
by a tempered parameter $A'$ that has an ordinary match with the
second and induces precisely the same label on $B_0$.
Propositions~\ref{prop:ordinary} and \ref{prop:upper} then give a
period with $\sigma$ itself. Keep the signed discriminants and generic
data as in \S\ref{sec:packets}. Additional dimension can be supplied
by separated pairs avoiding the tested points.

To prescribe the signs, omit neutral dual pairs using
Lemma~\ref{lem:neutral}. Write $a_j$ for the number of $I_j$ in $A'$
and $a_+,a_-$ for the real character counts. When the tested group
is odd, use $\theta_j$ at $I_{2j+1}$, $j\ge0$. By
\eqref{eq:root} and \eqref{eq:epsilonI},
\begin{equation}\label{eq:oddtest}
 \theta_j=(-1)^{a_-+\sum_{l=1}^j a_{2l}},\qquad
                  a_+\equiv a_-\pmod 2 .
\end{equation}
Here $\det I_{2j+1}=1$, the epsilon factors of the characters
cancel since their total number is even, and the factors from
$I_{2l}$ are negative exactly for $l>j$. The second determinant
in \eqref{eq:root} is $(-1)^{a_-+\sum_l a_{2l}}$.
When the tested group is even, use $\theta_j$ at $I_{2j}$ for $j>0$,
and $\theta_0$ on the simultaneous reflection if both characters occur.
Now
\[
               \theta_j=(-1)^{\sum_{l\ge j} a_{2l+1}}.
\]
Indeed $\det I_{2j}=\epsilon$ (also for $I_0$ as a sum), and
each $I_{2l+1}$ contributes a sign $-1$ from the first determinant.
Its epsilon factor cancels that sign exactly when $l<j$.

In the odd tested group the jumps $\theta_{j-1}\theta_j$ specify
$(-1)^{a_{2j}}$ and the initial value specifies $(-1)^{a_-}$;
the eventual constant value specifies the signed auxiliary
determinant. In the even tested group the jumps
$\theta_j\theta_{j+1}$ specify $(-1)^{a_{2j+1}}$, with eventual
value $+1$. Fill missing signs at the finitely many prescribed
endpoints and use these constant values beyond the largest index.
Choose the least nonnegative count of the required parity above
each ordinary matching minimum. For each individual test, at the specified jump with
minimum $n$ the count is $n$ unless its two endpoint signs force
opposite parity, when it is $n+1$. If either or both endpoints are
absent, choose the missing signs to realize the minimum, then fill
the other gaps. In the odd tested group the initial sign can likewise
be fixed to a desired parity when absent.

For good $\rho=I_k$ apply this prescription to $a_k$: the minimum
$n$ is the ordinary demand of the $n$ opposite two-blocks at that type.
The two endpoint signs are at the summands of $D(I_k)$; at $I_0$
the simultaneous reflection requires \emph{both} real characters.
When both endpoints occur, their product is the label of
$s_{I_k}$ in \eqref{eq:neighborsign}, namely $(-1)^f$. Apply
\eqref{eq:deficit} at $(k+1)/2$ to obtain
\begin{equation}\label{eq:probe}
 \Delta_\sigma((k+1)/2)
 \le n+\mathbf{1}_{\{D(I_k)\subset B_0,\ f\not\equiv n\ (2)\}}.
\end{equation}
For good $\rho=\chi$ a real character, the ordinary demand is $n$
copies of $\chi$ and none of the other character. In \eqref{eq:oddtest}
the initial sign imposes the parity of $a_-$ if $I_1$ occurs in $B_0$,
and $a_+\equiv a_-$; this common parity is $f\bmod 2$ by
\eqref{eq:neighborsign}. With $q\in\{0,1\}$ this parity (free if
$I_1$ is absent), choose $n+((q-n)\bmod 2)$ copies of $\chi$ and
$q$ of the other character. Each zero coordinate counts twice in
$p_{A'}(0)$, giving
\begin{equation}\label{eq:probechar}
 \Delta_\sigma(1/2)\le
          \min_{\text{allowed }q}\{n+((q-n)\bmod 2)+q\}.
\end{equation}
Finally for a bad type $\rho=\chi\nu^{iv}$ or $I_k\nu^{iv}$ put
$x=iv$ or $k/2+iv$, respectively. Take exactly $n$ copies per actual
type of the tested dual orbit and no other bad pairs. They are neutral.
No good bounded type contributes at $-x$ in this bad case and the
extra odd root is absent there. Thus
\begin{equation}\label{eq:probebad}
                     \Delta_\sigma(x+1/2)\le n .
\end{equation}

\subsection{Two general linear computations}\label{sec:glthree}

\begin{lem}\label{lem:inter}
The induction $\tau\nu\times U(\tau,2)\nu^{1/2}$ is irreducible
and isomorphic to the induction in the other order for a bounded
irreducible type $\rho$ and $\tau=\tau_\rho$.
\end{lem}
\begin{proof}
Remove a common twist. For a discrete series put $a=k/2,b=-k/2$,
and use $\eta(a,b)$ for the discrete series of weights $a,b$.
At a coincidence $\eta(a,a)=\nu^a\times\epsilon\nu^a$ by
\cite[(9.4)]{BR}. Equations (9.5)--(9.7) there give the class
$[M]-[M']$ for the two standards
\[
\begin{aligned}
 M&=\eta(a+1,b+1)\times\eta(a+1,b+1)\times\eta(a,b),\\
 M'&=\eta(a+1,b+1)\times\eta(a+1,b)\times\eta(a,b+1).
\end{aligned}
\]
After the reduction of \S\ref{sec:flags} the involution has eigenspaces
of dimensions $3,3$. Consider flags $P\subset L\subset H$ of dimensions
$2,3,5$ with $L\oplus yL=V$. The space $L$ is the graph of an
isomorphism of eigenspaces, with full $\mathrm{GL}(L)$ acting. It remains to
compare two planes $P$ and $y(H\cap yL)$ in $L$. They coincide for
$M$ and are distinct for $M'$, since in the latter case one highest
coordinate pairs with the lowest. These are the two orbits on this
open chart. For $k=1$ the two middle grades merge. Forget $L$ by the
smooth flag projection. The image of the invariant open chart is
open, and its two orbits remain distinct by the condition
$P\subset yH$: on the chart this is equivalent to
$P=y(H\cap yL)$. Both actual points belong to the image:
extend $P$ by the weight-$a$ vector of $\eta(a,b)$ for $M$,
or by the sum of the two unpaired opposite eigenvectors for $M'$,
so that $L\oplus yL=V$. The dense orbit still has smooth closure
on this open image.

For a character twist to the trivial one. The difference is
$[\nu\times\nu\times\mathbf{1}]-[\nu\times\tau_{I_1}\nu^{1/2}]$.
The highest plane in the chart transverse to the positive eigenline
is a graph from the negative plane. Its two orbits are the zero and
nonzero graphs, respectively. In either dimension the dense orbit has
smooth closure on the chart. Stabilizers are connected: they are the invertible loci
in the linear spaces of endomorphisms commuting with $y$ and preserving the flags.
No orbit outside the invariant open set can have the first point in its closure. By \eqref{eq:stalk} the lower
standard has the two simple factors, each once, and the upper
standard is simple; their Kottwitz signs agree since the real form
is the same. The difference is the lower simple class, proving
irreducibility and then the isomorphism in the other order by
equality of induced classes.
\end{proof}

\begin{lem}\label{lem:glzero}
With $x$ as in \eqref{eq:probebad}, the two general linear pieces
of the defining tensor filtration for $U(\tau_\rho,3)\rtimes T$
have zero primary part at $x,x+1$. The same holds for repetitions
of this type and its exact dual.
\end{lem}
\begin{proof}
For a character the block is a determinant twist. Lowering can affect
only the last coordinate and raising only the first of the row
$(x+1,x,x-1)$. For $I_k$ remove the imaginary twist and put
$a=k/2$, $b=-a$. In the general linear flag of the triple the rows
are $(a+1,a,a-1)$ and $(b+1,b,b-1)$, interchanged position by position
by the rescaled involution. Let $Z$ raise by one within the first row
and by its negative in the second row, killing both tops. It raises
the flag strictly and anticommutes with $y$, so is an orbit conormal
and belongs to the singular support.

By the general linear version of \eqref{eq:adjoint} and \eqref{eq:keep},
a nonzero lowering projection at grade $t$ requires a hyperplane
$F'_t\subset F_t$ containing $F_{t+1}+ZF_{t-1}$. At $t=a+1,a$
each direction has a predecessor, so this is impossible. Likewise
an increase at $t=b-1,b$ would enlarge $F_{t+1}$ by a line whose
image under $Z$ is zero modulo $F_{t+2}$, impossible by injectivity
on the grade. At $k=1$ the lower row's top and the upper row's bottom
can coincide with a tested grade: every row meeting $t=a+1,a$ still
has a predecessor there, and every row meeting $t=b-1,b$ still has
a successor there. The images belong to distinct rows, proving
surjectivity or injectivity on the entire grade as required.
Equivalently the contributing lowering values and negatives of
raising values have real parts at most $k/2-1$. Reintroduce the
imaginary twist and apply \S\ref{sec:induction-tensoring}. The same bound holds for
the exact dual and for the indicated products by the filtration.
\end{proof}

\subsection{Removing a positive factor and a bounded pair}\label{sec:peel}

Suppose the isolated type is good, $f>m$ and $f\ge3$. Remove two
copies of $\rho$ from the first core, obtaining $T_0$ from $T$ by
label restriction. At least one copy remains, so the component map
is an isomorphism including the joint character generator. Thus
$T=\tau\rtimes T_0$ as a whole by Proposition~\ref{prop:induction}.
Let $\pi_0$ be the head with $m-1$ copies of $\tau\nu$ over $T_0$.
It is associated since $f-2\ge m-1$. We have surjections
\[
\begin{aligned}
 (\tau\nu)^{\times m}\times\tau\rtimes T_0
 &\twoheadrightarrow(\tau\nu)^{\times(m-1)}
                       \times U(\tau,2)\nu^{1/2}\rtimes T_0\\
 &\twoheadrightarrow U(\tau,2)\nu^{1/2}\rtimes\pi_0
 \twoheadrightarrow\pi ,
\end{aligned}
\]
by Lemma~\ref{lem:inter} and uniqueness of the standard head.
Pull back on the second side to the whole standard. By \eqref{eq:speh}
one matching entry must be present and is deleted (if $n=0$, we already
have a contradiction). Taking a constituent
with a period leaves an associated problem with
\begin{equation}\label{eq:peel}
        m'=m-1,\qquad f'=f-2,\qquad 0\le n'\le n-1 .
\end{equation}
Indeed bad bounded pairs can first be placed outside by the interchange at gap $1/2$. The simultaneous symmetric matrix chart in
Proposition~\ref{prop:kernel} gives only replacements of pairings
by fixed endpoint types for the remaining standard. Reattach the
bad pairs by Lemma~\ref{lem:pair}.

For a bad type with $f>m$ remove two exponent-one factors together. In the self-dual
case $f\ge m+2\ge4$ and all counts are even. Use
$T=\tau\times\tau\rtimes T_0$. Otherwise $f\ge m+1\ge2$ per type
and use $T=\tau\times\tau^\vee\rtimes T_0$, one exponent-one factor of each type.
Distinct twists cross by the nonintegral criterion of \S\ref{sec:glorder}.
Repeat the quotient argument, keeping the opposite standard through
both uses of \eqref{eq:speh}. There is no need to assume that an intermediate quotient is of Arthur type. The remaining counts per type are
\[
 \begin{array}{c|ccc}
      &m'&f'& n_{\rm std}\\ \hline
 \rho=\rho^\vee&m-2&f-4&n-2\\
 \rho\ne\rho^\vee&m-1&f-2&n-1 .
 \end{array}
\]
Every constituent of the remaining second standard has the required
shape with $n'\le n_{\rm std}$. The opposite two-blocks are bad as well:
nonself-duality persists, or both group and block signs reverse. In the group of classes
reflect one entry of each pair on its dual plane, obtaining
$\tau\nu^{1/2}\times\tau\nu^{-1/2}$. By \cite[(9.5)--(9.7)]{BR}
this is the positive sum of the Speh and the tempered general linear
product for $D$ of the untwisted type with the common twist restored,
including both characters at $I_0$. Absorb tempered products into the
core and apply Lemma~\ref{lem:pair} to all remaining bad pairs.
Take a constituent with a period. The inequality $m'>n'$ persists
and the excess $f-m$ decreases strictly.

\begin{prop}\label{prop:bad}
No bad triple type can have $X_3>Y_2$.
\end{prop}
\begin{proof}
The preceding reduction ends with $m>n$ and $f=m$. For a
character remove pairs of the other sign at this same imaginary
coordinate on the first side by \eqref{eq:remove} at zero. They have
no opposite positive match. The first member is now an induction
from the tested paired Speh triples and a tempered remainder with
no coordinate at $x$. The extra odd root cannot interfere, since a
bad untwisted triple at $x=1/2$ lies on the even side.

By Lemma~\ref{lem:glzero}, $r_\pi(x)=0$ and
$\Delta_\pi(x+1)\ge m$. For the latter, the order is at most the
residual order while the polynomial multiplicity increases by at least
$m$, even if residual coordinates coincide there. For $x\ne0$ in
\eqref{eq:probebad}, $-x\notin\{0,1,1/2\}$, so
\eqref{eq:rowtwo} and \eqref{eq:reflection} give
\[
 0=\ell(x)\ge\Delta_\pi(-x)-\Delta_\sigma(x+1/2)
                 \ge m-\Delta_\sigma(x+1/2).
\]
At $x=0$ each triple contributes one zero weight and the remainder
none, so $p_\pi(0)=m$ and \eqref{eq:rowtwo} directly gives
$0=2\ell(0)\ge m-\Delta_\sigma(1/2)$. Both cases contradict
\eqref{eq:probebad}.
\end{proof}

\subsection{Good triples and two-dimensional demands}

We use a consequence of unitarity several times. When a bounded
general linear factor can be moved invertibly past every positive
factor of an associated standard, its induction against the associated
head is a sum of associated heads. Indeed it is unitary and a quotient
of the induced standard. After interchange, decompose the tempered
induction in the core by Proposition~\ref{prop:induction}. Every simple
quotient of the resulting sum of standards is one of the indicated
heads. Thus \eqref{eq:generic} allows adding such a bounded pair and
choosing a summand carrying a period.

\begin{prop}\label{prop:pre}
For a good triple type with $m>n$ one has $m=n+1$.
For $\rho=I_k$ one also has $f=m$ and $D(I_k)\subset B_0$.
For real $\chi$ one has $I_1\subset B_0$, and $f=m$ if $f$ is even.
For every two-dimensional type the joint inequality of
Theorem~\ref{thm:main} holds.
\end{prop}
\begin{proof}
For an isolated $I_k$, the raising operator gives $b_{k/2}\ge m$.
At $k=1$ first add enough pairs of one real character to the second
side to use \eqref{eq:halfarrow}. The preceding argument applies
by the interchange at gap $1/2$. If one sign is absent add the present
one, and if both are absent add only one sign. Thus containment of
$D(I_1)$ has not changed. By Proposition~\ref{prop:rank} and
\eqref{eq:probe},
\[
               m\le n+\mathbf{1}_{\{D(I_k)\subset B_0,\ f\not\equiv n\ (2)\}}.
\]
Hence $m=n+1$ and $f\equiv m\bmod 2$. If $f>m$, apply \eqref{eq:peel}.
The same bound forces $n'=n-1$ and $f-2\equiv n\bmod 2$, impossible.

For a real character use $b_0\ge m$ in \eqref{eq:doublearrow} and
\eqref{eq:probechar}, and $a_1\ge m$ in \eqref{eq:arrow}. The latter
requires an $I_1$ in $B_0$. The former bounds $m$ by $n+1$ for odd
$n$, and by $n$ or $n+2$ for even $n$, the larger value only for odd
$f$. If $m=n+2$, then $n$ is even and $f\ge m+1\ge3$. By \eqref{eq:peel}, $n=0$ is
impossible; otherwise $m'=n+1$. An odd $n'\le n-1$ gives the bound
$n'+1\le n$ and an even $n'\le n-2$ gives $n'+2\le n$. Hence $m=n+1$.
For even $f$ this requires odd $n$ and even $m$. If $f>m$, the same
removal would give even $f'$ and odd $m'$, impossible.

Retain all triples with $e_A>0$, their opposite two-blocks
and all good first two-blocks, as in \S\ref{sec:tests}.
For $I_l$ with a demand, let $\mathcal D_l$ be the types $\rho$ with
$e_A(\rho)>0$ and $[D(\rho):I_l]>0$, where $l\ge1$. The rank and coordinate counts give
\[
 a_{(l+1)/2}\ge X_2(I_l)+\sum_{\rho\in\mathcal D_l}X_3(\rho),
 \qquad h_\sigma(l/2)=Y_1(I_l)+\sum_{\rho\in\mathcal D_l}Y_2(\rho).
\]
Each first triple contributes rank one, each opposite two-block one
coordinate; at $l=1$ count both real characters separately. A remaining bad bounded pair has a nonreal
twist or the wrong parity and cannot contribute to this coordinate.
Here $X_2(I_l)$ is unchanged since a two-block of this demanded
type is good. Subtraction using \eqref{eq:arrow} proves
\[
 X_2(I_l)+\sum_{\rho\in\mathcal D_l}e_A(\rho)\le Y_1(I_l).
\]
For a type with no demand use \eqref{eq:two}. The real-character
demands when $e_A(I_1)>0$ are treated next.
\end{proof}

\section{Translation of triples at two-dimensional Weil types}\label{sec:transfer}

Assume all first-side blocks are good and have length at most three.
Choose $I_k$, $k\ge1$, highest among the triple types by angular
index, real characters having index zero. Suppose
\[
 m=X_3(I_k)=X_1(I_k)>0,\qquad
 R_0=X_2(I_{k+1})=p-1,\qquad X_1(I_{k+2})>0 .
\]
The second parameter has lengths at most two,
$Y_2(I_{k+2})=0$, $Y_2(I_k)=m-1$ and $Y_1(I_{k+1})=p>0$.
Let $\pi,\sigma$ be the pair specified by the core signs. Put
$x=k/2$, $u=x+1$, $D_0=m+R_0$. Then $h_\sigma(x+1/2)=D_0$.

\begin{prop}\label{prop:transfer}
Replace a single triple on the first side by
\begin{equation}\label{eq:replace}
 I_k S_3\ \longmapsto\
 \begin{cases}
 I_{k-1}S_2+I_k,&k\ge2,\\
 \mathbf{1} S_2+\epsilon S_2+I_1,&k=1 .
 \end{cases}
\end{equation}
Let $\pi'$ use the unchanged bounded core and label. Then
$m(\pi,\sigma)>0$ if and only if $m(\pi',\sigma)>0$.
\end{prop}
\begin{proof}
In the flag this lowers one coordinate $u$ to $x$ with the reflected
change. For $k=1$ the exchanged positive angular lines now in one
grade have eigenvalues $i,-i$, giving the two different signs.
For $k=2$ the new pairing has a zero entry and its mirror.
We determine a common endpoint of successive simple socles
for the two representations, as in the unitary setting of
\cite[\S9]{Fan}.

\par\smallskip\noindent\textbf{A rank bound at both starting points.}\enspace
At $\pi$ the Arthur operator gives $a_u\ge m+R_0$. For $\pi'$ replace
one fixed $I_{k+2}$ and one fixed $I_k$ by a further $I_{k+1}S_2$.
Call the resulting orbit $\mathcal{O}_*$. The remaining $m-1$ fixed $I_k$
suffice for the remaining triples. Choose the orientation so that
opening a rank-one direction as in Proposition~\ref{prop:kernel}
recovers the flag of $\pi'$, transporting the full configuration by
Lemma~\ref{lem:outer} if necessary.

Compute the transverse support of $\operatorname{IC}_{\pi'}$ at $\mathcal{O}_*$.
The normal complement \eqref{eq:normal} is preserved by the tangent
involution since $y$ changes $(d_i,d_{p(i)})$ to $(-d_{p(i)},-d_i)$.
Variations of the $R_0+1$ adjacent upper entries and their mirrors
satisfy $DH^{-1}D=0$. Extend their affine coordinates to a smooth
transverse manifold with the fixed tangent.

Compare the rectangular prefix ranks with $\pi'$. On a paired
two-plane of grades $w,w-1$ the exchange matrix has rank one
on either rectangle containing the lower grade on exactly one
side and rank two when both sides contain it. Replacing the
pair by two fixed entries leaves these ranks unchanged; only
the rectangle cutting both sides at the upper grade $w$
changes from rank zero to one. Apply this at $w=u$ and
$w=1-u$ on the reflected plane. Ranks add on the unchanged
summands, even when grades coincide. In particular at $k=1$
the two exceptional cuts are $3/2,-1/2$, and at $k=2$ they
are $2,-1$; the zero-grade summands have not been altered.
These are precisely the two squares whose ranks increase.
For a normal entry $ij$ the old row and column are zero
in the rectangle of degrees $d_i,d_j$.
Border an invertible minor of the old rank by that row and column.
If the bound is unchanged, the differential is a nonzero multiple
of the $ij$ entry. At an exceptional square of grade $w$, if
$d_{p(i)}<w-1$, enlarge the column prefix to $F_{w-1}$,
keeping the row prefix $F_w$: row $i$ and column $j$ are still
zero, and this rectangular rank is unchanged. The transposed
rectangle gives the same conclusion for $d_{p(j)}<w-1$.
Consequently the surviving entries have $d_i=d_j=w$ and
$d_{p(i)}=d_{p(j)}=w-1$. Only adjacent upper entries and their
mirrors survive, with no additional directions at the zero or
half-integer grades. On their
affine variations the identity pairing preserves the rectangular rank
unless both prefixes stop at the upper grade. Choose one bordered
minor for each excluded coordinate modulo the tangent involution.
Their differentials are independent on the fixed tangent, where the
reflected coordinates are determined by the chosen ones. The common
zero germ contains the surviving affine family and has its dimension
by the implicit function theorem; hence the germs agree.
The two exceptional squares gain the matrix rank, hence give the
rank-one cone. The shear identifies its nonzero points with the actual
orbit of $\pi'$.

The shear in the proof of Proposition~\ref{prop:kernel} identifies the
reflection with $s_{I_{k+1}}$; its label is $(-1)^p$ by \eqref{eq:neighborsign}.
The map $v\mapsto vv^t$ is finite since each coordinate satisfies a monic
square equation. The direct image of
$\mathbb{C}_{\mathbb{C}^p}[p]$ has stalk and costalk (\cite[\S1.5]{DCM}) at the vertex in degrees
$-p,p$. Thus its two eigensummands for $v\mapsto-v$ are the two ICs.
A generic linear functional pulls back to $\sum v_i^2$ in suitable
coordinates. In a small ball the fiber $\sum v_i^2=t>0$ retracts
equivariantly to $S^{p-1}$ by contracting the imaginary part and
rescaling the real part. The \emph{reduced cohomology} (quotienting degree zero by constants) has antipodal sign
$(-1)^p$, even for $p=1$. Thus the generic vertex vanishing cycles
are nonzero. Closure and the conormal of the other normal variables
give the entire conormal fiber at $\mathcal{O}_*$ in the singular support. Its Arthur operator gives
$a_u\ge(m-1)+(R_0+1)$ for $\pi'$. Consequently
\begin{equation}\label{eq:twostart}
                \Delta_\tau(u)\ge D_0\qquad(\tau=\pi,\pi')
\end{equation}
by Proposition~\ref{prop:rank}.

\par\smallskip\noindent\textbf{The common enlarged prefix.}\enspace
Put $P_0=F_{u+1}$, $P=F_u$, $Q=F_x$ and
\[
                 L=Q\cap Q^{\perp_H},\qquad P^*=P+L .
\]
Use the same paired basis of the four lines of the nonzero-exponent
pair on both flags: \eqref{eq:replace} moves the line of grade $u$ to
$x$ and its $B_0$-dual of grade $-u$ to $-x$, keeping $H,B_0,y$
unchanged. The first line pairs for $H$ with grade $x-1$ outside $Q$,
so belongs to $L$. Hence $Q$ is unchanged and shrinking $P$ removes
one line of $P\cap L$; both enlargements give the same subspace $P^*$.
For the flags of $\pi,\pi'$, respectively,
\[
 P_0\cap L=0,\qquad \dim(P\cap L)=m,\ m-1,\qquad
       j_\tau:=\dim(P^*/P)=h_\tau(x)-D_0 .
\]
Indeed at grade $x$ the directions outside the radical consist of
$m$ fixed entries and $R_0$ lower entries paired with grade $u$.
A lower entry paired two grades higher would require a higher triple. At $k=1$ the other upper entry contributed
by each triple is at $x$ and lies in $L$. At $k=2$ each original
triple has one upper entry paired with zero, and its reflection is counted
at the reflected cut. All upper entries of grade one paired below one enter
the same radical. This count also allows real-character triples.

Enlarge $P$ to $P^*$, modifying the reflected prefix. This is allowed
because $Q$ is $B_0$-isotropic. Only upper entries paired below $x$ and the
reflected lower entries move. Their separations increase and no new fixed piece
is created. The fixed-block generators give the same component
characters, since nonzero-exponent pairs have connected centralizers.
Denote the resulting simple by $\pi^*$. The remaining comparison is
the endpoint multiplicity, computed on the complete flags of $P^*/P$.

\par\smallskip\noindent\textbf{Multiplicity at the endpoint.}\enspace
We claim $[F_u^{j_\tau}\tau:\pi^*]=j_\tau!$, where $F_u$ in this
expression denotes the raising functor. Iterate \eqref{eq:adjoint}.
Over the endpoint orbit one chooses a prefix between $P_0,P^*$ of
the original dimension and a complete flag of $P^*/P$. The starting
orbit is dense in the projected support. Indeed $P+L=P^*$ is an open
condition which fixes all ranks against unchanged prefixes inside $Q$
and the rank on $P$ itself, since $L\perp_H Q$. At the starting flag all partners of entries in $P$ have grade at least
$u-2=x-1$, since exponents are at most one. Impose the resulting full
row rank against unchanged prefixes containing $F_{x-1}$.
For $k=1$ the prefix $F_{x-1}$ itself varies and is omitted.
Reflected ranks follow
from
\[
 \operatorname{rank}_H(A^{\perp_{B_0}},B^{\perp_{B_0}})
     =\dim V_{\rm dual}-\dim A-\dim B+\operatorname{rank}_H(A,B),
\]
by taking the dimension of $A^{\perp_{B_0}}\cap yB$.
The remaining rectangle with $P^{\perp_{B_0}}$ has kernel
$P\cap yP$, zero initially since such a pair would span at least
$2u>2$ grades. These conditions cut out a nonempty open in the irreducible
Grassmannian containing the chosen starting flag. The open is connected,
so Lemma~\ref{lem:flags} places it in the same $K_y^\circ$-orbit as
that flag. Each complete flag fiber is connected as well. Over the
actual endpoint orbit, equivariance gives density in the incidence;
the smooth flag-bundle projection is open, so its inverse image of
that orbit is dense over its closure. Proper projection gives the
starting orbit closure as the support bound, separately on each
component of the actual endpoint orbit.

At the starting flag every possible enlarged prefix in the endpoint
closure contains $L$, since the closed inequality
$\dim(\widetilde P\cap Q^{\perp_H})\ge\dim L$ holds there and
$\widetilde P\subset Q$. Thus $\widetilde P=P+L$. The fiber is the complete flag of $P^*/P$, with Euler characteristic
$j_\tau!$. Since $P+L$ is defined by the starting flag and $H$, the
starting stabilizer is contained in that of the endpoint and acts on the fiber
through the connected group $\operatorname{GL}(P^*/P)$, trivially
on its cohomology. Under \eqref{eq:component}, representatives for the
component generators can be chosen as reflections in the unchanged
fixed blocks (paired joint zero reflections in the even case).
They induce the same reflections on those multiplicity spaces at the endpoint;
the moved nonzero-exponent pairs contribute no component.
Thus the endpoint local system restricts to the starting label.
The real form is unchanged by the fixed-core label. The leading
orbit coefficient of the adjoint class is therefore $j_\tau!$ by
\eqref{eq:stalk}, with the two Kottwitz signs equal.

By Proposition~\ref{prop:strings} the maximal raising length
$h_\tau(x)-\Delta_\tau(u)$ is at most $j_\tau$ by \eqref{eq:twostart},
and at least $j_\tau$ by the multiplicity. Thus both deficits equal
$D_0$ and both maximal socle chains end at $\pi^*$. As
$j_{\pi'}=j_\pi+1$, their unique inverse socles give $\pi'=\operatorname{soc} E_u\pi$. Finally $h_\pi(u)>D_0$ by the fixed
$I_{k+2}$, while $h_\sigma(u-1/2)=D_0$. Corollary~\ref{cor:sat}
proves the assertion.
\end{proof}

\section{Reduction to real-character triples}\label{sec:capacity}

\subsection{Moving fixed entries}\label{sec:fixed}

In the two applications to follow one member is $M=\beta\rtimes M_g$.
Here $M_g$ is an associated member with all blocks good and $\beta$
consists of bad bounded pairs, represented by their unitary general
linear factors. Its coordinates avoid the lattice of $M_g$. At the
values $u=2,3/2$ below the tensor filtration of \S\ref{sec:induction-tensoring} thus gives
\begin{equation}\label{eq:indproj}
                         F_u M=\beta\rtimes F_u M_g .
\end{equation}
If $M,\pi$ have a period and $h_M(u-1)>h_\pi(u-1/2)$, the scalar order
at $1-u$ is positive. In consecutive dimensions with $M$ larger,
$Tp_v$ is nonzero on the whole $F_u M$. In arbitrary odd codimension
\eqref{eq:pad} yields $m(F_u M,\pi)>0$. Take a period there, induce a
composition series of $F_u M_g$ and use the first nonzero restriction.
We obtain
\begin{equation}\label{eq:indperiod}
                         m(\beta\rtimes L,\pi)>0
\end{equation}
for some simple constituent $L$ of $F_u M_g$. No simplicity of this
last induction is assumed. If $L$ is associated, Lemma~\ref{lem:pair}
identifies it after restoring $\beta$.

Suppose a grade $t\ge1$ in the chosen integral or half-integral lattice consists of $a$ fixed
$I_{2t}$ entries and upper entries paired below it, all higher grades are
fixed, grade $t+1$ is empty and $h_\pi(t+1/2)=0$. Suppose also that
the $a$ entries can be moved without taking away core terms needed
for retained triples. Then a period persists on moving them to
$I_{2t+2}$. Indeed $\Delta_M(t+1)=0$ by emptiness and remains zero along the reverse socle steps.
Use the reverse socle step in Corollary~\ref{cor:sat} repeatedly. To identify the
socle on the good-parity part after $i\le a$ moves, apply $E_{t+1}^i$ back to the
old character. The old member occurs by inverse socles.
By \eqref{eq:adjoint} the adjoint of this collapse is $i!$ times
smooth pullback under the map forgetting the inserted prefix, the
intervening choices forming complete flags. Smooth pullback of the
IC thus gives the new simple on the dense orbit with the pulled-back label. After splitting
the higher nondegenerate prefixes, a general $i$-plane is nondegenerate
since the form has rank $a$. These planes include one in the fixed
summand, and all prefix ranks are constant there by nondegeneracy and
duality. Apply Lemma~\ref{lem:flags}. The old determinant restricts to
the product on the two new fixed multiplicities. Each intermediate
is associated, so its induction with $\beta$ is simple and embeds
in the full projected tensor by \eqref{eq:indproj}, with the same
argument for other grades. It is the unique socle there.

Process consecutive levels on alternate sides in descending
half-unit order, moving the fixed entries of each processed level
up by one. At level $t$, the destination $t+1$ on that side and
the opposite level $t+1/2$ were already emptied or originally
vacant; moves from still higher levels cannot refill them.
At the first level containing upper entries move only its fixed
entries (if none is needed for a retained triple), then stop.

\subsection{Excess triples at $I_1$}\label{sec:Ione}

Isolate the type $I_1$ with $e_A(I_1)>0$ while retaining the two sets of first character
two-blocks. By Proposition~\ref{prop:pre} the data are
\[
\begin{array}{c|l|l}
 &\text{blocks of length greater than one}&\text{core counts}\\ \hline
 A&m I_1 S_3+r\mathbf{1} S_2+s\epsilon S_2&\# I_1=m\\
 B&n I_1 S_2,\quad n=m-1&
 \# I_2=p\ge1,\quad\#\mathbf{1}=b_+\ge1,\quad\#\epsilon=b_-\ge1 .
\end{array}
\]
First remove the bad bounded pairs on $A$, retaining those on $B$.
Process the higher levels down to $3/2$ as just described.
The grade $3/2$ on $A$ then has only the $m$ upper entries of its triples, and
grade two on the good part of $B$ is empty.

For $p>1$ apply \eqref{eq:indperiod} on $B$ at $u=2$, since the order
is $n+p-m=p-1$. Proper incidence in \eqref{eq:adjoint} puts in the
output orbit closure a flag obtained by enlarging $F_2$ by one line.
The old prefix $F_2$ is nondegenerate, allowing fixed $I_4$ entries
from earlier operations. Thus the new radical has dimension at most
one. Higher prefixes stay nondegenerate. The unchanged $F_1$ initially has radical dimension $n$ and
$F_1\cap yF_1=0$. These upper bounds persist on the dense output
orbit by semicontinuity. An upper entry of positive grade paired with a strictly
negative grade would be carried by $y$ to a positive grade,
violating the latter bound. With all higher prefixes nondegenerate, the pairings and their mirrors are
$(1,0),(2,0),(2,1)$ with counts $n',d,e$ respectively. The two
radicals and the grade-one dimension give
\[
       n'+d\le n,\qquad d+e\le1,\qquad
                  \# I_2\text{ fixed}=n+p-1-n'-e .
\]
If $d=1$ then $e=0$, $n'\le n-1$, and at least $p\ge2$ fixed
$I_2$ entries remain. The output is associated with one $I_2S_3$
and $\# I_2\ge2$, with no opposite $I_2S_2$, contrary to
the equality $f=m$ in Proposition~\ref{prop:pre}. If $e=1$ the
$I_3S_2$ has no opposite core $I_3$ (these fixed entries were moved),
contradicting \eqref{eq:two}.
The remaining shape is associated and $n'=n$ by the equality $m=n+1$
at $I_1$. In every case with associated output we may restore $\beta$.
The zero-grade dimension fixes the sum of the two real character counts,
and $\operatorname{tr} y$ fixes their difference since all other terms of the good
part are balanced. Thus one fixed $I_2$ has moved to $I_4$ without
altering either count. Repeat until $p=1$.

Add a bounded pair of $I_3$ on the first side. Its factor interchanges
at gap one with $I_1\nu$ and at gap $1/2$ with both characters, so the
unitary argument after Proposition~\ref{prop:bad} gives an associated
member with period. Now Proposition~\ref{prop:transfer} applies with
$k=1,R_0=0$. The two-block bounds after replacement give separately
\[
                             r+1\le b_+,\qquad s+1\le b_- .
\]
These are the original $X_2,Y_1$ counts for the two characters. Together with
Proposition~\ref{prop:pre} and \eqref{eq:two}, this proves the joint
demand of Theorem~\ref{thm:main} in both directions.

\subsection{Excess triples at a real character}\label{sec:charreduce}

It remains to exclude $f>m$ when $e_A(\chi)>0$.
Isolate $\chi$ on the even first side. Then $m=n+1$; in the
remaining case $f>m$ and $f$ is odd by Proposition~\ref{prop:pre}.
While $f-m>1$, use \eqref{eq:peel}. The equality $m=n+1$ requires
$n'=n-1$ and the excess drops by one. If an extraction is unavailable
the period is already impossible. Otherwise we reach
$f=m+1$ with $m$ even and at least two. Remove pairs of the other
character from the first core by \eqref{eq:remove} at zero, leaving
one since the total character multiplicity is even.

The opposite core contains $p\ge1$ copies of $I_1$. Leave all bad
bounded pairs there. Move higher fixed entries through the step at
one on the first side, leaving $h_A(1)=m$ and no fixed $I_2$ there.
For $p>1$, apply \eqref{eq:indperiod} on the odd second side with
$u=3/2$. Again the order is $p-1$. In the good part the unchanged
$Q=F_{1/2}$ originally meets the two $y$-eigenspaces in dimensions
$n,0$, the first eigenvalue being $i\chi(j)$. These numbers can only
decrease on the output orbit by the proper incidence and
semicontinuity. The enlarged $F_{3/2}$ has radical of dimension at most
one and higher prefixes are nondegenerate. Besides $n'\le n$ character
two-blocks of the original sign, the possible higher pairings are
\[
             (3/2,1/2),\qquad(3/2,-1/2),\qquad(3/2,-3/2).
\]
The first gives an associated $I_2 S_2$ without opposite core supply.
The second and its mirror give a $y$-stable plane in $Q\cap yQ$
with eigenvalues $i,-i$, violating the second bound. The last
gives $\chi'\nu^{3/2}$ with $e^{3\pi i/2}\chi'(j)=i\chi(j)$,
so $\chi'=\epsilon\chi$ and $n'\le n-1$.

In this last case let $L^-$ be the ordinary head with the leading
factor omitted. Pull \eqref{eq:indperiod} back to
$\beta\times\chi'\nu^{3/2}\rtimes L^-$. The coordinates of $\beta$
are integral or nonreal, so this factor moves to the front by
nonintegral crossing differences. Apply \eqref{eq:remove} since
$3/2+1/2>1$. The remainder $\beta\rtimes L^-$ is now an associated
simple, and $n'\le n-1$ contradicts Proposition~\ref{prop:pre}. This handles the
possibly nonassociated output without discarding any imaginary twist
by an equality argument.

In the only remaining case $n'=n$, again by the equality $m=n+1$, and one
fixed $I_1$ moves to $I_3$. Iterate to $p=1$. At the resulting pair,
\[
 p_\pi(0)-p_\sigma(1/2)=(m+2)-(m-1+1+1)=1 .
\]
The bad bounded pairs on the second side have no coordinate at $1/2$.
A constituent with period in the reverse move $F_1\pi$ is forced by
Lemma~\ref{lem:row}. We exclude it in the next two sections.

\section{Real-character triples at the central coordinate}\label{sec:central}

\subsection{The two planes}

We work on the even side with integral grades and with all prefixes
of grades at least two nondegenerate for $H=B_0y$. This is open.
Split off their successive nondegenerate pieces and their $y$-translates
as in the proof of Proposition~\ref{prop:two}. In particular we realize
the residual quadratic space as
\[
 W=F_2^{\perp_{B_0}}/F_2\simeq(F_2\oplus yF_2)^{\perp_{B_0}}=U\oplus V.
\]
Take the eigenspaces $U,V$ of $y$ in this realization, of eigenvalues
$\chi(j),-\chi(j)$ for the chosen real character $\chi$. This avoids
assuming $F_2$ is stable under $y$. Write $\bar\chi:=\epsilon\chi$.
The residual group includes $S(\mathrm{O}(U)\times\mathrm{O}(V))$ acting trivially
on the separated pairs. The residual operator $Z$ is well defined
on the quotient by skewness and $ZF_2\subset F_3$.

The lower flag gives an isotropic plane $C$ of grade one in $W$.
The reverse move $F_1$ replaces it by $P\supset C$ of dimension one
larger. Use the counts $(a,b,c,d;f,w)$ for $C$, where $a,b$ are
its intersection dimensions with $U,V$, $d$ is the rank of either
projected Gram form, and $c=\dim C-a-b-d$. The two forms are opposite.
Split off a common nondegenerate $d$-space. Writing
$\mathbb H(L)=L\oplus L^\vee$ with its hyperbolic form, the remaining
spaces and plane are
\begin{equation}\label{eq:centralmodel}
\begin{aligned}
 U_*&=\mathbb H(E\oplus T_X)\oplus F,\quad
 V_*=\mathbb H(B\oplus T_Y)\oplus G,\\
 C_*&=E\oplus B\oplus\{x(t)+y_0(t):t\in T\}.
\end{aligned}
\end{equation}
Here $x,y_0$ identify $T$ with $T_X,T_Y$ and
$\dim(E,B,T,F,G)=(a,b,c,f,w)$, meaning the five respective
dimensions. Indeed remove the pure kernels and then split the remaining
isotropic graph by Witt extension. Consequently
\[
          \dim U=2a+2c+d+f,\qquad \dim V=2b+2c+d+w .
\]
The exponents in \eqref{eq:exchanges} show that $a,b,c,d$ count
$\bar\chi\nu,\chi\nu,I_1\nu^{1/2}$ and fixed $I_2$, respectively.
The reversal of the first two signs is from $e^{\pi i}=-1$.
The zero characters $\chi,\bar\chi$ have multiplicities $f,w$.
These data determine an orthogonal orbit. When $f+w>0$ one can correct
a determinant by a reflection in the remaining space. Otherwise keep
each actual special orbit separately.

We need three lower configurations. In each $f=b+1$. On the opposite
side only character two-blocks occur outside the bounded core. The
table lists their counts in order $\bar\chi,\chi$ and the core
multiplicity $p$ of $I_1$.
\begin{equation}\label{eq:cases}
\begin{array}{c|ccccc|c|c}
 &a&b&c&d&w&\text{opposite counts}&p\\ \hline
 \text{excess}&0& b\ge2\text{ even}&0&0&1&0,b-1&1\\
 \text{one character}&0&b\ge0&c\ge0&d\ge0&g+2&0,b&c+1\\
 \text{two characters}&a\ge0&b\ge0&c\ge1&d\ge0&a+1&a,b&c+1
\end{array}
\end{equation}
In the middle row $g\ge0$. The first row is \S\ref{sec:charreduce},
including the possibility of bad bounded opposite pairs. In the
last two rows all data are good. We explain their role next.

\begin{prop}[Terminal character configurations]\label{prop:terminal}
Suppose the first member has $M\ge1$ triples at $\chi$ and no actual
$\chi$ singleton. At $\bar\chi$ it has either $g\ge0$ singletons only
or $L\ge1$ triples with no singleton. The remaining first data are
$R$ copies of $I_1 S_2$ and fixed two-dimensional types. The opposite
nontrivial blocks are $M-1$ copies of $\chi S_2$ and, in the second
case, $L-1$ copies of $\bar\chi S_2$. Suppose the opposite core has
$p\ge R+1$ or $p\ge R+2$ copies of $I_1$, respectively. With good
data and the other bounded terms arbitrary, there is a period.
\end{prop}

For the proof increase $R$ to $p-1$ or $p-2$ respectively. After
proving existence there, the added two-blocks can be deleted by
\eqref{eq:remove} after the interchange at gap $1/2$. In the first case
replace one $\chi S_3$ by $\chi+2\bar\chi$. This gives the middle
row with $b=M-1,c=R$. In the second case replace one triple of
\emph{each} sign together by
\[
                         \chi+\bar\chi+I_1 S_2 .
\]
This gives the last row with $a=L-1,b=M-1,c=R+1$. The new pairs
are ordinarily relevant, so their periods exist by
Proposition~\ref{prop:ordinary}. The opposite member is unchanged
by Lemma~\ref{lem:neutral}. In \eqref{eq:cases} the lower signed orders
at zero are respectively
\[
 \begin{split}
 b+2-((b-1)+1+1)&=1,\\
 2c+b+g+3-(b+c+2)&=g+c+1,\\
 2c+a+b+2-(a+b+c+2)&=c .
 \end{split}
\]
In each row Lemma~\ref{lem:row} forces an upper constituent with period.
The initial zero multiplicity $2c+f+w\ge3$ is even, hence after
the move at least two remain, avoiding the last-zero ambiguity.

Write $(A,B',c',d';f',w')$ for the counts on the \emph{dense} upper
orbit of such a constituent. Incidence \eqref{eq:adjoint} gives a
plane over $C$ in its closure. In particular
\[
                  A\le a+1,\quad B'\le b+1,\quad d'\ge d.
\]
We will use the following common exclusion, proved in \S\ref{sec:incidence}.

\begin{lem}\label{lem:exclude}
In none of the three rows can the required upper constituent have
counts
\begin{equation}\label{eq:alternative}
                       (a,b,c,d+1;b,w-1).
\end{equation}
\end{lem}

\subsection{First use of the exclusion. Necessity}\label{sec:necessity}

In the excess row the raising operator $Z$ carries a nondegenerate
$b$-space $F_b$ of $U$ isomorphically to $C=B\subset V$, with the
negative transpose on $B^\vee$. Its kernel in $U$ is a nonisotropic
line. By \eqref{eq:keep} take the same $Z$ at some $P\supset C$ in
the upper singular support. Then $ZP=0$ on $W$. The space
$(\ker Z\cap C^\perp)/C$ is the orthogonal sum of the two remaining
nondegenerate lines. Both projections of its new isotropic line are
nonzero. Thus $P=B+\langle u_0+v_0\rangle$ with $F_b=u_0^\perp\cap U$,
$v_0\in G$. We must show the dense orbit has these same counts.

In the upper space, with $C$ forgotten, take a chart at $P$
parametrized by $X:B\to F_b$,
\[
 \langle u_0+v_0\rangle\oplus
         \{(Xz,z,-X^tXz/2):z\in B\}
        \quad\text{in the remaining }F_b\oplus B\oplus B^\vee .
\]
Indeed normalize one vector of nonzero projected norm by isometries
and orthogonally subtract it. The other projections on $B$ remain
independent and their skew dual entries are removed by a triangular
isometry. The action map on the product of the group with this chart is submersive at zero, hence
along the chart by column scalings contracting $X$ to zero.
The variation $Y:B\to F_b$ extends by $-Y^t$ on the opposite block
and pairs with $Z$ by $2\operatorname{tr}((Z|_{F_b})Y)$ up to normalization.
Thus the slice covector is invertible. It belongs to the singular
support on the slice by the smooth local product description and
equivariance.

If the generic matrix rank were $r>0$, the local systems would
descend to image orbits in $\operatorname{Gr}_r(F_b)$, finite by Witt
extension: the column group is transitive on surjections to each
image, with connected stabilizer (general linear on the kernel
and unipotent radical). Pull the descended IC back to the column
bundle over the image orbit closure and push properly to matrix space.
In rank $r$ the plane $D$ is unique, so the IC occurs in perverse
cohomology. By \S\ref{sec:ranks} its singular support lies in the
pushforward bound. Smooth pullback makes source covectors annihilate
$\operatorname{Hom}(B,D)$, forcing the invertible covector to vanish
on some $D$, impossible. The rank on the chart over the dense orbit
is the first projection rank minus one, so it must be zero. Its
counts are precisely \eqref{eq:alternative}.

Lemma~\ref{lem:exclude} contradicts the forced constituent. This proves
$f=m$ at each real character with $e_A>0$ by \S\ref{sec:charreduce}.
Together with \S\ref{sec:long}, Propositions~\ref{prop:two},
\ref{prop:bad}, \ref{prop:pre} and \S\ref{sec:Ione}, this completes
necessity, subject only to the common exclusion.

\subsection{Second use. The two existence statements}

\begin{proof}[Proof of Proposition~\ref{prop:terminal} assuming Lemma~\ref{lem:exclude}]
In the last two rows of \eqref{eq:cases}, \eqref{eq:remove} deletes
the upper first-side positive factors: each $s=1$ or $1/2$ satisfies
$s+1/2>1/2$, the opposite exponent. Retain the opposite two-blocks.
Then \eqref{eq:two} gives $f'\ge b,\ w'\ge a$.

For one character write $A=i\in\{0,1\}$, $B'=b+1-j$, $d'=d+e$,
$j,e\ge0$. Dimension counting gives
\[
       c'=c+j-i-e,\quad f'=b+1-2j+e,\quad w'=g+2i+e .
\]
Since $f'\ge b$, $e\ge2j-1$, which implies $e\ge j$ for $j\ge1$
and also for $j=0$. If $i=1$, delete the other positive factors.
The one remaining $\bar\chi\nu$ gives an associated triple with
$w'\ge2$ and no opposite $\bar\chi S_2$, contrary to necessity.
Hence $i=0$ and $f'\ge B'$; all candidates are now associated.
If $j=0$ then $f'=B'$ by necessity, forcing $e=0$. This is the
desired upper parameter.

For two characters write $A=a+1-i,\ B'=b+1-j,\ d'=d+e$ with $i,j,e\ge0$.
Here
\[
 c'=c-1+i+j-e,\qquad f'=b+1-2j+e,\qquad w'=a+1-2i+e .
\]
Thus $e\ge2i-1,2j-1$ and $e\ge i,j$. Again all candidates are
associated. Either $i=0$ or $j=0$ forces $i=j=e=0$ by necessity.
This is the desired parameter.

Use the \emph{full} residual rank $2(a+b+c)$ at the lower Arthur
point. Each triple contributes two via the nondegenerate core to
the pure directions and the negative transpose; each $I_1 S_2$
contributes two via the dual mixed directions and their partners.
By \eqref{eq:keep} retain $Z$ at successive moves to zero, forced while
$q=\dim P>h_\sigma(1/2)$ by the scalar order at one. The higher
prefixes, hence $W$, stay fixed. At the last plane $ZP^\perp\subset P$
and $\operatorname{codim}_W P^\perp=q$, giving
$\operatorname{rank} Z\le2q\le2h_\sigma(1/2)$, including direct
maps from $W/P^\perp$ to $P$.

Test this same upper simple against an ordinary opposite parameter
with $A,B'$ two-blocks of the indicated signs and
$p'=c'+((c+1-c')\bmod 2)$ copies of $I_1$ in the core. Keep the
higher entries. Here $p'\ge c'$ gives ordinary relevance, and its
parity preserves the first label by Lemma~\ref{lem:neutral}.
Propositions~\ref{prop:upper} and \ref{prop:ordinary} therefore give
a period on the same actual upper simple. The rank estimate gives
\[
 a+b+c\le A+B'+p'=a+b+c+1-e+\eta ,
\]
where $\eta=(1-j+e)\bmod 2$ for one character and $(e-i-j)\bmod 2$
for two. Hence $e\le2$, forcing $j=1$ in the first case and $i=j=1$
in the second. For $e=2$ the same indices give $\eta=0$, contradicting the
inequality. Thus $e=1$, giving exactly \eqref{eq:alternative}. Lemma~\ref{lem:exclude} excludes it.
This forces the desired upper simple with its actual label by
Proposition~\ref{prop:upper}. Undo the preliminary enlargement of $R$
as explained above.
\end{proof}

\section{Incidence geometry and the real-character exclusion}\label{sec:incidence}

\begin{proof}[Proof of Lemma~\ref{lem:exclude}]
Let $f_1$ forget the upper plane and $g$ the lower plane in the
incidence $C\subset P$. The map $g$ is a smooth flag bundle, so its
pullback of the upper IC is an IC up to shift. By \eqref{eq:adjoint}
exclude the required lower IC from every perverse cohomology
of its $Rf_{1*}$ image. Use \eqref{eq:alternative}, only the inputs
\eqref{eq:cases} and the label bound of Proposition~\ref{prop:upper}.

\par\smallskip\noindent\textbf{A chart on the lower space.}\enspace
Use the splitting preceding \eqref{eq:centralmodel}. Normalize a
$d$-space in the lower plane of nondegenerate projected Gram form
and subtract its pairings on the other columns. The procedure applies
to every upper extension since the extra vector is given modulo the
lower plane. After these smooth frame choices, omit the $d$ normalized columns.

Let $X,Y$ denote the two projections of the lower frame on
$E\oplus B\oplus T$. Choose their leading maps as
$(e,b_0,t)\mapsto(e,t),(b_0,t)$, respectively. Eliminate the middle
entries in $F,G$ on the independent columns. Write the remaining ones
as $S:B\to F$, $J:E\to G$. Let $D=X^t X=-Y^tY$ using the indicated
forms. The lower chart has variables
\[
 \begin{gathered}
 S,\ J,\ D_{EB},\ D_{ET},\ D_{BT},\ D_{TT},\qquad
 D=D^t,\quad D_{EE}=-J^tJ,\quad D_{BB}=S^tS .
 \end{gathered}
\]
Indeed the dual rows of $X$ on independent columns $E,T$ are
$D_{E+T,E+T}/2$ and on dependent columns $B$ they are $D_{E+T,B}$.
For $Y$ use $-D$ with independent columns $B,T$. Near the given
frame the leading kernels are disjoint, of dimensions $b,a$.
Take them as $B,E$ and choose a common complement. The changes of
leading bases extend by inverse duals. In hyperbolic coordinates
$(l,h,l^*)$ the isometry
$(l,h-Al,l^*+A^th-A^tAl/2)$ removes the middle entries on
independent columns; adding a skew form times $l$ to $l^*$
removes the skew dual entries. All choices can be made smoothly
with the indicated pivots, so the action map from the product of the group and the chart with frame
variables is submersive. At the old orbit $D=S=J=0$.

Pull back the whole incidence by this smooth map; proper base change
retains its entire fiber. The lower IC becomes the point local system
times smooth factors, up to shift. The frame normalization is equivariant
for reflections on $F,G$ (conjugate the group factor and transform $A$
on the middle space); the leading pivot choices are unchanged.
Thus the smooth factors can be removed without an orientation character.
These choices can be kept as algebraic frame variables. For example,
normalizing the nondegenerate $d$-space uses the space of
isometries from the fixed quadratic $d$-space, smooth over
invertible Gram forms because the differential
$A\mapsto A^tH+HA$ is onto the symmetric matrices. The
other changes of leading bases use inverses of nonzero pivots.
Work over these smooth algebraic frame charts before restricting
to the neighborhood, so proper base change and the decomposition
theorem (\cite[Theorem 6.2.5]{BBD}) apply to algebraic morphisms.

\par\smallskip\noindent\textbf{A finite cover and two null lines.}\enspace
The projected Gram form on the upper plane after splitting off $d$
has rank at most one. Take the finite cover choosing a functional
$\ell$ with that form $\ell^t\ell$, and write $\ell|_{C_*}=(p,q,z)$
on $E,B,T$. In particular $D=(p,q,z)^t(p,q,z)$.
For a representative of the extra line eliminate the leading $Y$-coordinates
and the leading $E$-coordinate of $X$ by subtracting lower columns.
Denote the remaining leading coordinate of $X$ by $k\in T$. In the
first projection alone subtract $X_T k$. Call its remaining middle
entry $v$, and the other middle entry $u$. The value of $\ell$ before
this last subtraction is $t_-$ and after it is $t_+$. We get two arrays
\begin{equation}\label{eq:arrays}
       \begin{pmatrix}S&v\\q&t_+\end{pmatrix},\qquad
       \begin{pmatrix}J&u\\p&t_-\end{pmatrix},\qquad
                            t_--t_+=zk .
\end{equation}
Each array lies in a null line for the forms $(x,x)-s^2$ on
$F\oplus\mathbb{C}$ and $(y,y)+s^2$ on $G\oplus\mathbb{C}$, respectively.
Indeed the projected rank bounds $a+c+1,b+c+1$ leave rank at most
one after the independent pivots. For the middle matrix $M$ and scalar
row $r$ on either side, $M^tM=\pm r^tr$ implies $\ker M\subseteq\ker r$.
Thus adjoining $r$ does not increase rank. The omitted dual rows
$(p,z)^t(q,t_+)$ and $-(q,z)^t(p,t_-)$ are determined by the Gram
form, and neither increases rank. Conversely reconstruct the omitted
rows by these formulas and add $X_Tk$ to recover the first projection.
The extra column modulo $C$ is nonzero exactly when
$(v,t_+,u,t_-,k)\ne0$, taken up to common scale.

Let $Q_+,Q_-$ be the two quadrics of null lines, of dimensions $b,w-1$,
and $A_+,A_-$ their tautological lines. A quadric of dimension zero
has two points. First form the total space $\mathcal{B}$ of the bundle
\[
       (A_+\otimes B^\vee)\oplus(A_-\otimes E^\vee)\oplus T^\vee
                    \quad\text{over } Q_+\times Q_- .
\]
Over it take lines in $A_+\oplus A_-\oplus T$ satisfying the last
equation in \eqref{eq:arrays}. Call the result $\mathcal{R}$. It is smooth.
When $k\ne0$ vary $z$. Otherwise some last column is nonzero and
the scalar coordinate is a submersion on its punctured null cone,
since the vector part is nonzero. Carry earlier columns along in
the varying line. This proves smoothness before and after the free
scalar quotient.

The square cover is finite, since in each frame every scalar root
satisfies its monic diagonal square equation. In the pivot chart,
reconstruction identifies the cover with the closed incidence
defined by the square equations, the two null-line incidences and
the extra-line equation in \eqref{eq:arrays}. Projection to the
original incidence is proper by finiteness of the square cover and
projectivity of the added lines. On the prescribed
full upper ranks the two arrays have rank one and determine both
lines, leaving just the two choices of $\ell$. Actual orbits are open
there by Witt extension. No assertion about which lower-rank solutions
lie in a particular orbit closure is needed.

In the chosen frames the determinant local systems pull back to
constants: the old fixed blocks have frames, and $\ell$ gives the
common orientation of the new nondegenerate lines. The residual
quadratic determinant is determined by the ambient determinant
divided by the determinants of the old and new blocks, because the
two determinant characters of an isotropic subspace and its dual
cancel. These are functorial determinant-line identifications, also
for zero residual dimension. In particular they commute with the
reflections on $F,G$ and with changes of frame; negating $\ell$ changes
the new orientation on both sides. Thus on each full-rank component
the chosen local system is the corresponding eigensummand for the sign
change of $\ell$, with these ambient-character twists, compatibly with
the reflections even when they permute components. The shifted constant
sheaf on the smooth algebraic $\mathcal{R}$
is semisimple of geometric origin (\cite[\S6.2.4]{BBD}). By the decomposition theorem
\cite[Theorem 6.2.5]{BBD}, the intermediate extension of the
indicated full-rank local system occurs up to shift in its proper
direct image, after smooth pullback.
The chart with its group factor keeps the actual orbit components.
For the test at the lower point it suffices to restrict equivariance
to the finite group generated by the two involutions below:
the sum of all simple IC summands of a fixed isomorphism type in
each semisimple perverse cohomology is canonical; the sum over
permuted components is invariant.
Average the retractions and the sections of the perverse truncation
projections to obtain an equivariant derived summand.
The decomposition theorem suffices for this summand. Recall $f_1:(C,P)\mapsto C$ is proper, and $g:(C,P)\mapsto P$ is a
smooth flag bundle. The auxiliary spaces are:
\[
\begin{array}{c|l|l}
\text{space}&\text{parameters}&\text{projection property}\\ \hline
Q_+\times Q_-&\dim Q_+=b,\ \dim Q_-=w-1&\text{projective null lines}\\
\mathcal B&(S,q,J,p,z)\text{ over the two lines}&\text{bundle of rank }a+b+c\\
\mathcal R&[v,t_+,u,t_-,k],\ t_--t_+=zk&\text{proper to the incidence}\\
\mathcal E&z=0,\ A_+\subset F,\ A_-\subset G&\text{exceptional base locus}
\end{array}
\]
\par\smallskip\noindent\textbf{The extra projective cohomology.}\enspace
Factor the map to the lower chart through $\mathcal{B}$, which is closed
in the product of the lower arrays $(S,q,J,p,z)$ with the two projective
quadrics, then through the finite square map retaining $S,J,D$.
The fibers of $\mathcal{R}\to\mathcal{B}$ are $\mathbb{P}^c$ except over
\[
             \mathcal{E}=\{z=0,\ A_+\subset F,\ A_-\subset G\},
\]
where the equation vanishes and the fibers are $\mathbb{P}^{c+1}$.
Powers of the hyperplane class through degree $2c$ give maps from
shifted constants on $\mathcal{B}$. Proper base change identifies
their cone with the top cohomology on $\mathcal{E}$ in degree $2(c+1)$,
constant by the top hyperplane power and extended by zero.
The maps respect both involutions below; the perverse long exact
sequence reduces the test to these two sources.

The space $\mathcal{E}$ is a smooth vector bundle over the quadrics
of null lines in $F,G$, empty if either quadric is empty (in
particular $b=0$ or $w=1$). Otherwise choose a surjection $Y:F\to B$
with nonisotropic kernel line.
The lower cotangent vector $\dot S\mapsto\operatorname{tr}(Y\dot S)$ is nonzero
on $\operatorname{Hom}(B,A_+)$ for every null line $A_+\subset F$:
choose $v\in A_+$ with $Yv\ne0$ and a linear form on $B$ not
annihilating $Yv$. Their rank-one tensor gives a nonzero trace.
These are actual vertical variations of the first array at
any point over zero, with $S^t S=0$ throughout. A point constituent of the proper image would force the whole cotangent
fiber in its singular support by the microlocal stalk argument in
\S\ref{sec:ranks}. By \cite[Theorem 1.5(i)]{GKS} the
displayed covector would have to pull back to zero somewhere above
the origin, a contradiction.

For $\mathcal{B}$ with $c>0$ the independent identity factor $T^\vee$ before
the finite projection rules out point constituents. The finite map
is perverse exact and has just one point over the origin. Each
positive-dimensional simple has vanishing degree-zero stalk and
costalk there, which persist by proper base change. The image from
the smooth $\mathcal{B}$ has semisimple perverse cohomology by
decomposition, so a point factor would contradict those vanishings.

\par\smallskip\noindent\textbf{The two characters when $c=0$.}\enspace
Now $a=0$ and $p=1$ in the notation of \eqref{eq:cases}. Write
$(-1)^{\alpha_0},(-1)^{\alpha_2}$ for the root signs on
$\mathbf{1}+\epsilon,I_2$ against the fixed opposite member, evaluating formally
if a generator is absent. Since the opposite core has one $I_1$,
\begin{equation}\label{eq:oppsign}
                         \alpha_2+\alpha_0\equiv1\pmod2
\end{equation}
by \eqref{eq:neighborsign}. Let $R$ reflect one nonisotropic vector
in each of $F,G$, fixing the separated pairs and the scalar coordinates.
It is a special isometry fixing the lower point. Both lower zero
multiplicities are positive, so the required lower value is
$(-1)^{\alpha_0}$. Let $\iota$ negate all square-root entries and the
two scalar coordinates. These involutions commute.

On the framed chart the residual group fixes the old nondegenerate
$d$-space pointwise in both eigenspaces, so its determinant on that
old part of the $I_2$ multiplicity is one. On the dense upper locus
the graph identifies the two new nondegenerate lines, with common
orientation sign $s$; thus the entire $I_2$ determinant restricts to $s$.
Isotropic parts cancel their duals in the determinant, so the special
condition gives a common remaining zero determinant $v_0$, equal to
one if either factor is absent.
The $\iota$-eigensummand of the finite direct image of the constant
system with character
$(-1)^{\alpha_2+\alpha_0}$, twisted by the ambient character
$(\det_F)^{\alpha_0}$, has the required stabilizer character. Indeed
the ambient determinant on the stabilizer is $s v_0$, so
\[
              s^{\alpha_2+\alpha_0}(s v_0)^{\alpha_0}
                       =s^{\alpha_2}v_0^{\alpha_0}.
\]
The stabilizer equality identifies the actual equivariant local
system, including absent zero factors or $R$ exchanging open pieces.

The fiber of $\mathcal{B}$ over zero is $Q_+\times Q_-$. On each defining
space $R\iota$ reflects the vector part and negates the scalar,
hence has determinant one. The connected special orthogonal
group acts trivially on quadric cohomology, fixing both points in
dimension zero. By decomposition each point summand is visible in
the stalk, with finite-action splittings obtained by averaging.
Thus each untwisted point summand has $R\iota$-sign $+1$.
In the required $\iota$-eigensummand \eqref{eq:oppsign} gives $R$-sign $-1$
before the twist and $(-1)^{1+\alpha_0}$ after it. This excludes the
required lower value. The contribution from $\mathcal{E}$ was excluded for
all signs. This proves the lemma.
\end{proof}

Ordinary sufficiency (Proposition~\ref{prop:ordinary}) gives the fixed-label
auxiliary periods. Incidence exclusion (Lemma~\ref{lem:exclude}), which does
not assume a period outside ordinary relevance, gives character necessity
and then terminal existence (Proposition~\ref{prop:terminal}), in that order.

\section{Sufficiency and completion of the classification}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity was completed in \S\S\ref{sec:central}--\ref{sec:incidence}.
Assume all tests hold. Induct lexicographically on the number of
types with positive $e_A$ or $e_B$, the integer
\[
      \sum_{\rho,j}\dim(\rho)\lfloor j/2\rfloor
                   \big(m_A(\rho,j)+m_B(\rho,j)\big),
\]
and total dimension of the two defining parameters. The second
integer is the total dimension of the positive inducing lists.
If the first count is zero, \eqref{eq:ordinary} holds; apply
Proposition~\ref{prop:ordinary}. Unless an earlier entry decreases, shortening positive blocks reduces
the second entry and removing unused bounded pairs reduces the third.
Replacing a two-dimensional triple type reduces the first entry.
For the last operation the count falls only after the auxiliary
enlargement and replacement, before induction is invoked; the terminal
character configurations are treated directly.

\par\smallskip\noindent\textbf{Maximal lengths.}\enspace
Order the maxima $j\ge j'$, using zero for empty data. Shortening
$j\mapsto j-2$ decreases just $X_j$ (or $Y_j$) by one, preserving
the bounded core. Shorten bad pairs together.
For $j=j'\ge2$, shorten separately: the opposite sum at $j+1$ vanishes.
At $j=2$ there are no triples; at $j=3$ an affected positive excess becomes zero,
releasing its demands.
Lift both periods by \eqref{eq:generic} and descend by \S\ref{sec:descent}.

If $j>j'$ and $j\ge4$, the long bound forces $j'=j-1$ with a
same-type partner. Shorten the longer alone or both partners, preserving
$X_j\le Y_{j-1}$. In the simultaneous operation $Y_{j-1}$ falls at
fixed $X_{j-2}$; at $j=4$ this removes any positive $e_B$ there.
For $j=3>j'$ and $0<X_3(\rho)\le Y_2(\rho)$, both operations preserve
$X_3-Y_2\le0$ and $Y_3=0$. Lift the first period by \eqref{eq:generic}
and the second by Lemma~\ref{lem:closed} at $s=(j-1)/2$.
The unchanged actual core labels give the same complete standards for
the descent in \S\ref{sec:descent}. Invoke induction before
auxiliary dimension changes.

\par\smallskip\noindent\textbf{Unused pairs and second two-blocks.}\enspace
We are left with lengths at most three and two respectively.
Every first triple has good parity and positive $e_A$ with no actual singleton
of its type, since $X_1-X_3=0$. A bad pair of two-blocks on either
side has a matching pair of opposite singletons of bad parity.
They are neither good triple types nor demanded neighbors on the opposite side. Delete both pairs
and use the restoration at the end of \S\ref{sec:descent}. Remove the
remaining bad bounded pairs freely, restoring them by
\eqref{eq:generic} and Lemma~\ref{lem:pair}. At fixed count of positive excesses
this last operation may leave the positive dimension unchanged, but
strictly decreases the third variable.

Suppose $Y_2(v)=n>0$ with $X_3(v)=0$. Then $X_1(v)=f\ge n$ counts
actual singletons. After removing the bad pairs there is no first
$vS_2$: good two-blocks on opposite sides require opposite Weil
signs. If $f>n$, remove one second block and two first singletons.
Here $e_B=0$ and $f-2\ge n-1$.
Apply Lemma~\ref{lem:closed} at $s=1/2$ with the second side larger. The bounded factor on the
first side interchanges with every exponent-one triple factor since
its type is different. Its unitary induction is a sum of associated heads by
the argument after Proposition~\ref{prop:bad}. If $f=n$ remove only
the second block and lift by \eqref{eq:generic}. Each kernel
constituent has sign $(-1)^{n-1}$ by \eqref{eq:kernel}, whereas
\eqref{eq:neighborsign} requires $(-1)^f$. The period descends,
including at the joint component for $v=I_1$.

\par\smallskip\noindent\textbf{Two-dimensional triples.}\enspace
Now the second positive list is supported exactly where required,
with $Y_2(v)=X_3(v)-1$ where $e_A>0$, and zero elsewhere.
Take the largest remaining two-dimensional triple type $I_k$.
There is no opposite $I_{k+2}S_2$. Put
$p=Y_1(I_{k+1}),\ r=X_2(I_{k+1})$. The joint bound gives $p\ge r+1$.
If necessary add a bounded pair of $I_{k+2}$ on the first side;
$e_A(I_{k+2})=0$ by maximality. Add $p-1-r$ first copies
of $I_{k+1}S_2$: only $I_k$ demands this neighbor. Perform \eqref{eq:replace} on the enlarged data. Now
$X_3(I_k)=Y_2(I_k)$, with $X_1$ unchanged. The upper neighbor
has $p-1$ two-blocks and no demand; each lower neighbor gains as many
two-blocks as demands released, including \emph{each} character for $k=1$.
The count of positive excesses falls despite the auxiliary enlargement.

Apply induction only now, and transfer back by
Proposition~\ref{prop:transfer}. Delete the extra two-blocks by
\eqref{eq:remove} after the interchange at gap $1/2$. If a bounded pair
was added, pull back by Lemma~\ref{lem:pair} and apply the equality
case of \eqref{eq:remove} at zero, using the absence of opposite
$I_{k+2}S_2$. This gives the original period.

\par\smallskip\noindent\textbf{Real character triples.}\enspace
For a remaining first $I_l S_2$, odd $l\ge3$, no character with positive $e_A$
requires this type. Apply the preceding steps for strict or equal inequalities with the roles reversed. For strict inequality use the invertible
interchange at gap $1/2$ in the standard and also in the opposite
contragredient standard before dualizing in \eqref{eq:twoflags}.
The restored bounded factor on the second side passes only half
exponents. For equality the additional case of
Proposition~\ref{prop:kernel} applies in the presence of the
exponent-one characters. The two signs still contradict each other.
The remaining cases have one or two characters with positive $e_A$, with opposite
$I_1$ count at least $R+1$ or $R+2$ respectively for
$R=X_2(I_1)$. These are precisely Proposition~\ref{prop:terminal}.
Its auxiliary periods were obtained from ordinary relevance, so this
last step uses no induction at equal count of positive excesses in larger dimensions.

This proves existence. Proposition~\ref{prop:upper} now gives the
aggregate multiplicity and the unique pair with \eqref{eq:root}.
\end{proof}

\section{Sharp dimension bounds for split groups}\label{sec:split}
\begin{mainthm}\label{thm:split}
Fix split real quadratic spaces of even dimension $v$ and odd dimension $w$,
in either order. There are Arthur parameters failing ordinary relevance
whose associated packets contain a pair on these spaces with nonzero
Bessel period, both representations non-tempered and both infinitesimal
characters real and regular, if and only if
\[
                         v\ge 6,\qquad w\ge 9.
\]
In that range both representations may be chosen infinite dimensional.
\end{mainthm}
\begin{proof}
\emph{Lower bounds.} Let $A,B$ correspond to $v,w$ respectively, with
defining dimensions $v,w-1$ and bounded cores $A_0,B_0$. Reality excludes
nonzero imaginary twists. Repeated bad-parity blocks would repeat an
absolute coordinate, or give zero on the odd side, contradicting regularity.
Each $I_k S_j$ contributes the coordinates
$k/2+(j-1)/2,\ldots,k/2-(j-1)/2$. A character of even length contributes
$1/2$ among its coordinates. Absolute values must be distinct, with a zero
allowed only on the even side. Both parameters have a block of length
greater than one.

By Theorem~\ref{thm:main} and \eqref{eq:ordinary} some $e_A$ or $e_B$ is positive,
so an actual triple occurs. On the odd side its type is $I_k$ for odd
$k\ge3$, since $I_1 S_3$ repeats $1/2$ in absolute value. If $v\le4$,
positive $e_A$ requires $v=4$, a character triple and a singleton.
Determinant one on the split parameter forces the same character,
forbidden by $X_1=X_3$. Positive $e_B$ requires four bounded
dimensions $I_{k-1}+I_{k+1}$ in $A_0$, leaving no positive exponent. This proves the first bound.

Suppose $w\le7$. Positive $e_B$ forces $B=I_k S_3$. Then $X_2=0$
at $I_k$ by the equality in Theorem~\ref{thm:main} and elsewhere by the joint bound.
The long bounds give $X_j=0$ for $j\ge5$. Every even-side triple would
have positive $e_A$ since $Y_2=0$, but $I_k$ alone cannot supply $I_1$ or two
distinct neighbors. Thus $A$ would be tempered.

Suppose $e_A(\rho)>0$. If $\rho=\chi$, its neighbor $I_1$ is a
singleton in $B$ by regularity. Even-length character blocks would repeat
its coordinate $1/2$; odd-length ones have bad parity. Non-temperedness
then forces the remaining at most four dimensions to comprise one
$I_{2a}S_2$, $a>0$. If $\rho=I_{2a}$, the two required types
$I_{2a-1}+I_{2a+1}$ must be singletons (larger odd lengths exceed six
dimensions together). They use four dimensions and non-temperedness forces
a character two-block in the remaining two. In either case $B_0=D(\rho)$
and $X_1(\rho)=Y_2(\rho)+1=1$. Thus \eqref{eq:neighborsign} gives value
$-1$ on $s_\rho=-I$ in the dual symplectic group.
Removing hyperbolic planes from a split odd space leaves the split form.
Its pure twist from the quasi-split base is neutral. The tempered label
for this discrete core is therefore trivial on the dual center by
\cite[\S5.4, (5.7) and \S5.6 following (5.13), with $Z=1$]{Kal}
and \cite[Theorem 1.1]{ARM}. This contradiction completes the necessity proof.

\par\smallskip\noindent\textbf{Locating the even member.}\enspace
In both constructions $A_0=I_0+\sum_{i=1}^s I_{2d_i}$ with $I_0=\mathbf{1}+\epsilon$,
$s$ odd and the $d_i$ distinct positive integers. The generators are
the joint reflection at $I_0$ and the individual reflections at $I_{2d_i}$.
If $B_0$ is a sum of $r$ odd-index types, the value at $I_{2h}$,
including $h=0$, is
\[
                   (-1)^{\#\{I_t\text{ in }B_0:t>2h\}} .
\]
Indeed for nonnegative integers $2h,t$ of opposite parity the factor
$(-1)^{1+\max(2h,t)}$ in \eqref{eq:epsilonI} acquires one further minus
sign from the determinant in \eqref{eq:root}. Use Lemma~\ref{lem:neutral}
for the positive lists.

Both uniform signs give members on the split even space. For $+1$ this
is Whittaker normalization. For $-1$ test $A_0$ against a single $I_T$
with $T$ odd above all $2d_i$, on an odd space of dimension three with
the original signed discriminant. The even datum is unchanged by \S\ref{sec:packets}. The formula gives
all minus signs there; $\det A_0=1$ and trivial epsilon factors give the
generic odd member. Relevance bounds the even signature difference by two;
positive signed discriminant makes it divisible by four, hence zero.
Adding hyperbolic planes retains splitness, and relevance forces the
actual odd space to be split.

\par\smallskip\noindent\textbf{The case $v\equiv2\bmod4$.}\enspace
Write $v=4+2s$, $s\ge1$ odd, and $w=5+2r$, $r\ge2$. Choose integers
$4\le h_1<\cdots<h_s$ and take
\begin{align*}
 A&=\mathbf{1} S_3+\epsilon+\sum_{i=1}^s I_{2h_i},\\
 B_0&=I_1+I_3+\sum_{j=1}^{r-2}I_{2h_s+2j+1},\qquad
 B=B_0+I_{2h_s}S_2 .
\end{align*}
The positive $e_A(\mathbf{1})$ requires $I_1$ and the two-block uses $I_{2h_s}$.
There are $r-2$ larger opposite indices for every $I_{2h_i}$, giving
the uniform sign $(-1)^r$. The even coordinates are $0,1,h_1,\ldots,h_s$.
The odd ones are $1/2,3/2,h_s\pm1/2$ and $h_s+j+1/2$ for $1\le j\le r-2$.
For the smallest pair $(v,w)=(6,9)$ take $s=1$, $r=2$, $h_1=4$:
\[
 A=\mathbf{1}S_3+\epsilon+I_8,\qquad
 B=I_1+I_3+I_8S_2 .
\]
The coordinate lists are $(0,1,4)$ and
$(1/2,3/2,7/2,9/2)$. The triple $\mathbf{1}S_3$ has no
ordinary adjacent-length partner, but $I_1$ provides the required
exceptional neighbor. The sign $(-1)^r=+1$ on both even-core
generators locates the split member by the preceding argument.

\par\smallskip\noindent\textbf{The case $v\equiv0\bmod4$.}\enspace
Write $v=8+4a$, $a\ge0$, and $w=3+2r$, $r\ge3$. Choose integers $K\ge4$
and $2\le h_1<\cdots<h_{2a}<K-2$, allowing an empty list. Take
\begin{align*}
 A&=I_{2K}S_3+\mathbf{1}+\epsilon+\sum_{i=1}^{2a}I_{2h_i},\\
 B_0&=\sum_{j=1}^r I_{2K+2j-5},\qquad B=B_0+\epsilon S_2 .
\end{align*}
Both $I_{2K-1}$ and $I_{2K+1}$ occur and the two-block uses $\epsilon$.
There are $r-2$ larger opposite indices at $I_{2K}$ and $r$ at every
$I_{2h_i}$. The sign is again uniform. The coordinates are $0,K-1,K,K+1$
and the $h_i$ on the even side, and $1/2$ and the successive half-integers
from $K-3/2$ through $K+r-5/2$ on the odd side.

In each case Theorem~\ref{thm:main} applies with one positive $e_A$. The lists
are real regular and both positive parts are nonempty. By \S\ref{sec:lifts}
the representations are unitary. A finite-dimensional unitary representation
of either noncompact simple Lie algebra here has zero differential. Yet
the lists omit coordinates of the trivial infinitesimal characters,
respectively $2,5/2$ in the first case and $1,3/2$ in the second.
\end{proof}

\end{document}